\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{microtype,booktabs,longtable,array,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Humphreys support conjecture},
pdfauthor={Qiyue Tang},
pdfsubject={Support varieties of tilting modules in characteristic p greater than h}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\kk}{\Bbbk}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cN}{\mathcal N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}

\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\IC}{IC}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}

\DeclareMathOperator{\Gr}{Gr}

\newcommand{\id}{\mathrm{id}}

\title[The Humphreys support conjecture]{The Humphreys support conjecture}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 12, 2026}
\begin{document}
\begin{abstract}
We prove the Humphreys support conjecture for connected reductive groups
over algebraically closed fields of characteristic \(p>h\).
\end{abstract}
\maketitle
\enlargethispage{2pt}
\tableofcontents
\clearpage

\section{Introduction}

\subsection{The support formula}
Let \(\kk\) be an algebraically closed field of characteristic \(p>0\),
and let \(G\) be a connected reductive group over \(\kk\).
Fix a maximal torus and a Borel subgroup. Write \(X\) for the character
lattice of the torus, \(\Phi\subset X\) for the root system,
\(\Phi^+\) for the chosen positive roots, and \(X^+\) for the dominant
weights. A finite-dimensional \(G\)-module is tilting if it has a
filtration by Weyl modules and a filtration by dual Weyl modules.
The indecomposable tilting module of highest weight \(\lambda\in X^+\)
is denoted by \(T_p(\lambda)\).
Put \(h=\max h_i\), where the \(h_i\) are the Coxeter numbers of the
irreducible components of \(\Phi\); set \(h=1\) for a torus.
Throughout the paper we assume
\[
                         p>h.
\]

Let \(G_1\) be the kernel of the relative Frobenius morphism
\(G\to G^{(1)}\), and let \(\cN_{\kk}\) be the nilpotent cone.
For a finite-dimensional \(G\)-module \(M\), its full cohomological
support is
\begin{equation}\label{intro:fullsupport}
 V_{G_1}(M)
 =\Supp_{H^{2\bullet}(G_1,\kk)}
          \Ext^\bullet_{G_1}(M,M).
\end{equation}
The cohomology ring is the coordinate ring of the Frobenius twist
\(\cN_{\kk}^{(1)}\); see \cite[Lemma~8.1]{AHR}.
Using the Frobenius homeomorphism, we regard the support as a closed
\(G\)-stable subset of \(\cN_{\kk}\). Supports throughout this paper
are closed sets.

Let \(W\) be the finite Weyl group, let \(Q=\ZZ\Phi\), and put
\(\rho=\frac12\sum_{\alpha\in\Phi^+}\alpha\).
The affine and extended affine Weyl groups and their scaled dot
action are
\[
 W_{\mathrm{aff}}=Q\rtimes W,\qquad
 W_{\mathrm{ext}}=X\rtimes W,\qquad
 (t_\nu w)\bullet_p\lambda=p\nu+w(\lambda+\rho)-\rho.
\]
Here \(t_\nu\) denotes translation by \(\nu\) before scaling by \(p\).
The fundamental alcove is
\[
 \mathscr A_0=
 \{\lambda\in X\otimes_\ZZ\mathbb R:
       0<\langle\lambda+\rho,\alpha^\vee\rangle<p
                       \text{ for all }\alpha\in\Phi^+\},
\]
where \(\alpha^\vee\) is the coroot of \(\alpha\).
Its central directions are unrestricted. The point \(0\) is regular
because \(p>h\).
For an alcove described by
\(m_\alpha p<\langle\lambda+\rho,\alpha^\vee\rangle
<(m_\alpha+1)p\), its \emph{lower closure} is obtained by replacing
the left inequalities by weak inequalities. Each weight lies in
the lower closure of a unique alcove. At a wall, this is the alcove
containing \(\lambda+\epsilon\eta\) for sufficiently small
\(\epsilon>0\), where \(\eta\) is strictly dominant.

Lusztig's correspondence attaches a nilpotent orbit \(\cO_w\) to
each ordinary affine two-sided cell \cite{LusztigIV}.
If the lower-closure alcove of \(\lambda\) is
\(w\bullet_p\mathscr A_0\), put \(\cO_\lambda=\cO_w\).
Length-zero elements and central characters preserve this orbit
label. For a torus the label is the zero orbit.

\begin{theorem}\label{main}
For every connected reductive group \(G\), every prime \(p>h\),
and every dominant weight \(\lambda\),
\[
                 V_{G_1}\bigl(T_p(\lambda)\bigr)
                     =\overline{\cO_\lambda}.
\]
In particular, if \(w\) is a minimal representative in
\(W\backslash W_{\mathrm{ext}}\), then
\[
 V_{G_1}\bigl(T_p(w\bullet_p0)\bigr)=\overline{\cO_w}.
\]
\end{theorem}

\subsection{Background and previous results}
The support theory for the first Frobenius kernel is rooted in
the cohomology of restricted Lie algebras. Friedlander--Parshall
developed support varieties for restricted enveloping algebras in
1986 \cite{FP}. For a rational representation of a reductive group,
restriction to its first Frobenius kernel places the module in
this setting. The resulting support is stable under conjugation,
so nilpotent orbits provide its natural geometric constituents.

The orbit label in the theorem comes from Lusztig's study of cells
in affine Weyl groups. In \emph{Cells in affine Weyl groups. IV}
\cite{LusztigIV}, he constructed the bijection between two-sided
cells and unipotent classes in the corresponding complex reductive
group. Under the nilpotent--unipotent correspondence, these are
nilpotent orbits. He also identified the value of the
\(a\)-function on a cell with the dimension of the Springer fiber
of its orbit. For a nilpotent element \(x\), the Springer fiber
\(\mathcal B_x\) is the variety of Borel subgroups whose Lie algebras
contain \(x\); write \(\mathcal B_{\cO}\) for a fiber with \(x\in\cO\).
Lusztig's construction uses affine Hecke
algebras, their asymptotic based rings, and restriction to finite
parabolic Hecke algebras. These finite restrictions will also enter
our proof.

In 1997, Humphreys proposed the support formula in
\cite[\S12]{Humphreys}, in a comparison of modular representations
of semisimple groups with representations of their Lie algebras.
Humphreys asked whether, for indecomposable tilting
modules with regular highest weights, it is exactly the orbit
closure determined by the affine-cell correspondence. Translation
functors extend the formulation to the lower closures of alcoves.
Cooper's 2010 work studied support formulae for singular weights
and several infinite families of tilting modules \cite{Cooper}.

Ginzburg--Kumar's calculation of small-quantum-group cohomology
in 1993 provided the corresponding nilpotent-cone support theory
for quantum groups at roots of unity \cite{GK}.
The quantum tilting support formula was established first.
In 1998, Ostrik computed
the supports of tilting modules for quantum groups of type \(A\)
\cite{Ostrik}. In 2006, Bezrukavnikov described the cohomology of
quantum tilting modules by coherent sheaves on the Springer
resolution and the nilpotent cone \cite{Bezrukavnikov}.
His description uses the exotic \(t\)-structure and
perverse-coherent sheaves, and identifies the relevant orbit through
the affine-cell correspondence. It gives the quantum support
formula in all types; the passage to full self-extension support
is also explained in \cite[\S8.4]{AHR}. This quantum formula provides
the characteristic-zero comparison used below.
In 2026, Coulembier proved naturality of small-quantum-group
support under restriction to Levi subalgebras for finite-dimensional
type-\(1\) modules extending
to Lusztig's quantum group, including tilting modules
\cite[Theorem~4.2.1]{Coulembier}.

For algebraic groups in positive characteristic, Hardesty proved
the conjecture in type \(A\) in 2018 \cite{Hardesty}. His proof uses the
partition description of affine weight cells to obtain an upper
bound, and comparison with quantum tilting modules to obtain the
opposite inclusion. The resulting formula holds throughout
\(p>h\); see \cite[Theorem~1.4.1]{Hardesty} and
\cite[\S8.2]{AHR}. In 2019, Achar--Hardesty--Riche proved, for every root
system and every \(p>h\), the lower bound
\[
       \overline{\cO_\lambda}
          \subseteq V_{G_1}(T_p(\lambda)).
\]
They proved equality when \(p\) is sufficiently large, with a bound
depending on the root system \cite[Theorem~9.3]{AHR}. Their argument develops
integral exotic parity objects and compares their coherent supports
under specialization.

Tilting characters in characteristic \(p\) are governed by the
\(p\)-canonical basis. Parity sheaves provide its geometric
construction \cite{JMW}, and the character theorem of
Achar--Makisumi--Riche--Williamson identifies the antispherical
\(p\)-canonical basis with modular tilting characters for \(p>h\)
\cite{AMRW}. Ordinary canonical elements give quantum tilting
characters. Consequently a character-preserving quantum lift of a
modular indecomposable tilting module can have several
indecomposable summands.
Finite \(p\)-cells have also been studied directly. The
subregular and submaximal cells in finite classical Weyl groups
are described in the 2026 work of Miemietz--Roth--Tubbenhauer
\cite[Theorems~3.11 and~4.10]{MRT}. Our finite constructions use
ordinary cell bounds and particular \(p\)-independent objects
inside the finite Hecke categories.

In their 2024 papers, Achar--Hardesty constructed co-\(t\)-structures on coherent derived
categories of the nilpotent cone and parabolic Springer resolutions
\cite{AHCoT}. The nonzero pushforwards of exotic parity objects are
indecomposable objects in the corresponding cohearts. Their later
construction by nilpotent orbits and silting complexes identifies
the support of these objects and proves the relative Humphreys
conjecture for \(p>h\) \cite[Theorem~8.1 and Remark~8.2]{AH}.
This determines the support of \(H^\bullet(G_1,T)\) for the
tilting modules with nonzero cohomology. In our proof, a
coevaluation summand of \(T\otimes T^*\) relates that relative
support to the full support \eqref{intro:fullsupport}.

The ICM 2026 account of Achar--Riche records these developments
\cite[\S3 and Tables~1--2]{ARICM}. Its Conjecture~3.3 is the
traditional support formula for weights in the extended affine
orbit of \(0\), and Remark~3.4 explains its equivalence with the
formulation for arbitrary dominant weights. The passage from
relative to full support requires a compatibility with ordinary
cells \cite[Remark~3.11(2)]{ARICM}. Theorem~\ref{main} proves the
traditional support formula throughout \(p>h\).

\subsection{Character and Springer conventions}
In the proof up to the final reduction in Section~\ref{sec:conclusion},
\(G\) is assumed to be semisimple and simply connected.
We use the positive Kazhdan--Lusztig normalization
\(C_s=H_s+v\), where \(H_s\) is the standard Hecke generator;
thus \(C_s(1)=1+s\). The standard and ordinary canonical Hecke
bases are denoted by \(H_w\) and \(C_w\), respectively.
Write \(\cH(W)\) and \(\cH(W_{\mathrm{aff}})\) for the
corresponding Hecke algebras. The antispherical module is
\[
 \mathcal M_{\mathrm{asph}}
   =\operatorname{sgn}\otimes_{\cH(W)}\cH(W_{\mathrm{aff}}),
\]
where \(H_s\) acts on \(\operatorname{sgn}\) by \(-v\).
The ordinary and \(p\)-canonical bases are denoted by \(N_w\)
and \({}^pN_w\), indexed by the minimal representatives of
\(W\backslash W_{\mathrm{aff}}\). Under the regular-block character identification,
their specialization at \(v=1\) gives quantum and modular tilting
characters, respectively \cite{AHR,AMRW}.
The ordinary two-sided preorder is oriented so that
\(x\leq_{LR}w\) implies
\(\cO_x\subset\overline{\cO_w}\).
A \emph{downset} is a union of nilpotent orbits closed under taking
orbit closures.

Let \(G_{\CC}\) be the connected complex reductive group with the
same root datum as \(G\). We use the ordinary Springer convention
in which the regular nilpotent orbit corresponds to the trivial
representation and the zero orbit to the determinant representation.
For a finite parabolic Weyl group \(H\), a standard Springer label
\(F\) acts in the positive Hecke model as
\(F^+=\det_H\otimes F\).
We compare orbit labels in characteristic zero and characteristic
\(p\) by their common good-characteristic parametrization. Write
\(\iota\) for the resulting correspondence on unions of orbit
closures; it preserves the closure order \cite[\S4.1]{AHR}.
We use the same orbit notation over \(\CC\) and \(\kk\);
the ambient support variety specifies the field.

\subsection{Organization of the proof}
Let \(q\) be a primitive \(p\)-th root of unity, and let \(u_q\)
be the small quantum group for the same root system.
For a modular tilting module \(M\), let \(Q(M)\) be the quantum
tilting module having the same character, with all its
indecomposable summands retained. We first prove
\begin{equation}\label{intro:lift}
           V_{G_1}(M)=\iota V_{u_q}\bigl(Q(M)\bigr).
\end{equation}
Here quantum support is defined by self-extensions over \(u_q\).
The proof uses a coevaluation summand, the relative support theorem,
and specialization of an integral exotic parity object at the
specified prime.

Equation~\eqref{intro:lift} reduces the theorem to an upper bound
on the ordinary quantum summands of \(Q(T_p(\lambda))\).
For a downset \(\cC\), let \(J^q_{\cC}\) be the complex span of
quantum tilting characters supported in \(\cC\), and let
\(J^+_{\cC}\) be the span of modular tilting characters whose
quantum lifts are supported there. We prove
\begin{equation}\label{intro:character-equality}
                         J^+_{\cC}=J^q_{\cC}.
\end{equation}
Tensor operations and linkage projections generate a coefficient
operator algebra. Its stable character spaces correspond to
Weyl-stable ideals in the group algebra \(\CC[X]\), with an
additional finite-center stability condition. The resulting
correspondence commutes with completion.

At a semisimple torus point, let \(M\subset W\) be its stabilizer.
The ordinary coefficient ideal is contained in the sum of the
polynomial \(M\)-isotypic ideals whose local Springer orbits,
viewed in the ambient nilpotent cone, lie in
\(\cC\). A geometric comparison at Hecke parameter \(1\) proves
this containment. Kato's canonical trace filtration shows that the
sum is generated by the lowest polynomial copies of the Springer
representations for trivial local systems. Finite parity objects
and tensor operations supply these generators with the required
support bounds.

In classical types the construction is uniform in the rank.
For the exceptional groups of rank at most six, finite
\(p\)-canonical calculations provide the sources. In types
\(E_7\) and \(E_8\), selected sources and exact finite-group
traces give the local generators. The last \(E_8/A_7\) source is
obtained from an integral calculation for a trivector double cover.
The completed ideals of these finite constructions are constant
on each root-stabilizer stratum. A boundary argument therefore
extends the full-rank calculations to the whole torus.
Finally, highest-weight triangularity gives the original label
\(\cO_\lambda\), and translation and central isogenies give the
statement for all weights and all connected reductive groups.
Appendix~\ref{app:certificates} contains the finite tables and
their verification rules.


\section{The whole quantum lift}

Let \(q\) be a primitive \(p\)-th root of unity, let \(U_q\) be
Lusztig's quantum group, and let \(u_q\) be its small quantum group.
For \(\lambda\in X^+\), let \(T_q(\lambda)\) denote the
indecomposable quantum tilting module of highest weight \(\lambda\).
We write \(\langle n\rangle\) for an internal grading shift and
\([n]\) for a cohomological shift.
A modular tilting module \(M\) has a unique quantum tilting module
\(Q(M)\), up to isomorphism, with
\(\ch Q(M)=\ch M\); see \cite[Remark~7.3]{AHR}.
Uniqueness follows from the linear independence of indecomposable
quantum tilting characters. In particular, it gives objectwise
isomorphisms
\begin{equation}\label{lift:character}
 \begin{split}
 Q(M\oplus N)&\cong Q(M)\oplus Q(N),\\
 Q(M\otimes N)&\cong Q(M)\otimes Q(N),\\
 Q(M^*)&\cong Q(M)^*.
 \end{split}
\end{equation}
These objectwise identities also preserve every direct-summand
decomposition.

\subsection{A coevaluation summand}
Put \(R_G=H^{2\bullet}(G_1,\kk)\). For a finite-dimensional rational
module \(M\), the annihilator of its self-extension module is
the kernel of the central action
\[
 R_G\longrightarrow\Ext^\bullet_{G_1}(M,M).
\]
Denote this ideal by \(I_M\). Indeed, a class annihilating the
self-extension module kills its identity in degree zero; conversely,
the action on every extension is Yoneda composition with the action
on that identity.

\begin{lemma}\label{lift:anchor}
Let \(T\) be an indecomposable tilting module. There are an
indecomposable tilting summand \(D\) of \(T\otimes T^*\) and a
map \(\delta:\kk\to D\) such that
\(\delta\otimes1_T:T\to D\otimes T\) has a left inverse.
Moreover,
\[
 I_T=I_D
     =\Ann_{R_G}H^\bullet(G_1,D)
     =\Ann_{R_G}(R_G\delta).
\]
\end{lemma}

\begin{proof}
Decompose \(T\otimes T^*=\bigoplus_iD_i\), and let
\(\delta_i:\kk\to D_i\) be the components of coevaluation.
Evaluation gives maps \(s_i:D_i\otimes T\to T\) with
\[
                \sum_i s_i(\delta_i\otimes1_T)=1_T.
\]
The finite-dimensional ring \(\End_G(T)\) is local.
Its nonunits form an ideal, so at least one summand in this sum
is invertible. Replacing the corresponding \(s_i\) by an
invertible multiple gives \(s(\delta\otimes1_T)=1_T\).

For \(a\in H^{2n}(G_1,\kk)\), write \(a_T\) for its central
action on \(T\). Tensoring the class
\(a\delta\in\Ext^{2n}_{G_1}(\kk,D)\) with \(T\) gives
\[
 s[2n]\circ\bigl((a\delta)\otimes1_T\bigr)=a_T,
\]
because \(s(\delta\otimes1_T)=1_T\). Thus \(a\delta=0\)
implies \(a_T=0\). Conversely, \(a_T=0\) implies
\(a_{T\otimes T^*}=a_T\otimes1_{T^*}=0\); restriction to
the summand \(D\), followed by composition with \(\delta\),
gives \(a\delta=0\). Hence \(I_T=\Ann(R_G\delta)\).
The retractions
\[
                 D\mid T\otimes T^*,\qquad T\mid D\otimes T
\]
give \(I_T=I_D\). Finally,
\[
 I_D\subseteq\Ann H^\bullet(G_1,D)
        \subseteq\Ann(R_G\delta)=I_T,
\]
which proves all equalities.
\end{proof}

The nonzero map \(\delta\) puts \(D\) in the principal linkage
component. Write \(D=T_p(d\bullet_p0)\), where \(d\in W_{\mathrm{aff}}\)
is minimal in \(Wd\). Since \(\Hom_G(\kk,D)\ne0\), the element
\(d\) is also minimal in \(dW\), and hence in \(WdW\),
by \cite[Lemmas~8.7--8.8]{AHR}.
The relative support theorem and its ordinary-cell identification
\cite[Theorem~8.1 and Remark~8.2]{AH}, together with
Lemma~\ref{lift:anchor}, give
\begin{equation}\label{lift:anchororbit}
          V_{G_1}(T)=V_{G_1}(D)
                    =\iota\overline{\cO_d}.
\end{equation}

\subsection{Specialization of the entire parity object}
At the fixed prime \(p>h\), choose a Bott--Samelson object containing
the exotic parity object of the given principal-block tilting.
Its degree-zero endomorphism algebra is finite-dimensional over
\(\mathbb F_p\) and splits over a finite extension. Over such an
extension choose an indecomposable summand whose base change is
the given parity object. Lift its primitive idempotent over a
complete discrete valuation ring \(\mathbb O\), finite over
\(\ZZ_p\), to obtain a summand of the integral Bott--Samelson
object. Choose embeddings of its
fraction field into \(\CC\) and its residue field into \(\kk\).
Extension along the latter recovers an isomorphic geometric object.
Its standard-Hom modules are finite free and commute with base
change. Simultaneous integral representatives for nilpotent orbits
can be chosen over such a ring. These assertions follow from
\cite[Corollaries~3.4 and~3.6, the proof of Lemma~3.11,
Lemma~4.5, and \S4.4]{AHR}.

\begin{lemma}\label{lift:specialization}
For the summand \(D\) of Lemma~\ref{lift:anchor},
\[
                 \iota V_{u_q}\bigl(Q(D)\bigr)
                         \subseteq V_{G_1}(D).
\]
\end{lemma}

\begin{proof}
Let \(\mathcal E_{\mathbb O}\) be an integral exotic parity lift
of the object corresponding to \(D\).
Its characteristic-zero fiber is a finite direct sum of
indecomposable exotic parity objects, with diagonal grading shifts.
For every standard object \(\Delta_{\mathbb O}(\mu)\), the groups
\[
 \Hom\bigl(\Delta_{\mathbb O}(\mu),
                   \mathcal E_{\mathbb O}\langle n\rangle[n]\bigr)
\]
are free and compatible with both fibers. Indeed this holds for
the Bott--Samelson object and passes to the image of its lifted
idempotent. The degrading equivalences identify the finite sums of these
ranks with the corresponding standard-filtration multiplicities.
Thus the entire generic fiber has quantum character
\(\ch D\), and its quantum image is \(Q(D)\).
The principal root-lattice component satisfies the equivariance
condition in the quantum comparison
\cite[Proposition~9.1 and Remark~9.2]{AHR}.

Write \(\widetilde\pi\) for the Springer map over \(\mathbb O\).
After forgetting equivariance, consider
\[
 \mathcal K_{\mathbb O}
    =R\widetilde\pi_*
         R\mathcal Hom(\mathcal E_{\mathbb O},\mathcal E_{\mathbb O}).
\]
The Springer scheme over \(\mathbb O\) is regular, so
\(\mathcal E_{\mathbb O}\) is perfect. The map is proper and
\(\mathcal K_{\mathbb O}\) is a bounded coherent complex.
For a simultaneous integral nilpotent representative
\(x:\Spec\mathbb O\to\cN_{\mathbb O}\),
its derived pullback is a bounded-above pseudo-coherent complex
over \(\mathbb O\), with finitely generated cohomology in each
degree. The integral Springer scheme and nilpotent cone are flat
over \(\mathbb O\), so their scalar-change squares are
Tor-independent. Proper base change identifies the generic and
special fibers of this pullback with the pullbacks of the respective
self-Hom pushforwards. If its special fiber were zero, derived
Nakayama over \(\mathbb O\) would make the pullback zero, and hence
its generic fiber zero. Therefore every nonzero generic fiber has
nonzero special fiber.

The self-Hom of each generic indecomposable summand is a direct
summand of the self-Hom of the whole generic object. Hence the
support of every such summand specializes into the special
self-extension support. The modular and quantum coherent
support comparisons identify these supports with the two sides
of the asserted inclusion.
\end{proof}

\begin{theorem}\label{lift:whole}
For every tilting \(G\)-module \(M\),
\[
                   V_{G_1}(M)
                       =\iota V_{u_q}\bigl(Q(M)\bigr).
\]
\end{theorem}

\begin{proof}
First let \(M=T\) be indecomposable, and choose \(D\) as above.
The top quantum tilting \(T_q(d\bullet_p0)\) occurs in
\(Q(D)\) with multiplicity one. Quantum support theory gives
\[
                    \overline{\cO_d}\subseteq V_{u_q}(Q(D)).
\]
Together with Lemma~\ref{lift:specialization} and
\eqref{lift:anchororbit}, this proves
\(\iota V_{u_q}(Q(D))=V_{G_1}(T)\).
The objectwise identities \eqref{lift:character} transfer the two
retractions in Lemma~\ref{lift:anchor} to quantum tilting modules:
\[
 Q(D)\mid Q(T)\otimes Q(T)^*,\qquad
 Q(T)\mid Q(D)\otimes Q(T).
\]
For quantum modules \(A,B\), the central cohomology action on
\(A\otimes B\) is obtained by tensoring the action on \(A\)
with \(1_B\), so \(V_{u_q}(A\otimes B)\subseteq V_{u_q}(A)\).
Apply this inclusion and summand monotonicity to the two
retractions to obtain \(V_{u_q}(Q(T))=V_{u_q}(Q(D))\).
For arbitrary \(M\), take its finite decomposition into
indecomposable tiltings and use the direct-sum formula for support.
\end{proof}

\begin{corollary}\label{lift:transitions}
If
\[
                     {}^pN_w=\sum_x m_{x,w}(v)N_x,
\]
then
\[
 V_{G_1}\bigl(T_p(w\bullet_p0)\bigr)
      =\bigcup_{m_{x,w}\ne0}\iota\overline{\cO_x}.
\]
In particular, it contains \(\iota\overline{\cO_w}\).
\end{corollary}

\begin{proof}
The Laurent polynomials \(m_{x,w}\) have nonnegative integral
coefficients, and \(m_{w,w}=1\). Their values at \(1\) are the
quantum summand multiplicities in \(Q(T_p(w\bullet_p0))\).
Apply Theorem~\ref{lift:whole} and the quantum support formula.
\end{proof}


\section{Actual character operators and coefficient ideals}
\label{sec:operators}

All vector spaces and algebras in this section are over \(\CC\).
The characteristic \(p\) remains the fixed modular characteristic.
Put
\[
 R=\CC[X],\qquad A=R^W,\qquad
 \Delta=\sum_{w\in W}\det(w)e^{w\rho},\qquad
 \psi_p(e^\nu)=e^{p\nu}.
\]
Multiplication by \(\Delta\) identifies the character ring \(A\)
with the anti-invariants \(R^{\det}\).
An \emph{actual character operation} is tensoring with a modular
tilting module, projection to a linkage component, or a composite
of these operations. We take their complex linear span only after
they have been applied to actual modules.

\subsection{The large operator algebra}
Let \(\mathscr B\) be the operator algebra on \(R^{\det}\)
generated by multiplication by \(A\) and by the projections onto
\(W\)-orbits of residues in \(X/pQ\).
The shift by \(\rho\) has already been incorporated in the
numerator model. These are exactly the available linkage
projections, with a projection understood as the sum of categorical
block projections when necessary. Since tilting characters form
a basis of \(A\), multiplication by any element of \(A\) is a
linear combination of actual tensor operations.

Set
\[
 R_0=\CC[pQ],\qquad
 D_0=R\rtimes\Hom(X/pQ,\CC^\times),\qquad E_0=D_0^W.
\]
Fourier projections onto individual residue classes, followed
by multiplication by Laurent monomials, give all matrix units.
Consequently
\begin{equation}\label{op:matrix}
                       D_0=\End_{R_0}(R).
\end{equation}
The action of \(E_0\) on \(R^{\det}\) is faithful. To see this,
let \(e_{\det}=|W|^{-1}\sum_w\det(w)w\) in \(D_0\rtimes W\).
The corner \(e_{\det}(D_0\rtimes W)e_{\det}\) is identified
with \(E_0\) by \(a\mapsto ae_{\det}\).
Distinct automorphisms of the fraction field of \(R\) are linearly
independent over that field, so the crossed product acts
faithfully on \(R\). If \(a\in E_0\) kills \(R^{\det}\), then
\(ae_{\det}\) kills \(R\); its identity-\(W\) coefficient gives
\(a=0\). In particular, equalities of the stated character
operators are equalities in \(E_0\).

\begin{proposition}\label{op:full}
For \(p>h\), the actual operator algebra is \(E_0\).
\end{proposition}

\begin{proof}
Let \(f\) be the principal linkage projector. Since \(0\) lies
in the fundamental alcove, the weights \(w\rho\) are distinct
modulo \(pQ\), and
\[
                 fR=\bigoplus_{w\in W}R_0e^{w\rho}.
\]
This is the left regular module of \(R_0\rtimes W\).
It follows that
\begin{equation}\label{op:corner}
 fE_0f=\End_{R_0\rtimes W}(fR)
             \cong(R_0\rtimes W)^{\mathrm{op}}.
\end{equation}
Contracting \(pQ\) to \(Q\), this is the opposite affine group
algebra. On anti-invariants the corresponding map is
\[
 g\longmapsto
 \Delta^{-1}\sum_{w\in W}\det(w)e^{w\rho}\psi_p(wg),
                   \qquad g\in\CC[Q].
\]
Under the antispherical identification, right translation by
\(\nu\) acts by multiplication by \(e^\nu\), while a finite
Weyl element acts by its determinant times the inverse
polynomial action. The wall-crossing formula
\cite[\S7.2, equation~(7.1)]{AHR} is therefore precisely
\(\Theta_s=1+s\). Subtracting the identity obtains every
affine simple reflection, and these generate the affine group
algebra. Thus \(f\mathscr Bf=fE_0f\).

It remains to prove that \(f\) is full in \(\mathscr B\).
Represent each linkage class by an integral point \(\mu\)
in the closed fundamental alcove, and let \(W_J\) be its
finite affine stabilizer. The representative \(\mu\) need
not be dominant. Translation out of the \(\mu\)-block and
back has character
\begin{equation}\label{op:translation}
                      T_0^\mu T_\mu^0=|W_J|\id.
\end{equation}
Indeed, for a standard character with strongly minimal
double-coset label \(y\), translation out has the standard
characters with labels \(yz\), \(z\in W_J\), each once;
translation back sends each to the original standard
character. This is the translation principle
\cite[\S2.5(a),(b), following equation~(2.4)]{ARICM}.
On characters, translation is multiplication by the character
of a finite-dimensional module, preceded and followed by linkage
projections. That character belongs to \(A\), which is spanned
by tilting characters. Its translation operator therefore lies
in \(\mathscr B\). Hence, writing \(P_\mu\) for the
linkage projector,
\[
          P_\mu=|W_J|^{-1}T_0^\mu fT_\mu^0
                        \in\mathscr Bf\mathscr B.
\]
There are finitely many residue orbits. Summing gives
\(1=\sum_i b_i f c_i\), with \(b_i,c_i\in\mathscr B\).
For any \(x\in E_0\),
\[
                 x=\sum_{i,j}b_i(f c_i x b_j f)c_j.
\]
The middle factor belongs to \(fE_0f=f\mathscr Bf\).
Thus \(x\in\mathscr B\), as required.
\end{proof}

\subsection{The small determinant corner}
Put \(R_p=\CC[pX]\) and
\[
 D=\End_{R_p}(R)
   =R\rtimes\Hom(X/pX,\CC^\times),\qquad
 \mathscr S=D\rtimes W.
\]
Let
\[
                 Z=\Hom(X/Q,\CC^\times),
       \qquad \tau_z(e^\lambda)=z(\lambda)e^\lambda
                     \quad(z\in Z).
\]
Every prime divisor of \(|X/Q|\) is at most \(h\), so
\(p\) is prime to \(|Z|\). The subgroups
\(\Hom(X/pX,\CC^\times)\) and \(Z\) of
\(\Hom(X/pQ,\CC^\times)\) have coprime orders and
their product has order \(|X/pQ|\). Consequently
\begin{equation}\label{op:central-decomposition}
 \begin{aligned}
 \Hom(X/pQ,\CC^\times)
       &=\Hom(X/pX,\CC^\times)\times Z,\\
 E_0&=D^W\rtimes Z.
 \end{aligned}
\end{equation}
For the second equality, first write \(D_0=D\rtimes Z\).
The Weyl group acts trivially on \(X/Q\), so taking
\(W\)-invariants coefficientwise in the \(Z\)-basis gives
\((D\rtimes Z)^W=D^W\rtimes Z\).

\begin{lemma}\label{op:rho}
The weights \(w\rho\), \(w\in W\), are pairwise distinct
modulo \(pX\).
\end{lemma}

\begin{proof}
If \(w\rho-\rho=p\nu\), the extended affine element
\(t_{-\nu}w\), acting with translation scale \(p\), fixes
\(\rho\) in the unshifted fundamental alcove.
It therefore belongs to the stabilizer \(\Omega\) of that
alcove. The affine wall coordinates of \(\rho\) are
\[
                         (p-h+1,1,\ldots,1).
\]
The affine coordinate is the unique coordinate greater
than \(1\). An element of \(\Omega\) fixing \(\rho\)
must fix the affine wall and its opposite vertex \(0\).
It then has zero translation part; an alcove-preserving
element of \(W\) is the identity. This proves the assertion
in an irreducible root system, and products follow
factor by factor.
\end{proof}

\begin{proposition}\label{op:coefficient}
There is an inclusion-preserving bijection between
character subspaces \(J\subset A\) stable under actual
tensor operations and linkage projections, and ideals
\(I\subset R\) stable under \(W\) and all central
translations \(\tau_z\), \(z\in Z\). For each such subspace,
\begin{equation}\label{op:coefficient-formula}
                    \Delta J=(R\psi_p(I))^{\det}.
\end{equation}
In particular, this construction applies to the modular and
quantum support subspaces. It is an equality of modules and
ideals, including their completions.
\end{proposition}

\begin{proof}
By Lemma~\ref{op:rho}, the module \(R\) contains the
\(R_p\rtimes W\)-stable direct summand
\[
              \bigoplus_{w\in W}R_p e^{w\rho}
                    \cong R_p\otimes_\CC\CC[W].
\]
The right-hand side is the regular module of \(R_p\rtimes W\).
Moreover \(R\) is projective over this skew group ring:
it is free over \(R_p\), and a splitting can be averaged
over \(W\). It is thus a projective generator, as is its
determinant twist. Equivariant matrix Morita equivalence
now says that \(e_{\det}\) is full in \(\mathscr S\).

A submodule of the natural \(D=\End_{R_p}(R)\)-module \(R\)
has the form \(R I_p\) for a unique ideal \(I_p\subset R_p\).
It is \(\mathscr S\)-stable precisely when \(I_p\) is
\(W\)-stable. Fullness of \(e_{\det}\) gives a bijection
between these submodules and the submodules of
\(R^{\det}\) for its corner \(D^W\).
Transport \(I_p\) through \(\psi_p:R\to R_p\).
This proves \eqref{op:coefficient-formula}, its uniqueness,
and preservation of inclusions for \(D^W\)-submodules.
For \(z\in Z\), one has
\[
 \tau_z(\Delta)=z(\rho)\Delta,
       \qquad \tau_z\psi_p=\psi_p\tau_{z^p}.
\]
Multiplication by the nonzero scalar \(z(\rho)\) preserves
each subspace, and \(z\mapsto z^p\) permutes \(Z\).
Thus the character submodule is \(Z\)-stable precisely when
its coefficient ideal is \(Z\)-stable.
Proposition~\ref{op:full} and
\eqref{op:central-decomposition} now give the stated
correspondence for all actual operators.

All rings are Noetherian, and the modules in question
are finite over \(R_p^W\). Hence the module and ideal
identities commute with flat completion.
\end{proof}

\begin{remark}\label{op:extended}
In the aggregate principal component modulo \(pX\),
the coefficient map is
\[
 R\longrightarrow A,\qquad
 g\longmapsto
 \Delta^{-1}\sum_{w\in W}\det(w)e^{w\rho}\psi_p(wg).
\]
It is the extended antispherical polynomial model
\[
 \operatorname{sgn}\otimes_{\CC[W]}\CC[W_{\mathrm{ext}}]
        \longrightarrow R,\qquad
       1\otimes t_\nu w\longmapsto\det(w)e^{w^{-1}\nu}.
\]
The length-zero components are realized by translation
equivalences between regular linkage classes. Their character
operators belong to \(\mathscr B\) by the same multiplication
and linkage-projection formula.
\end{remark}

\subsection{The exact local tensor operation}
Write \(\mathbb T=\Spec R\), put
\(Y=\Hom_{\ZZ}(X,\ZZ)\), and write \(y^\lambda=e^\lambda(y)\).
For \(y\in\mathbb T\), let
\(M=W_y\) and \(S_y=\widehat{\mathcal O}_{\mathbb T,y}\).
The centralizer of \(y\) in \(G_{\CC}\) is connected,
since the ambient derived group is simply connected.
Thus \(M\) is the reflection group of the
roots \(\alpha\) with \(\alpha(y)=1\).
Logarithmic coordinates \(u\in Y\otimes_{\ZZ}\CC\), defined by
\[
         e^\lambda(y\exp u)
             =y^\lambda\exp\langle\lambda,u\rangle,
\]
identify \(S_y\) with the power-series ring on this vector
space, carrying the natural linear action of \(M\).

If \(t^p=y\), then \(W_t\subseteq M\). Denote this subgroup
by \(L_t\), and denote its linear reflection discriminant
by \(\Delta_{L_t}\).
For two operator-stable character families with coefficient
ideals \(I,J\), let \(I\star J\) be the coefficient ideal
of the operator closure of their actual tensor products.

\begin{proposition}\label{op:tensor}
In the completed local ring at \(y\),
\begin{equation}\label{op:tensor-formula}
 \widehat{(I\star J)}_y
   =\sum_{t^p=y\;/M} S_y M\!\left[
      \Delta_{L_t}
       (\widehat I_y:\Delta_{L_t})^{L_t}
       (\widehat J_y:\Delta_{L_t})^{L_t}\right].
\end{equation}
The notation on the right means the ideal generated by the
\(M\)-translates of all the indicated products.
\end{proposition}

\begin{proof}
Let \(P\subset A\) be the character span of the tensor
products. Both input character spaces are \(Z\)-stable by
Proposition~\ref{op:coefficient}, and \(\tau_z\) is an
algebra automorphism of \(A\). Hence \(P\), and therefore
\(\Delta P\), is \(Z\)-stable. Since \(Z\) normalizes
\(D^W\), the submodule \(D^W(\Delta P)\) is also
\(Z\)-stable. Equation~\eqref{op:central-decomposition}
gives
\[
                         E_0(\Delta P)=D^W(\Delta P).
\]
It therefore suffices to compute the determinant-corner closure.

Complete first over the \(W\)-orbit of \(y\) in the base
torus. The characteristic-zero \(p\)-power map is finite
etale and splits over the completion into its \(p\)-th-root
local factors. In the factor at \(t\), an anti-invariant
numerator is an \(L_t\)-anti-invariant element of
\(\widehat I_y\). The Weyl numerator has the form
\[
                         u_t\Delta_{L_t},
\]
where \(u_t\) is an invertible \(L_t\)-invariant series:
the vanishing roots give the discriminant, the other
factors are units, and both numerator and discriminant
transform by the same determinant character.
Thus the local character module is
\[
                   u_t^{-1}(\widehat I_y:\Delta_{L_t})^{L_t}.
\]
The analogous expression holds for \(J\).
Multiplying characters and restoring one Weyl numerator
gives the term in \eqref{op:tensor-formula}, up to the
invariant unit \(u_t^{-1}\). That unit can be absorbed
in either invariant colon module.

The matrix algebra \(\End_{R_p}(R)\) extracts every
coefficient component; after the etale splitting, this
is the same as extraction of every root factor.
Weyl saturation gives the outer \(M\)-span. Completion
commutes with these products and images because all
modules are finite over the invariant base. Their image
submodules are adically closed, proving
\eqref{op:tensor-formula}.
\end{proof}

\begin{corollary}\label{op:retention}
Suppose a source at \(y\) contains a copy of an irreducible
\(M\)-module \(E\). Let \(L=W_t\) occur for a \(p\)-th
root of \(y\). If a second source contains \(\Delta_L\)
and \(\Res^M_L E\) contains \(\det_L\), their tensor
source retains a copy of \(E\). It retains the whole
\(E\)-isotypic ideal if the first source contains that
ideal. Its support is bounded by the intersection of
the two source bounds.
\end{corollary}

\begin{proof}
Choose a nonzero \(L\)-anti-invariant vector \(g\) in
the given copy. It has the form \(\Delta_L h\) with
\(h\in S_y^L\). The \(L\)-term of
\eqref{op:tensor-formula} contains
\(\Delta_L h\cdot1=g\).
Its \(M\)-translates give the whole copy. Apply this
argument in every degree for an entire isotypic ideal.
The support assertion follows from tensor-product
support for \(G_1\) and Theorem~\ref{lift:whole}.
\end{proof}

\subsection{The two support character spaces}
For a closed nilpotent downset \(\cC\) in characteristic zero,
define
\[
 \begin{split}
 J^q_{\cC}&=\operatorname{span}_{\CC}
   \{\ch T_q(\lambda):V_{u_q}(T_q(\lambda))\subseteq\cC\},\\
 J^+_{\cC}&=\operatorname{span}_{\CC}
   \{\ch T_p(\lambda):
          V_{u_q}(Q(T_p(\lambda)))\subseteq\cC\}.
 \end{split}
\]
The whole-lift theorem also describes the second space
using modular support in \(\iota\cC\).
Both are coordinate subspaces in their respective
tilting bases and are stable under actual operations.
Let \(I_{\cC}\) and \(I^+_{\cC}\) be the coefficient ideals
corresponding to \(J^q_{\cC}\) and \(J^+_{\cC}\), respectively. Then
\begin{equation}\label{op:basic-inclusion}
                          I^+_{\cC}\subseteq I_{\cC}.
\end{equation}
In the extended antispherical model,
\(I_{\cC}\) is the coefficient image at \(v=1\) of the
ordinary two-sided based ideal for \(\cC\).
This follows by applying the quantum support theorem
to its canonical antispherical basis and the
coefficient identification of Remark~\ref{op:extended}.
The next section describes this ideal near each
semisimple point.


\section{Ordinary cell ideals and Springer generators}
\label{sec:ordinary}

\subsection{Finite generation at parameter one}
Let \(J\) be the asymptotic algebra of the equal-parameter
affine Hecke algebra. We use its usual basis \(t_w\).
Write \(C_xC_y=\sum_z h_{x,y,z}(v)C_z\). Lusztig's
\(a\)-function is defined by
\[
 a(z)=\min\{n\geq0:v^n h_{x,y,z}(v)\in\ZZ[v]
                              \text{ for all }x,y\};
\]
its common value on a two-sided cell \(\mathbf c\) is
denoted by \(a(\mathbf c)\).
For a finite standard parabolic subgroup \(W_I\), let
\(J^I\) be its finite asymptotic subalgebra.
Over \(\CC\), Xi's finite-parabolic generation theorem
\cite[Theorem~3.1]{Xi07} gives
\begin{equation}\label{ord:xi}
                    J_{\CC}
                     =\sum_{I:\,W_I\text{ finite}}J_{\CC}J^I_{\CC}J_{\CC}.
\end{equation}

The statement applies to the affine and extended groups
used here. The maximal extended algebra is
the crossed product of the affine algebra by its
length-zero group \(\Omega\). Conjugation by \(\Omega\)
permutes the finite standard parabolics. The ideal generated
by their affine subalgebras is therefore \(\Omega\)-stable.
Equation~\eqref{ord:xi} in the crossed product implies
the same equality in its identity homogeneous component.
It then implies the equality in every intermediate extended
group. The argument also applies to products.

\begin{lemma}\label{ord:switch}
Let \(B\) be a unital algebra with multiplication \(*\).
Suppose a second associative multiplication \(\mu\) on its
underlying vector space satisfies the two mixed
associativity identities
\[
 \mu(x*y,z)=x*\mu(y,z),\qquad
 \mu(x,y*z)=\mu(x,y)*z.
\]
Writing \(e\) for the \(*\)-unit and \(d=\mu(e,e)\),
one has \(\mu(x,y)=x*d*y\).
Suppose unital subalgebras \(S_i\subset B\), with units
\(e_i\), generate \(B\) as a \(*\)-ideal, and that
\(d_i=e_i*d*e_i\) is invertible in \(S_i\).
Then the same subspaces generate the whole vector space
as a \(\mu\)-ideal.
\end{lemma}

\begin{proof}
The first assertion follows by inserting \(e\) into
the mixed identities. Let \(u_i=d_i^{-1}\) in \(S_i\).
Since \(u_i=e_i*u_i=u_i*e_i\),
\[
 u_i*d*e_i*d*u_i=u_i*d_i*d_i*u_i=e_i.
\]
Choose a finite expression \(e=\sum_jb_j*e_{i_j}*c_j\).
For every \(x\in B\),
\[
 \begin{aligned}
 &\sum_j\mu\bigl(x*b_j*u_{i_j},
            \mu(e_{i_j},u_{i_j}*c_j)\bigr)\\
 &\qquad=\sum_jx*b_j*u_{i_j}*d*e_{i_j}*d*u_{i_j}*c_j\\
 &\qquad=\sum_jx*b_j*e_{i_j}*c_j=x.
 \end{aligned}
\]
This is an expression in the \(\mu\)-ideal generated
by the \(S_i\).
\end{proof}

\begin{proposition}\label{ord:finite-generation}
Let \(\mathscr U\) be a downset of ordinary affine
two-sided cells. At \(v=1\), its based ideal is generated
by its intersections with the finite standard parabolic
Hecke algebras:
\begin{equation}\label{ord:finite-generation-formula}
 \cH_{\mathscr U}(1)
   =\sum_{I:\,W_I\text{ finite}}
      \CC[W_{\mathrm{ext}}]\,
       \operatorname{span}_{\CC}
         \{C_x(1):x\in W_I\cap\mathscr U\}\,
      \CC[W_{\mathrm{ext}}].
\end{equation}
Each finite intersection is a sum of complete
matrix blocks of \(\CC[W_I]\).
\end{proposition}

\begin{proof}
For a two-sided cell \(\mathbf c\), take its exact
ordinary layer
\(\cH_{\leq\mathbf c}/\cH_{<\mathbf c}\).
Identify its basis with the asymptotic cell algebra
\(J_{\mathbf c}\). The equal-parameter bimodule identity
\cite[\S2.1(d)]{Xi07} gives
\(\mu(x*y,z)=x*\mu(y,z)\) on each \(a\)-layer.
The common anti-involution
\(t_w\mapsto t_{w^{-1}}\), \(C_w\mapsto C_{w^{-1}}\)
gives \(\mu(x,y*z)=\mu(x,y)*z\).
P4 and P11 restrict these identities to the exact cell
layer: every output cell is below the input cell, and
equality of \(a\)-values forces the two cells to coincide.
Thus Lemma~\ref{ord:switch} applies to \(J_{\mathbf c}\).

Projecting \eqref{ord:xi} to \(J_{\mathbf c}\) gives
generation by
\[
 S_{I,\mathbf c}
       =\operatorname{span}_{\CC}
          \{t_w:w\in W_I\cap\mathbf c\}.
\]
Finite-parabolic compatibility of the Kazhdan--Lusztig
structure constants and equality of intrinsic and ambient
\(a\)-values (property P12) identify this space with a
direct sum of finite intrinsic cell algebras,
with its own asymptotic unit \(e_{I,\mathbf c}\).
At \(v=1\), the ordinary product on the same vector
space is the quotient of the two ideals
\[
 \CC[W_I]\cap\cH_{\leq\mathbf c}(1),\qquad
 \CC[W_I]\cap\cH_{<\mathbf c}(1).
\]
The group algebra \(\CC[W_I]\) is semisimple.
Its indicated ideal quotient therefore has a unit \(f_I\).
If its product is \(x*d_I*y\), substituting the
asymptotic unit in the ordinary unit identities gives
\[
                    f_I*d_I=e_{I,\mathbf c}=d_I*f_I.
\]
Thus \(f_I\) is the required inverse in the specialized
asymptotic corner.

Lemma~\ref{ord:switch} now gives generation of each
exact ordinary cell layer. Induction through a linear
extension of the finite cell order, with lower cells
first, gives \eqref{ord:finite-generation-formula}.
Finally a two-sided ideal of a finite semisimple
algebra is a sum of its full matrix blocks.
\end{proof}

\subsection{The orbit of a finite source}
If a finite affine parabolic has projected group
\(H\subset W\), a finite two-sided family has a
unique special representation \(F_{\mathrm{sp}}\)
in the standard Springer normalization.
For an irreducible \(H\)-module \(F\), let \(b(F)\) be the
least degree in which \(F\) occurs in the polynomial ring
on the reflection representation of \(H\), or equivalently
in its coinvariant algebra.

\begin{proposition}\label{ord:finite-label}
The ambient affine cell \(\mathbf c\) containing that finite family
has orbit
\[
          \cO\bigl(j_H^W(F_{\mathrm{sp}})\bigr).
\]
Here \(j\) is induction truncated at the smallest
coinvariant degree. It gives the Springer
representation of a trivial local system. The Springer-fiber
dimension of its orbit is
\[
                     a(\mathbf c)=b(F_{\mathrm{sp}}).
\]
Before applying this rule, a family in the positive
Hecke convention is twisted by \(\det_H\).
\end{proposition}

\begin{proof}
First pass to the adjoint quotient, which has the same affine
Coxeter group and finite standard parabolics. In this setting
Lusztig defines the orbit by truncated induction in
\cite[\S6.5]{LusztigIV}, and identifies its Springer
fiber dimension with the finite \(a\)-value.
The finite asymptotic module occurs in a simple
ambient asymptotic module by \cite[\S5.4]{LusztigIV}.
The multiplicity persists in its generic Hecke
counterpart by \cite[\S5.6(b)]{LusztigIV}.
Theorem~4.8 of that paper assigns the ambient cell
and its \(a\)-value to the latter module.
Its Lemma~7.2 puts the associated nilpotent element
in the closure of the orbit defined in \S6.5,
and puts it in that orbit when the Springer
fiber dimensions agree. P12 supplies that equality.
Sections~4.10--4.12 of \cite{LusztigIV} extend the classification
from the adjoint case to the affine and extended groups of the
given root datum. The length-zero group acts trivially on affine
two-sided cells, and the orbit labels correspond under the central
isogeny. The finite Weyl group, Springer fibers, and their
trivial-local-system representations are unchanged. Thus the
same truncated-induction label applies to the present group.
The determinant twist is the positive-normalization
convention already fixed above.
\end{proof}

\subsection{The local support containment}
Let \(y\in\mathbb T\), \(M=W_y\),
\(G_y=Z_{G_{\CC}}(y)\), and
\(\mathfrak g_y=\operatorname{Lie}(G_y)\). Let
\(\cC_y=\cC\cap\cN(\mathfrak g_y)\).
For \(E\in\Irr(M)\), write \(\cO_M(E)\) for its
ordinary Springer orbit. In this notation the
local system is part of the label \(E\), although
the support condition only uses its orbit.
Define the completed Springer downset ideal
\[
 K_{\cC,y}
   =\sum_{\cO_M(E)\subseteq\cC_y}S_y\,S_y[E],
\]
where \(S_y[E]\) is the whole natural
\(E\)-isotypic component. Write \(\mathfrak m_y\) for the
maximal ideal of \(S_y\).

\begin{proposition}\label{ord:containment}
For every downset \(\cC\) and every \(y\in\mathbb T\),
\[
                         \widehat I_{\cC,y}
                                  \subseteq K_{\cC,y}.
\]
Moreover, the completion of the ordinary based ideal for
\(\cC\) is generated by constant matrix blocks in
\(\operatorname{Mat}_{[W:M]}(S_y\rtimes M)\). Every selected
block, expressed in the natural Springer convention, has a label
\(E\) with \(\cO_M(E)\subseteq\cC_y\).
\end{proposition}

\begin{proof}
Xi's theorem \cite[Theorem~1.5]{Xi11} identifies the
rational ordinary based ideal with the image of
equivariant coherent \(K\)-theory of the Steinberg
correspondence supported over \(\cC\). Denote this ideal by
\(J\) and its ambient rational Hecke algebra by \(\mathcal H\).
The complementary Kazhdan--Lusztig basis makes \(\mathcal H/J\)
free over \(\QQ[v,v^{-1}]\). Hence the inclusion induces
an injection
\[
 J/(v-1)J\lhook\joinrel\longrightarrow
                  \mathcal H/(v-1)\mathcal H.
\]
By right exactness of specialization, the supported
\(K\)-theory map onto \(J\) specializes to a surjection onto
\(J/(v-1)J\). Its image in the specialized Hecke algebra is
therefore exactly this embedded ideal.

Put \(n=[W:M]\). Completing the crossed-product algebra
at \([y]\) and splitting the points of \(Wy\) gives
\begin{equation}\label{ord:local-matrix}
 \widehat{R\rtimes W}_{[y]}
       \cong\operatorname{Mat}_{n}(S_y\rtimes M).
\end{equation}
Choose \(r_z\in W\) with \(r_z z=y\) for each \(z\in Wy\).
A finite affine parabolic, projected to \(H\subset W\),
has a rational fixed point \(\xi\in X\otimes_{\ZZ}\QQ\);
its elements are \(t_{\xi-h\xi}h\), with
\(\xi-h\xi\in X\). Write \(u\) for the logarithmic
coordinate at \(y\). The matrix entry from the \(z\)-factor
to the \(hz\)-factor is
\[
 (hz)^{\xi-h\xi}
 \exp\bigl\langle r_{hz}\xi-mr_z\xi,u\bigr\rangle\,m,
       \qquad m=r_{hz}hr_z^{-1}\in M.
\]
Let \(g\) be the diagonal matrix with entries
\(g_z=\exp\langle r_z\xi,u\rangle\).
Conjugation by \(g^{-1}\) on the left and \(g\) on the
right cancels the exponential, since
\(m(g_z)=\exp\langle mr_z\xi,u\rangle\).
The conjugated finite group therefore lies in
\(\operatorname{Mat}_{n}(\CC[M])\), with the residual
scalars \((hz)^{\xi-h\xi}\).

Let \(e_F\in\CC[H]\) be the central idempotent of a full
finite matrix block. In the semisimple algebra
\(\operatorname{Mat}_{n}(\CC[M])\), the two-sided ideal
generated by its image is the direct sum of the blocks
on whose simple modules that image acts nontrivially.
Indeed, a nonzero element of a simple matrix algebra
generates that algebra as a two-sided ideal, and the
central block projections separate the factors.
Extending this equality to
\(\operatorname{Mat}_{n}(S_y\rtimes M)\) shows that the
full completed ideal is generated by the same constant
blocks. Inner conjugation by \(g\) preserves every
two-sided ideal. Proposition~\ref{ord:finite-generation}
now proves constant-block generation for the completed
ordinary based ideal.

Let \(\mathfrak m_{S_y^M}\) be the maximal ideal of the invariant
power-series ring. The central fiber of \eqref{ord:local-matrix} is
\[
 \operatorname{Mat}_{n}\bigl(
   (S_y/\mathfrak m_{S_y^M}S_y)\rtimes M\bigr).
\]
The positive-degree coinvariant ideal is nilpotent, and its quotient
is \(\operatorname{Mat}_{n}(\CC[M])\). This quotient is semisimple,
so the coinvariant ideal is the Jacobson radical. Every selected
constant block therefore survives in the semisimple quotient of
the central fiber.

We next determine a necessary support condition
for a selected block. Apply nonabelian completion
localization to the Springer resolution and its
Steinberg correspondence at \((y,1)\).
Theorem~4.3(a) and Corollary~4.5(b) of \cite{EG}
are natural for the proper map from the closed
supported correspondence. They transport its
image to the fixed supported correspondence
over \(\cC_y\). The convolution
normalization uses inverse normal Euler
classes from the smooth fixed Springer
resolution. These are invertible at \(y\)
and preserve the supported image.

Every component of the fixed flag variety is a
flag variety for the connected reductive group
\(G_y\) \cite[Proposition~8.8.7]{CG}.
The fixed Springer object is thus a
sum of \([W:M]\) copies of the ordinary Springer
sheaf for \(G_y\), all with the same perverse
shift. The total-extension description of the central
Hecke fiber
\cite[Proposition~8.1.5, Lemma~8.6.1 and Theorem~8.6.7]{CG}
applies at \((y,1)\); see also
\cite[Theorem~6.4 and its proof]{Antor}.
It uses the simply connected derived
group of the ambient \(G_{\CC}\).
The maps through
fixed-point \(K\)-theory and Borel--Moore homology
commute with these proper supported maps and with restriction to
an open subset of the base. Thus the image of the supported
correspondence restricts to zero on
\(\cN(\mathfrak g_y)\setminus\cC_y\).

Write this semisimple perverse sheaf as
\[
       \mathcal S_y
          =\bigoplus_{(\cO,\mathscr L)}
               V_{\cO,\mathscr L}
                    \otimes\IC(\overline{\cO},\mathscr L).
\]
On the complement of \(\cC_y\), exactly the
summands with \(\cO\subseteq\cC_y\) vanish.
The other summands remain nonzero and pairwise
nonisomorphic simple perverse sheaves, because
their dense orbits and local systems remain
visible. Hence the kernel of restriction on
degree-zero endomorphisms is
\[
        \bigoplus_{\cO\subseteq\cC_y,\mathscr L}
                   \End(V_{\cO,\mathscr L}).
\]
Negative extensions vanish;
the positive-degree ideal of the finite
total Ext algebra is nilpotent. Its
semisimple quotient is the degree-zero
algebra. The central-fiber isomorphism preserves Jacobson radicals
and induces an isomorphism of the two semisimple quotients.
Consequently, a selected constant block must map into the displayed
restriction kernel. This determines the allowed simple blocks.

In the positive Hecke normalization a
constant Hecke type \(F\) has the standard
Springer type \(F\otimes\det_M\); the
compatibility is recorded in
\cite[Remark~4.1, Theorem~8.2 and \S12]{ABPS}.
The antispherical right polynomial action
is \(f\cdot w=\det(w)w^{-1}f\).
These two twists cancel. The natural
polynomial type \(E\) can therefore be
selected only when
\(\cO_M(E)\subseteq\cC_y\).
If \(e_E\in\CC[M]\) is the central projector onto the
natural polynomial type \(E\), then
\[
                  (S_y\rtimes M)e_ES_y=S_yS_y[E].
\]
Constant-block generation therefore gives
\(\widehat I_{\cC,y}\subseteq K_{\cC,y}\).
\end{proof}

\subsection{Lowest Springer copies generate downsets}
Let \(M\) now be any Weyl group, with reflection
representation \(V\), and put \(S=\CC[V]\).
For an orbit \(\cO\) in its ordinary nilpotent
cone, let \(E_0(\cO)\) be the Springer
representation for the trivial local system.
Put \(d_{\cO}=\dim\mathcal B_{\cO}\).
The proof below shows that \(E_0(\cO)\) first occurs
once in polynomial degree \(d_{\cO}\).
Denote that copy by \(U_{\cO}\).

\begin{proposition}\label{ord:kato}
For every nilpotent downset \(\mathscr D\),
\begin{equation}\label{ord:kato-formula}
 \sum_{\cO_M(E)\subseteq\mathscr D} S\,S[E]
             =\sum_{\cO\subseteq\mathscr D}S\,U_{\cO}.
\end{equation}
This also holds after adding variables on
which \(M\) acts trivially and after
completion at the origin.
\end{proposition}

\begin{proof}
Consider \(B=S\rtimes\CC[M]\).
The natural polynomial module \(S\) is the projective
\(B\)-module with trivial head.
The Springer extension-algebra description and canonical
trace filtration are given by
\cite[Theorems~3.1 and~3.5]{KatoGreen} and
\cite[Theorem~1.8, Remark~1.9, Corollary~3.12 and
Theorem~4.1]{KatoExt}. These results apply to the
ordinary Springer block and its orbit-closure order.

Choose a total order
\(\cO_1,\ldots,\cO_m\) refining closure, with all
orbits of \(\mathscr D\) first.
Let \(e_j\in\CC[M]\) be the sum of the central
matrix-block idempotents for the Springer pairs on
\(\cO_j\), and set
\[
         F_0=0,\qquad F_j=B(e_1+\cdots+e_j)S.
\]
Since each central projector extracts its full isotypic
component, \(F_j\) is exactly the sum of \(S\,S[E]\)
over these first orbits. The proof of
\cite[Theorem~4.1]{KatoExt} constructs the quotients
of a projective by its earlier trace submodules.
Applied to \(S\), it identifies \(F_j/F_{j-1}\)
with a direct sum of shifted modules
\(\widetilde K_{\cO_j,\mathscr L}\).
Explicitly this is the actual kernel
\[
 \ker\bigl(S/F_{j-1}\longrightarrow S/F_j\bigr)
                    =F_j/F_{j-1}
\]
of the consecutive projective trace-quotient maps.
Using full central projectors gives the same trace
submodule as using one primitive projector for each
simple type, since the corresponding matrix units
generate one another under multiplication by \(B\).
Each \(\widetilde K_{\cO_j,\mathscr L}\) is generated
in degree zero by its irreducible Springer head and
is a quotient of the corresponding graded projective.
It is concentrated in nonnegative degrees and is
annihilated by \(e_1,\ldots,e_{j-1}\).
The multiplicities in the trace quotient are given by
Brauer--Humphreys reciprocity.

The trivial Weyl representation occurs in Springer
cohomology exactly once, in \(H^0(\mathcal B_x)\),
and the component group acts trivially on that line
\cite[\S\S2.3 and~2.9]{BM}. Reciprocity therefore gives
\begin{equation}\label{ord:trace-quotient}
       F_j/F_{j-1}\cong
       \widetilde K_{\cO_j,1}\langle d_{\cO_j}\rangle,
\end{equation}
where the shift places the head in polynomial degree
\(d_{\cO_j}\). In particular, that head is a single
copy of \(E_0(\cO_j)\).

To locate its lift inside \(S\), fix \(\cO\) and
choose the order with \(\overline{\cO}\) first.
Every orbit strictly below \(\cO\) has larger
Springer-fiber dimension. Its shifted trace standard
therefore contributes no vector in degrees
\(\leq d_{\cO}\). Every later trace standard is
annihilated by the earlier projector onto
\(E_0(\cO)\). Exactness of this projector on each
graded piece and \eqref{ord:trace-quotient} show that
\(E_0(\cO)\) occurs in \(S\) with multiplicity zero
below degree \(d_{\cO}\) and with multiplicity one
in that degree. This defines \(U_{\cO}\).

Return to the order with \(\mathscr D\) first.
Semisimplicity of \(\CC[M]\) lifts the head in
\eqref{ord:trace-quotient} to \(U_{\cO_j}\subset F_j\).
Since that quotient is generated by its head,
\[
                       F_j=F_{j-1}+S\,U_{\cO_j}.
\]
Induction through the orbits of \(\mathscr D\) proves
\eqref{ord:kato-formula}.
Polynomial extension and completion are flat and
preserve the finite generating sum.
\end{proof}

\begin{lemma}\label{ord:nakayama}
Let \(S=\CC[[V]]\), with maximal ideal
\(\mathfrak m\), and let \(K\) be the
completion of the ideal in
\eqref{ord:kato-formula}.
Suppose \(J\subseteq K\) is an
\(M\)-stable ideal. If, for every
surviving type \(U_{\cO}\) in
\(K/\mathfrak mK\), an element of
\(J\) has nonzero degree-\(d_{\cO}\)
term in that type, then \(J=K\).
\end{lemma}

\begin{proof}
There is a graded equivariant
surjection
\[
                  \bigoplus_{\cO}U_{\cO}
                            \longrightarrow K/\mathfrak mK .
\]
The types \(E_0(\cO)\) are pairwise
nonisomorphic. A surviving type
therefore occurs just once, in its
single displayed degree. Project
the given element of \(J\) to that
type by a finite group average.
Its higher terms are in
\(\mathfrak mK\). The infinite
tail is also there, because this
submodule is adically closed.
Its \(M\)-span fills the indicated
summand of \(K/\mathfrak mK\).
Thus \(J+\mathfrak mK=K\);
Nakayama applied to the finite
module \(K/J\) proves the claim.
\end{proof}

For actual source families with quantum support in \(\cC\), let
\(J_{\mathrm{source},y}\) be the sum of their completed coefficient
ideals. Then
\begin{equation}\label{ord:sandwich}
       J_{\mathrm{source},y}
           \subseteq\widehat I^+_{\cC,y}
           \subseteq\widehat I_{\cC,y}
           \subseteq K_{\cC,y}.
\end{equation}
The first two inclusions are supplied
by actual source support; the last
is Proposition~\ref{ord:containment}.
It is therefore enough to obtain a nonzero degree-\(d_{\cO}\)
component in every surviving generator type \(U_{\cO}\) of
\(K_{\cC,y}/\mathfrak m_yK_{\cC,y}\).


\section{Finite sources, retaining cuts, and globalization}
\label{sec:local-global}

\subsection{From a finite parity object to an actual source}
Let \(H\) be a finite affine parabolic, and suppose a finite
canonical element \(C_x\) is the character of an indecomposable
parity object over the modular field. Thus
\({}^pC_x=C_x\).
Tensor this object with arbitrary Bott--Samelson prefixes and
suffixes, and pass to the antispherical category. The resulting
characters have nonnegative Laurent coefficients in the
\(p\)-canonical basis. At \(v=1\) they are therefore characters
of actual tilting modules
\cite[Lemma~5.8 and Theorem~7.2]{AHR}.
Their ordinary characters belong to the based two-sided ideal
generated by \(C_x\). Hence every indecomposable summand of
their quantum lifts has support in the closure of the ordinary
cell of \(x\). Theorem~\ref{lift:whole} gives the same bound
for these modular tilting modules and their direct summands.
The character action of the fixed parity object lies in the
linear span of Bott--Samelson character actions, since
\(C_s(1)=1+s\).

At \(v=1\), the two-sided ideal of \(\CC[H]\) generated by
\(C_x(1)\) contains exactly the complete matrix blocks
on which \(C_x(1)\) acts nontrivially.
Every finite group element is a product of
\(s=C_s(1)-1\). Hence those matrix blocks are in the
complex span of the stated actual prefixes and suffixes,
with the same support bound. Left multiplication is
performed in the regular Hecke category before passing
to the antispherical module. Thus the complete finite
blocks belong to the same bounded character span.
Its closure under tensor and linkage character operators still
has this support bound, so Proposition~\ref{op:coefficient}
applies to that stable span.

An \emph{actual finite block source} will mean a block
obtained in this manner, with its proven ordinary support
bound. More than one \(p\)-independent canonical vector
may be used to obtain it. The exact-family selection
in the classical construction is an instance of this
definition.

\subsection{The finite trace formula}
Project the finite affine parabolic to \(H\subset W\),
and choose its rational fixed point \(\xi\).
Its elements have the form \(t_{\xi-h\xi}h\),
where \(\xi-h\xi\in X\).
Let \(y\in\mathbb T\) have stabilizer \(M\).
For each \(z\in Wy\), choose \(r_z\in W\) with \(r_z z=y\).
For \(E\in\Irr(M)\), define
\begin{equation}\label{loc:trace}
 \chi_{E,y,\xi}(h)=
       \sum_{\substack{z\in Wy\\hz=z}}
          z^{\xi-h\xi}\,
                    \chi_E(r_zhr_z^{-1}).
\end{equation}

\begin{lemma}\label{loc:compression}
In the standard Springer normalization, a full
\(H\)-matrix block \(F\) acts nontrivially on the simple
constant matrix module labelled by \(E\) in
\eqref{ord:local-matrix} if and only if
\begin{equation}\label{loc:multiplicity}
 m(F,E;y,\xi)=
      \frac1{|H|}\sum_{h\in H}
         \overline{\chi_F(h)}\,\chi_{E,y,\xi}(h)>0.
\end{equation}
When this condition holds, the coefficient ideal of the
source contains the entire completed natural isotypic
ideal \(S_yS_y[E]\).
\end{lemma}

\begin{proof}
After the determinant twists fixed in
Proposition~\ref{ord:containment} cancel, the constant
matrix module is a direct sum of copies of \(E\),
indexed by \(Wy\). The affine element \(t_{\xi-h\xi}h\)
sends the copy at \(z\) to the copy at \(hz\); its
diagonal entry when \(hz=z\) is
\[
                   z^{\xi-h\xi}\,r_zhr_z^{-1}.
\]
Its trace is therefore \eqref{loc:trace}. Changing
\(r_z\) conjugates the corresponding \(M\)-action and
preserves this trace. The character inner product
\eqref{loc:multiplicity} is the multiplicity of \(F\)
in this finite-dimensional \(H\)-module. Hence the
\(F\)-block acts nontrivially exactly when that
multiplicity is positive.

This is Mackey restriction through the full subgroup
\(H\cap r_z^{-1}Mr_z\), with the displayed scalar
character. The constant matrix ideal then contains the
\(E\)-block by semisimplicity. The matrix argument in
Proposition~\ref{ord:containment} extends that inclusion
to the completed algebra, and its action on the natural
polynomial module gives \(S_yS_y[E]\).
\end{proof}

At \(y=1\), formula~\eqref{loc:multiplicity}
reduces to the multiplicity of \(E\) in
\(\Ind_H^W F\). This is also a normalization
check on the determinant twist. The positive
Hecke block used as an actual object is
\(\det_H\otimes F\), while the formula itself
uses standard Springer labels.

\subsection{Native discriminant sources}
An ordinary parabolic \(L\) of \(M\) may occur
as the stabilizer of a \(p\)-th root of \(y\).
The longest element of its corresponding finite
affine stabilizer has a smooth parity object.
Its standard Springer block is \(\det_L\).
If that affine parabolic is not standard,
start with the conjugate standard longest
source and apply the conjugating group elements
on its two sides in the character span.
Writing \(s=C_s(1)-1\) expresses these as
finite combinations of actual Bott--Samelson
operations, preserving the ordinary two-sided support bound.

For the simply laced exceptional full-rank points,
the residual scalar equals \(1\). Normalize the
invariant form so that every root has squared length
\(2\), and use it to identify the weight and cocharacter
spaces in this paragraph. A root sheet is torsion, so
write \(t=\exp(2\pi i\beta)\) with
\(\beta\in Y\otimes_{\ZZ}\mathbb R\).
Put \(Q^\vee=\sum_{\alpha\in\Phi}\ZZ\alpha^\vee\).
Since the ambient group is simply connected, \(Y=Q^\vee\);
thus \(\beta-h\beta\in Q^\vee=Q\) for its stabilizer.
Since \(h\) is orthogonal,
\[
 \exp\bigl(2\pi i(\beta,\beta-h\beta)\bigr)
       =\exp\bigl(\pi i\|\beta-h\beta\|^2\bigr)=1,
\]
because the simply laced root lattice is even.
The same equality holds at \(y=t^p\).
After the exponential gauge is removed,
the local coefficient ideal therefore
contains \(\Delta_L\).
Its support bound is
\[
              \mathcal C_L
                   =\overline{\cO(j_L^W\det_L)}
\]
by Proposition~\ref{ord:finite-label}.
Corollary~\ref{op:retention} permits this bound
to cut an existing source while retaining
every \(E\)-type with
\(\Hom_L(\det_L,\Res^M_L E)\ne0\).

Here is the root-sheet existence argument
for the exceptional full-rank points used below.
Their orders are among \(1,2,3,4,5,6\), hence
prime to \(p\). Choose a \(p\)-th root
\(y_0\) that is a power of \(y\), so \(M\)
fixes \(y_0\). For a standard parabolic
\(L\subset M\), prescribe root pairings
zero on its simple roots and one on the
other simple roots of \(M\), modulo \(p\).
The relevant Cartan and lattice indices
have prime divisors at most \(7\);
they are invertible in the \(E_7,E_8\)
ranges \(p>18,p>30\).
There is consequently a \(p\)-torsion
point \(z\) with these pairings.
For a positive root of \(M\) outside
\(L\), the sum of the prescribed simple
coefficients is between \(1\) and
\(h(M)-1<p\), so does not vanish
modulo \(p\). Thus \(W_{y_0z}=L\).
A root fixing \(y_0z\) must already
fix its \(p\)-th power \(y\), so no
root outside \(M\) intervenes.
Conjugation in \(M\) gives every
ordinary parabolic needed for the cuts.
The classical constructions below
give their root sheets directly in
signed coordinates, including their
nontrivial affine phases.

\begin{proposition}[Finite source criterion]\label{loc:finite-criterion}
Fix \(y\in\mathbb T\).
Suppose that for every local nilpotent
orbit \(\cO\) there is an actual finite
block source \(F\), of bound
\(\mathcal C_F\), and finitely many
retaining cuts \(L_1,\ldots,L_r\)
such that
\[
 m(F,E_0(\cO);y,\xi)>0,\qquad
 \Hom_{L_j}(\det_{L_j},E_0(\cO))\ne0,
\]
and
\begin{equation}\label{loc:cut-bound}
        \mathcal C_F\cap\bigcap_{j=1}^r\mathcal C_{L_j}
             \subseteq
       \overline{G_{\CC}\cdot\cO}.
\end{equation}
Then \(\widehat I^+_{\cC,y}=\widehat I_{\cC,y}\)
for every downset \(\cC\).
It is also enough to construct the
nonzero minimum jets in
Lemma~\ref{ord:nakayama} by actual
finite tensor source words with
these bounds.
\end{proposition}

\begin{proof}
Lemma~\ref{loc:compression} supplies
the entire \(E_0(\cO)\)-isotypic ideal
from \(F\). Each cut retains it by
Corollary~\ref{op:retention}, while
intersecting the source bounds.
Thus every minimum generator for
the local downset \(\cC_y\) lies
in \(\widehat I^+_{\cC,y}\).
Use Proposition~\ref{ord:kato}
and the containment
\eqref{ord:sandwich}.
For the minimum-jet formulation, apply
Lemma~\ref{ord:nakayama} to the
same sandwich.
\end{proof}

\subsection{Central translation}
\begin{lemma}\label{loc:center}
The coefficient ideals of actual
finite source words, at their
specified support bounds, are
stable under the finite center
\(Z=\Hom(X/Q,\CC^\times)\).
The same is true of the ordinary
cell-downset coefficient ideals.
\end{lemma}

\begin{proof}
Take the actual-operator closure of each finite source
word at its proved support bound. Tensoring and linkage
projection preserve that bound, so its character space
is an \(E_0\)-submodule. Proposition~\ref{op:coefficient}
makes its coefficient ideal invariant under \(Z\).
The ordinary cell-downset ideal corresponds to the
operator-stable quantum support space \(J^q_{\cC}\),
so the same proposition applies.
\end{proof}

\subsection{Constancy and the finite full-rank test}
Stratify \(\mathbb T\) by the
connected components of
intersections of root hypertori
\(\alpha(y)=1\), with all further
root hypertori removed.
This is a finite stratification.
On a stratum the subgroup \(M=W_y\) is constant.

For a fixed finite affine source,
and \(h\) in a fixed intersection
with \(M\), the function
\[
                            y\longmapsto y^{\xi-h\xi}
\]
is a regular Laurent monomial.
If \(h\) has order \(r\), the
product of its \(r\) translates
telescopes to \(1\).
Since \(h\) fixes \(y\), this
function is an \(r\)-th root
of unity. It is therefore
constant on the connected
stratum. The full finite trace
formula and its exponential
gauge give one fixed completed
ideal in logarithmic
coordinates throughout that
stratum.

This property is preserved by
finite sums and finite tensor
words. To see the tensor step,
pull back to the finite etale
\(p\)-power cover. For a root
of \(M\), its value on a root
sheet is in \(\mu_p\), hence
is locally constant. A root
outside \(M\) cannot fix a
sheet. Thus the multiset of
the groups \(W_t\) is locally
constant; monodromy can only
permute the sheets. Formula
\eqref{op:tensor-formula}
sums over all of them and
is consequently constant as
an ideal in the common
logarithmic coordinate ring.
The sum includes every root-sheet
stabilizer. The retaining cuts
use the ordinary parabolics
specified in their construction.

\begin{lemma}\label{loc:boundary}
The closure of each root-stabilizer
stratum contains a point whose
root stabilizer has full rank.
\end{lemma}

\begin{proof}
Write the closure as a connected subtorus coset
\(a\mathbb T_0\), and put \(\ell=\operatorname{rank}X\).
Choose independent roots \(\alpha_1,\ldots,\alpha_r\)
that equal \(1\) on this coset and span its normal space.
Extend them to a full-rank set
\(\alpha_1,\ldots,\alpha_\ell\).
The restrictions of \(\alpha_{r+1},\ldots,\alpha_\ell\)
to \(\mathbb T_0\) are independent and span its rational
character space. They define an isogeny
\[
 \mathbb T_0\longrightarrow(\CC^\times)^{\ell-r},
       \qquad t\longmapsto
       \bigl(\alpha_{r+1}(t),\ldots,\alpha_\ell(t)\bigr).
\]
Choose \(t\) mapping to
\(\bigl(\alpha_{r+1}(a)^{-1},\ldots,\alpha_\ell(a)^{-1}\bigr)\).
The point \(at\) lies on all \(\ell\) root hypertori,
so its root stabilizer has full rank.
\end{proof}

\begin{theorem}\label{loc:globalization}
Suppose finite actual source
words satisfy
Proposition~\ref{loc:finite-criterion}
at every full-rank point,
up to Weyl conjugacy and
central translation.
Then
\[
                         I^+_{\cC}=I_{\cC}
\]
for every downset \(\cC\).
\end{theorem}

\begin{proof}
A full-rank point satisfies a full-rank set of root
equations, so it is torsion. Write it as
\(y=\exp(2\pi i\beta)\), with
\(\beta\in Y\otimes_{\ZZ}\mathbb R\).
Here the exponential has kernel \(Y=Q^\vee\).
Consequently Weyl-conjugacy classes are represented
in a closed alcove for \(Q^\vee\rtimes W\) acting
on the cocharacter space \(Y\otimes_{\ZZ}\mathbb R\).
A full-rank root stabilizer fixes a zero-dimensional
face, hence a vertex. There are therefore finitely
many such points, and Lemma~\ref{loc:center} permits
central translation among their representatives.

For a fixed \(\cC\), take the
finite sum \(L_{\cC}\) of
the source-word ideals
providing all required
generators at these points.
It has the established
bound, so
\(L_{\cC}\subseteq I^+_{\cC}
 \subseteq I_{\cC}\).
The ordinary ideal has a
constant formal expression
on each stratum by
Proposition~\ref{ord:finite-generation}
and finite block compression.
The preceding constancy
argument applies to
\(L_{\cC}\) as well.

The support of the finite
module \(I_{\cC}/L_{\cC}\)
is closed. On any connected
stratum it is either empty
or the whole stratum,
because completed inclusion
is constant and completion
is faithfully flat.
If it were nonempty, its
closure would contain a
full-rank point by
Lemma~\ref{loc:boundary}.
This contradicts the
verified equality there.
Thus \(L_{\cC}=I_{\cC}\),
which proves the theorem.
\end{proof}


\section{Positive sources in the classical types}\label{cl:section}

We construct the local minimum Springer copies required in
Proposition~\ref{ord:kato}.  All coefficient ideals and polynomial
representations in this section are over \(\mathbb C\).  Source objects
are parity objects with coefficients of characteristic \(p\), and give
tilting objects under the categorical realization.

For a finite reflection group \(K\), write \(\varepsilon_K\) for its
determinant character and \(\Delta_K\) for the product of its positive
roots.  For a finite reflection subgroup \(L\), set
\[
 \operatorname{Alt}_L(f)=\frac1{|L|}\sum_{w\in L}\det(w)w(f).
\]
We use the standard Springer convention, in which the regular
nilpotent orbit corresponds to the trivial representation.  Thus, if
\(E\) is a representation on which a positive Hecke element
\(C_s(1)=1+s\) acts, its standard Springer label is
\(E\otimes\varepsilon_K\).  We call the latter the \emph{standard block}
of the source.

For disjoint sets of variables \(I\) and \(J\), put
\begin{equation}\label{cl:column-polynomials}
 D_a(I)=\prod_{\substack{i<j\\i,j\in I}}(t_i^2-t_j^2),
 \qquad
 B_b(J)=\left(\prod_{j\in J}t_j\right)
          \prod_{\substack{i<j\\i,j\in J}}(t_i^2-t_j^2),
 \qquad |I|=a,\quad |J|=b.
\end{equation}
An empty product is \(1\).  Their degrees are \(a(a-1)\) and \(b^2\).
For a bipartition \((\alpha,\beta)\), with column heights
\(a_j=\alpha'_j\) and \(b_j=\beta'_j\), a signed column Specht polynomial
is
\begin{equation}\label{cl:signed-specht}
 P_{\alpha,\beta}
   =\prod_j D_{a_j}(I_j)B_{b_j}(J_j),
\end{equation}
where all the column sets are disjoint.  In type \(B\), its Weyl-group
span is the unique minimum-degree copy of the irreducible representation
indexed by \((\alpha,\beta)\) \cite[Proposition 7.6]{DMRV}.  Its degree is
\[
 b(\alpha,\beta)=2n(\alpha)+2n(\beta)+|\beta|,
 \qquad n(\alpha)=\sum_i(i-1)\alpha_i.
\]
In type \(D\), restriction identifies the two ordered labels when
\(\alpha\ne\beta\).  For the distinguished labels used below we choose
\(\alpha_i\geq\beta_i\) for every \(i\).  If \(\alpha\ne\beta\), then
\(|\alpha|>|\beta|\); the two type-\(B\) extensions have minimum degrees
\(b(\alpha,\beta)\) and \(b(\beta,\alpha)\), with
\(b(\beta,\alpha)-b(\alpha,\beta)=|\alpha|-|\beta|>0\).
Restriction of the lower-degree polynomial span
therefore gives the unique minimum copy.  A label with \(\alpha=\beta\)
is called \emph{balanced}, or \emph{degenerate}; its restriction has two
irreducible halves.  Their minimum copies are treated separately below.

\subsection{From finite parity objects to complete matrix blocks}

Write \(\mathcal H_{\mathrm{ext}}\) for the extended Hecke algebra.
At \(v=1\), its antispherical quotient map is
\[
 \pi:\mathcal H_{\mathrm{ext}}(1)\longrightarrow
 \operatorname{sgn}\otimes_{\mathbb C[W]}
                         \mathbb C[W_{\mathrm{ext}}],
 \qquad \pi(h)=1\otimes h.
\]
We also write \(\pi\) for the corresponding quotient functor on
Hecke objects.

\begin{lemma}\label{cl:matrix-block}
Let \(K\) be a finite standard affine parabolic subgroup, and let
\(Z\) be an actual object of its finite Hecke category, with character
\(z\in\mathcal H_K\).  Suppose that \(z\) belongs to an ordinary
based two-sided ideal \(\mathcal H_{\mathcal U}\) of the ambient Hecke
algebra and that \(z(1)\) acts nontrivially on an irreducible
\(\mathbb C[K]\)-module \(E\).  The character span of actual sources
with ordinary support in \(\mathcal U\) contains the entire
antispherical image
\[
 \pi\bigl(\mathcal H_{\mathrm{ext}}(1)e_E
                 \mathcal H_{\mathrm{ext}}(1)\bigr),
\]
where \(e_E\) is the central block idempotent of \(E\).  Consequently it
contains the full finite-block coefficient ideal, with all its completed
local degrees.
\end{lemma}

\begin{proof}
The nonzero matrix \(z(1)|_E\) generates
\(\operatorname{End}_{\mathbb C}(E)\) as a two-sided ideal.  Semisimplicity
of \(\mathbb C[K]\) therefore gives
\[
 e_E\in\mathbb C[K]z(1)\mathbb C[K].
\]
The characters of Bott--Samelson objects span the Hecke algebra: the
character of a reduced Bott--Samelson word has its corresponding standard
basis element with coefficient \(1\), and all other terms have smaller
length.  Include the invertible length-zero objects to obtain the
extended algebra.  Hence every element of the displayed antispherical
image is a finite complex linear combination of characters of objects
\[
 \pi\bigl(B_{\underline x}\otimes Z\otimes
                         B_{\underline y}\bigr).
\]
Here the left factor is applied in the regular category before taking
the antispherical quotient.  The quotient sends an indecomposable to
its antispherical indecomposable or to zero.

Because \(\mathcal H_{\mathcal U}\) is a based two-sided ideal, all
ordinary character terms in these products lie in \(\mathcal U\).
The expansions of actual objects in the modular basis, and of the
modular basis in the ordinary basis, have nonnegative coefficients.
Thus no actual summand can acquire an ordinary term outside
\(\mathcal U\).  The coefficient correspondence of
Proposition~\ref{op:coefficient} now gives the asserted ideal inclusion.
The idempotent calculation thus gives complex linear relations among
characters of actual objects.
\end{proof}

The finite affine-parabolic label rule will be used throughout this
section.  If \(F=E\otimes\varepsilon_K\) and \(F_{\mathrm{sp}}\) is the
special representation in its ordinary family, the ambient ordinary
cell of a source in that family is the Springer orbit of
\begin{equation}\label{cl:finite-label-rule}
 j_K^W(F_{\mathrm{sp}}).
\end{equation}
Here \(j\) denotes truncated induction in minimum polynomial degree.
This is the finite-parabolic cell theorem of
\cite[\S\S5.4--5.6, 6.5 and Lemma 7.2]{LusztigIV}.  For standard Levi factors,
truncated induction is compatible with ordinary induction of nilpotent
orbits.  In the classical partition notation, a symmetric-group
longest factor on \(m\) coordinates appends the two columns \((m,m)\),
followed by the appropriate classical collapse.  We will compute the
special family before applying \eqref{cl:finite-label-rule}.

\begin{proposition}\label{cl:minuscule}
At every odd coefficient characteristic the following standard blocks
have actual finite sources in their exact ordinary families:
\[
 ((1^a),(1^b))\quad\text{in }W(B_{a+b}),\qquad
 \{(1^a),(1^b)\}\quad\text{in }W(D_{a+b}).
\]
For a balanced type-\(D\) block both halves are available, using the two
fork parabolics.  Arbitrary symmetric-group longest factors may be
adjoined, and the complete corresponding matrix-block ideal is then
available.
\end{proposition}

\begin{proof}
Let \(A=\mathfrak S_s\) be the permutation parabolic of \(B_s\), or one
of the two spinor parabolics of \(D_s\).  The spherical parity theorem
for minuscule flag varieties gives the ordinary spherical canonical
basis at every good prime, hence at every odd prime in these types
\cite[Theorem 9.1]{Baine}.  The normalized smooth pullback to the full
flag variety sends the spherical basis vector indexed by \(u\) to
\(C_{uw_A}\).  Its character formula is independent of the coefficient
field.  In characteristic zero it is one IC character; nonnegativity
of the modular-to-ordinary transition then implies that the modular
pullback is the same single canonical character.  Consequently all
the full-flag canonical vectors in this spherical module are actual
\(p\)-independent sources.

Fourier decomposition for the normal sign subgroup gives
\[
 \operatorname{Ind}_{\mathfrak S_s}^{B_s}\mathbf1
   =\bigoplus_{b=0}^s E_{((s-b),(b))}.
\]
Restriction to \(D_s\) identifies complementary nonbalanced labels.
For \(s=2b\), the two fork embeddings supply the two balanced halves.
After tensoring by the full determinant these are precisely the
standard blocks in the statement.

It remains to select a source in the exact family of the desired
block.  The spherical module \(\mathcal H C_{w_A}\) and an ordinary
based two-sided ideal are coordinate subspaces of the same canonical
basis.  Their intersection therefore has as a basis exactly the
canonical vectors belonging to both.  Intersect with the downset of
the family of \(E\).  Its exact family quotient has a nonzero \(E\)-row,
since \(E^A\neq0\).  At least one canonical vector in that quotient
acts nontrivially on \(E\).  Vectors in strictly lower families
annihilate \(E\), so the chosen vector belongs to the desired family
itself.  Applying Lemma~\ref{cl:matrix-block} gives the complete block.
External products with smooth symmetric-group longest objects preserve
all these conclusions.
\end{proof}

\begin{remark}\label{cl:rank-one}
We use \(D_2=A_1\times A_1\) and \(D_3=A_3\) with their usual
interpretations.  A displayed \(D_1\) factor denotes one unused coordinate
with the identity object.
The identity object also handles an empty block.
\end{remark}

\subsection{Orthogonal rank varieties and their integral forms}

The remaining orthogonal mixed pairs use pure two-row blocks.
We construct them by computing every graded local intersection form.

Set \(\Lambda=\mathbb Z[1/2]\).  Let \(A\geq R\geq1\), let
\(n=A+R\), and fix an isotropic \(R\)-plane \(Z\) in a quadratic space
of dimension \(2n+1\).  Choose a Witt splitting
\[
 Z^\perp=Z\oplus V,\qquad \dim V=2A+1.
\]
Inside \(\operatorname{OG}(R,Z^\perp)\), define
\begin{equation}\label{cl:rank-chain}
 X_j=\{U:\dim(U\cap Z)\geq j\},\qquad 0\leq j\leq R.
\end{equation}
Set \(X_{R+1}=\varnothing\).
These are Schubert varieties for an isotropic flag containing \(Z\).
The stratum \(S_k=X_k\setminus X_{k+1}\) is an affine bundle over
\[
 \operatorname{Gr}(k,R)\times\operatorname{OG}(R-k,2A+1).
\]
Indeed \(U\cap Z\) and the image of \(U\) in \(V\) determine the base
point, and the remaining datum is a linear graph map.  In particular
the strata are simply connected.  If \(c=A-R\), then
\begin{equation}\label{cl:rank-codimension}
 \dim X_0=2AR-\frac{R(R-1)}2,\qquad
 \operatorname{codim}_{X_0}S_k
        =2ck+\frac{k(3k+1)}2.
\end{equation}

For \(0\leq r\leq R\), let \(\mathcal U_r\) denote the tautological
bundle on \(\operatorname{OG}(r,V)\).  The incidence morphism
\begin{equation}\label{cl:rank-resolution}
 Y_r=\operatorname{Gr}_{\operatorname{OG}(r,V)}
                (R,Z\oplus\mathcal U_r)
       \longrightarrow X_{R-r},\qquad (U,L)\longmapsto U
\end{equation}
has smooth projective source and is birational onto its image.
Over a point whose projection to \(V\) has rank \(j\), its fiber is
\(\operatorname{OG}(r-j,2(A-j)+1)\).

\begin{lemma}\label{cl:resolved-slice}
Transverse to the projection-rank-\(j\) stratum, the resolved slice of
\eqref{cl:rank-resolution} is
\[
 \operatorname{Tot}\operatorname{Hom}
       \bigl(\mathbb C^{R-j},\mathcal U_{r-j}\bigr)
       \longrightarrow
       \{B:\mathbb C^{R-j}\longrightarrow
          \mathbb C^{2(A-j)+1}:B^{\mathsf t}QB=0,\
                                    \operatorname{rank}B\leq r-j\}.
\]
Here \(Q\) is a Gram matrix of the residual quadratic space.
The fiber over the origin is the zero section.
\end{lemma}

\begin{proof}
Choose a basis of the rank-\(j\) isotropic image and extend it to a
Witt decomposition.  On the open chart in which the corresponding
rank-\(j\) minor is invertible, row and column elimination normalize
that minor to the identity.  The Gram equations involving one of
these \(j\) columns solve uniquely for its coordinates in the dual
isotropic summand.  These solved coordinates and the remaining graph
coordinates are smooth parameters.  The unsolved columns form a
map from \(\mathbb C^{R-j}\) to the nondegenerate residual space of
dimension \(2(A-j)+1\), and their only remaining equations are
\(B^{\mathsf t}QB=0\).

In the incidence resolution, the isotropic \(r\)-plane containing the
image descends, after removing the normalized \(j\)-plane, to an
isotropic \((r-j)\)-plane containing the residual image.  Over the
Grassmannian of such planes the residual map is unrestricted.  Thus
the resolved slice is the displayed vector bundle.
\end{proof}

Write \(k=r-j\), \(a=A-j\), and \(K=R-j\).  The top Chern class of
\(\operatorname{Hom}(\mathbb C^K,\mathcal U_k)\) is \(z^K\), where
\(z=c_k(\mathcal U_k)\).  The self-intersection formula for the zero
section, followed by integral Poincare duality on the smooth
Grassmannian, identifies every graded local form with a graded piece
of
\begin{equation}\label{cl:euler-map}
 z^K:H^*(\operatorname{OG}(k,2a+1);\Lambda)
          \longrightarrow H^*(\operatorname{OG}(k,2a+1);\Lambda).
\end{equation}
Poincare duality is unimodular over \(\Lambda\).
A submodule over \(\Lambda\) is \emph{saturated} if its quotient is
torsion-free.

\begin{lemma}\label{cl:odd-euler}
For every \(a\geq k\geq1\) and every \(K\geq0\), the image of every
graded piece of \eqref{cl:euler-map} is saturated over \(\Lambda\).
\end{lemma}

\begin{proof}
Let \(x_1,\ldots,x_k\) be the Chern roots of \(\mathcal U_k\), and put
\(c=a-k\).  Write \(e_i\) and \(h_i\) for the elementary and complete
symmetric functions, defined by
\[
 \sum_{i\geq0}e_i(x^2)u^i=\prod_{j=1}^k(1+x_j^2u),\qquad
 \sum_{i\geq0}h_i(x^2)u^i=\prod_{j=1}^k(1-x_j^2u)^{-1}.
\]
Thus \(e_0=h_0=1\); negative-index complete symmetric functions are zero.
The Borel presentation, after inverting the torsion index, is
\begin{equation}\label{cl:odd-borel}
 H^*(\operatorname{OG}(k,2a+1);\Lambda)
 =\frac{\Lambda[x_1,\ldots,x_k]^{\mathfrak S_k}}
       {(h_{c+1}(x^2),\ldots,h_{c+k}(x^2))}.
\end{equation}
Only the prime \(2\) divides the relevant orthogonal torsion indices.
For this paragraph let \(G_0\) be a simply connected complex
group of type \(B_m\) or \(D_m\). Choose a maximal torus
\(T_0\subset B_0\subset P_0\), where \(B_0\) is a Borel subgroup
and \(P_0\) is a parabolic subgroup of \(G_0\). Let \(W_0\)
be the Weyl group of \(G_0\), and \(W_P\) that of the Levi
subgroup of \(P_0\) containing \(T_0\).
After tensoring with \(\Lambda\), identify
\(X^*(T_0)\) with the orthogonal coordinate lattice, and put
\(\mathscr P=\Lambda[x_1,\ldots,x_m]\).
A subscript \(+\) denotes the positive-degree ideal.
Write \(\operatorname{cl}:\mathscr P\to
H^*(G_0/B_0;\Lambda)\) for the characteristic map and
\(\partial_s(f)=(f-sf)/\alpha_s\) for the divided difference,
where \(\alpha_s\) is the corresponding simple root.
The additive graded form of
\cite[Theorem 6.7, Remark 6.8, and Corollaries 13.9--13.10]{CPZ},
together with the Schubert-cell identification of Chow and
singular cohomology over \(\mathbb C\), gives
\[
 H^*(G_0/B_0;\Lambda)
    \cong\mathscr P/(\mathscr P^{W_0}_{+})\mathscr P
\]
and makes \(\mathscr P\) finite free over \(\mathscr P^{W_0}\).
Every torsion index used here, including that of the semisimple part of
the Levi, is a power of \(2\).

Write \(\partial_{w_P}\) for the longest divided-difference operator.
The characteristic map for the Levi flag variety supplies a homogeneous
polynomial \(q_P\) with
\(\partial_{w_P}(q_P)=1\): an integral representative whose pushforward
is the Levi torsion index can be divided by that index in \(\Lambda\).
Consequently
\[
 \Pi_P(f)=\partial_{w_P}(q_Pf)
\]
is a \(\mathscr P^{W_0}\)-linear projection from \(\mathscr P\) onto
\(\mathscr P^{W_P}\).  Indeed \(\partial_{w_P}\) takes values in the
\(W_P\)-invariants, and for invariant \(f\) the expression is
\(f\partial_{w_P}(q_P)=f\).  If
\(\pi:G_0/B_0\longrightarrow G_0/P_0\) is the flag projection, the geometric
divided-difference identity identifies this projection in cohomology
with
\[
 a\longmapsto\pi^*\pi_*(\operatorname{cl}(q_P)a).
\]
The Schubert classes of the Levi flag variety lift to \(G_0/B_0\) after
inverting its torsion index.  Leray--Hirsch therefore makes \(\pi^*\)
injective.  The displayed operator has image exactly
\(\pi^*H^*(G_0/P_0;\Lambda)\), since \(\pi_*\operatorname{cl}(q_P)=1\).  Its polynomial
version, being \(\mathscr P^{W_0}\)-linear, also gives
\[
 \mathscr P^{W_P}\cap
       (\mathscr P^{W_0}_{+})\mathscr P
   =(\mathscr P^{W_0}_{+})\mathscr P^{W_P}.
\]
It follows that the partial-flag characteristic presentation is
\[
 H^*(G_0/P_0;\Lambda)
   \cong
 \mathscr P^{W_P}/
       (\mathscr P^{W_0}_{+})\mathscr P^{W_P}.
\]
For \(W_0=B_a\) and \(W_P=\mathfrak S_k\times B_{a-k}\), elimination
of the residual squared-root elementary functions gives
\eqref{cl:odd-borel}.  For \(W_0=D_a\) and
\(W_P=\mathfrak S_k\times D_{a-k}\), the same elimination retains
the residual Euler class; the full Euler relation is \(zw=0\), and
the remaining relations are exactly those of \eqref{cl:even-borel}.
The case \(a-k=1\) has a residual torus and is included by taking its
coordinate as \(w\).

Apply the same argument with \(W_0=D_k\) and
\(W_P=\mathfrak S_k\), for \(k\geq2\).  Put
\[
 \mathscr P_k=\Lambda[x_1,\ldots,x_k],\qquad
 \mathscr P_k^{D_k}=\Lambda[e_1(x^2),\ldots,e_{k-1}(x^2),z].
\]
In this case one may take
\(q_P=x_1^{k-1}x_2^{k-2}\cdots x_{k-1}\), with the sign chosen
according to the positive-root convention, so no division by \(k!\)
is involved.  The projection \(\Pi_P\) makes \(\mathscr P_k^{\mathfrak S_k}\) a direct
summand of the finite free \(\mathscr P_k^{D_k}\)-module
\(\mathscr P_k\).  Thus \(\mathscr P_k^{\mathfrak S_k}\) is projective over
\(\mathscr P_k^{D_k}\).  Its quotient by \((\mathscr P_k^{D_k})_+\) is the cohomology of one
spinor partial flag variety, which has a homogeneous Schubert basis
of size
\[
             [D_k:\mathfrak S_k]=2^{k-1}.
\]
Lift this basis homogeneously to \(\mathscr P_k^{\mathfrak S_k}\).  Graded Nakayama gives a
surjection from the free \(\mathscr P_k^{D_k}\)-module on these lifts to \(\mathscr P_k^{\mathfrak S_k}\).
Projectivity makes its kernel a direct summand; reducing the split
sequence modulo \((\mathscr P_k^{D_k})_+\) shows that this kernel has zero quotient.
Graded Nakayama applied again makes the kernel zero.  This proves
the asserted homogeneous freeness over \(\mathscr P_k^{D_k}\), with rank
\(2^{k-1}\). For \(k=2\) the same proof uses
\(D_2=A_1\times A_1\).

Set
\[
 B=\frac{\Lambda[e_1(x^2),\ldots,e_k(x^2)]}
          {(h_{c+1}(x^2),\ldots,h_{c+k}(x^2))}
       \cong H^*(\operatorname{Gr}(k,a);\Lambda),
\]
where the grading on the last ring is doubled.  The invariant tower
\(\mathfrak S_k\subset D_k\subset B_k\) gives
\[
 \Lambda[x]^{D_k}
   =\Lambda[x]^{B_k}[z]/(z^2-e_k(x^2)),
 \qquad z=x_1\cdots x_k.
\]
By the freeness just proved, \eqref{cl:odd-borel}, as a module over
\(B[z]/(z^2-e_k)\), is a direct sum of homogeneous shifts of that
ring.  For \(k=1\) this assertion is simply
\(\Lambda[x]=\Lambda[x^2]\oplus x\Lambda[x^2]\); for \(k=2\) it
uses \(D_2=A_1\times A_1\).

If \(K=2m\), multiplication by \(z^K\) is \(e_k^m\) on each of the
two summands \(B\) and \(zB\).  If \(K=2m+1\), its matrix is
\begin{equation}\label{cl:odd-euler-matrix}
 \begin{pmatrix}0&e_k^{m+1}\\ e_k^m&0\end{pmatrix}.
\end{equation}
In the integral Schur basis of the \(k\times c\) Grassmannian
rectangle,
\begin{equation}\label{cl:rectangle-shift}
 e_k^m s_\lambda=
 \begin{cases}
 s_{\lambda+(m^k)},&\lambda+(m^k)\subseteq(c^k),\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Here \(s_\lambda\) is the Schur polynomial in
\(x_1^2,\ldots,x_k^2\).  Multiplication by
\(e_k(x^2)^m=(x_1\cdots x_k)^{2m}\) adds \(m\) to every part
of \(\lambda\); the Grassmannian relations kill the classes
outside the rectangle.
The matrices of \eqref{cl:rectangle-shift} and
\eqref{cl:odd-euler-matrix} are partial permutation matrices in every
degree.  Their nonzero invariant factors are units, and homogeneous
free-module shifts do not change that assertion.
\end{proof}

For even orthogonal spaces, let \(\dim V=2A\) in
\eqref{cl:rank-chain}.  We use \(X_j\) only for \(j\geq1\), with the
resolutions \(Y_r\) of \eqref{cl:rank-resolution} for \(r\leq R-1\).
The resolved normal slices are
\(\operatorname{Hom}(\mathbb C^{R-j},\mathcal U_{r-j})\) over
\(\operatorname{OG}(r-j,2(A-j))\).  Their stable difference
\(A-r\) is at least \(1\), so these orthogonal Grassmannians are
nonmaximal and connected.

\begin{lemma}\label{cl:even-euler}
Let \(a>k\geq1\) and \(z=c_k(\mathcal U_k)\).  Every graded
multiplication map by a positive power of \(z\) on
\(H^*(\operatorname{OG}(k,2a);\Lambda)\) has saturated image.
\end{lemma}

\begin{proof}
Put \(c=a-k\).  Remove the same homogeneous free factor of rank
\(2^{k-1}\) as in the preceding proof.  The remaining Borel algebra is
\begin{equation}\label{cl:even-borel}
 C=\frac{\Lambda[e_1,\ldots,e_k,z,w]}
 {(z^2-e_k,\ w^2-(-1)^ch_c,\ zw,\
                          h_{c+1},\ldots,h_{c+k-1})}.
\end{equation}
Here the \(e_i,h_i\) are symmetric functions in squared roots,
and \(w\) is the Euler class of the residual \(D_c\) factor.
The relations imply
\[
 e_kh_c=0,\qquad zh_c=0,\qquad we_k=0.
\]
Modulo the intervening complete symmetric functions,
\(e_kh_c=0\) is equivalent, up to sign, to \(h_{c+k}=0\).
Let \(B=H^*(\operatorname{Gr}(k,a);\Lambda)\), again with doubled
degrees.  Reducing words in \(z,w\) in \eqref{cl:even-borel} gives
the actual module decomposition
\begin{equation}\label{cl:even-module}
 C=B\oplus zB/(h_c)\oplus wB/(e_k),
\end{equation}
with
\[
 B/(h_c)\cong H^*(\operatorname{Gr}(k,a-1);\Lambda),
 \qquad
 B/(e_k)\cong H^*(\operatorname{Gr}(k-1,a-1);\Lambda).
\]
The three displayed annihilator relations are exactly the relations
needed to make \eqref{cl:even-module} well-defined.

Multiplication by \(z\) sends \(B\) to \(zB/(h_c)\) by the quotient
map, sends \(zB/(h_c)\) to \(B\) by multiplication by \(e_k\), and
kills the \(w\)-summand.  In Schur bases the quotient deletes the
partitions touching the removed boundary of the rectangle, while
multiplication by \(e_k\) shifts by a full column.  Every positive
power is therefore a partial permutation matrix.  Restoring the
homogeneous free factor proves the assertion in all degrees.
\end{proof}

\begin{proposition}\label{cl:orthogonal-parity}
In odd dimension, \(IC(X_0)\) and \(IC(X_1)\) have their ordinary
characters as parity objects over every field of odd characteristic.
In even dimension the same is true of \(IC(X_j)\) for every
\(j\geq1\).  Their normalized full-flag pullbacks are actual
\(p\)-independent canonical objects.
\end{proposition}

\begin{proof}
All fibers of the smooth projective resolutions above have free
integral cohomology in even degrees.  Lemma~\ref{cl:resolved-slice}
and its even-dimensional version identify all local forms with the
Euler maps, whose ranks are unchanged over every odd field by
Lemmas~\ref{cl:odd-euler} and \ref{cl:even-euler}.  The local
intersection-form decomposition criterion
\cite[Theorem 3.13]{JMW}, applied successively to the simply
connected rank strata, therefore gives the same indecomposable
summands and graded characters as in characteristic zero.
In odd dimension the first-defect support \(X_1\) occurs already
in the resolution of \(X_0\): on its generic normal fiber
\(\operatorname{OG}(1,2c+3)\), multiplication by the tautological
Euler class has nonzero rank.  Alternatively it can be obtained
from its own image resolution.  In even dimension we use the
image resolution of \(X_1\) directly, including when \(A=R\).
The smooth full-flag projection has even flag-variety fibers,
so normalized pullback preserves the character assertion.
\end{proof}

\subsection{The pure two-row blocks}

We identify the family and a nonzero matrix block of each IC summand.

\begin{lemma}\label{cl:odd-stalks}
For the odd orthogonal variety \(X_0\), the total unshifted IC stalk
dimension at radical defect \(k\) is
\[
 f_B(k)=
 \begin{cases}1,&k=0,\\2^{k-1},&k\geq1.\end{cases}
\]
For the even orthogonal variety \(X_1\), it is
\[
 f_D(k)=
 \begin{cases}0,&k=0,\\(k+1)2^{k-2},&k\geq1.\end{cases}
\]
These formulas are independent of the stable difference.
\end{lemma}

\begin{proof}
We derive the formulas from the smooth image resolutions.
Let \(M_B(a,K,r)\) be the total rank of multiplication by \(z^K\)
on \(H^*(\operatorname{OG}(r,2a+1))\), with \(M_B(a,K,0)=1\).
For \(r\geq1\), the two-summand calculation above and
\eqref{cl:rectangle-shift} give
\begin{align}
 M_B(a,2m,r)&=2^r\binom{a-m}{r},\label{cl:odd-ranks}\\
 M_B(a,2m+1,r)&=
   2^{r-1}\left(\binom{a-m}{r}+\binom{a-m-1}{r}\right).
 \nonumber
\end{align}
Here \(\binom nr=0\) unless \(0\leq r\leq n\).
Indeed the number of Schur classes surviving a shift by \(m\)
full columns is \(\binom{a-m}{r}\).

Fix radical dimension \(K\), and let \(F_j(A,K)\) be the stalk
dimension at \(Z\) of the rank-\(j\) image \(X_{K-j}\);
then \(F_0=1\).  Taking the stalk of each smooth image resolution
at \(Z\), and using the local-form multiplicities, gives
\begin{equation}\label{cl:stalk-recurrence}
 2^r\binom Ar
   =\sum_{j=0}^r M_B(A-j,K-j,r-j)\,F_j(A,K),
 \qquad 0\leq r\leq K.
\end{equation}
Consequently
\[
 (1+2t)^A=
 \sum_{j=0}^K F_jt^j
 (1+2t)^{A-\lceil(K+j)/2\rceil}
 (1+t)^{(K-j)\bmod2}\pmod {t^{K+1}}.
\]
After division by \((1+2t)^{A-K}\), both sides are polynomials
of degree at most \(K\), so this is an exact identity.  Set
\[
 u=\frac{t}{\sqrt{1+2t}},\qquad q=\sqrt{1+u^2}.
\]
Then \(\sqrt{1+2t}=q+u\), and the identity becomes
\begin{equation}\label{cl:stalk-generating}
 (q+u)^K=\sum_{j=0}^K F_j u^j q^{(K-j)\bmod2},
 \qquad q^2=1+u^2.
\end{equation}
Expanding the left-hand side and reducing powers of \(q\) gives
\[
 F_j=\sum_{\substack{0\leq h\leq j\\h\equiv j\ (2)}}
       \binom Kh
       \binom{\lfloor(K-h)/2\rfloor}{(j-h)/2}.
\]
For \(j=K>0\) this is the sum of the binomial coefficients of
one parity, namely \(2^{K-1}\).  The resolved-slice calculation
applies the same formula at every defect, proving \(f_B\).

For even orthogonal Grassmannians and positive \(K\), the total
rank is
\begin{align}
 M_D(a,2m,r)&=
 2^{r-1}\left(\binom{a-m}{r}+\binom{a-m-1}{r}\right),
 \label{cl:even-ranks}\\
 M_D(a,2m+1,r)&=2^r\binom{a-m-1}{r}.\nonumber
\end{align}
This is \(M_B(a,K+1,r)\).  The recurrence for the even rank
images through \(r\leq K-1\) is therefore the odd recurrence
with domain size \(K+1\), through the same ranks.  The preceding
coefficient formula gives
\[
 F_{K-1}(A,K+1)
 =\frac12\sum_{\substack{0\leq h\leq K+1\\h\equiv K+1\ (2)}}
          (K+1-h)\binom{K+1}{h}
 =(K+1)2^{K-2}.
\]
For \(K=1\) the same formula is \(F_0=1\).
This proves the asserted \(X_1\) stalk formula.  Only nonmaximal
orthogonal Grassmannians occur.  The recurrence is used only through
rank \(K-1\), and its displayed coefficient is independent of \(A\);
the same formula therefore applies when \(A=R\).
\end{proof}

\begin{proposition}\label{cl:pure-two-row}
There are actual sources at every odd coefficient characteristic
with the following standard blocks and exact special families:
\[
\begin{array}{c|c|c|c}
K&\text{range}&\text{standard block}&\text{special family member}\\ \hline
B_{A+R}&A\geq R\geq1&
  (\varnothing;\,1^A+1^R)&(1^R;\,1^A)\\
D_{A+R}&A\geq R\geq2&
  \{1^A+1^R;\,\varnothing\}&
  \{(2,1^{A-1});\,1^{R-1}\}.
\end{array}
\]
Here sums of partitions are rowwise.  The corresponding positive
blocks are \(E_{((A,R),\varnothing)}\) and
\(E_{\{(A,R),\varnothing\}}\), respectively.
\end{proposition}

\begin{proof}
In odd dimension use the full-flag pullback of \(IC(X_0)\).
With \(c=A-R\), and with the convention that \(s_0\) changes the
first coordinate sign, its maximal full-flag label is
\[
 w=w_0^{B_{A+R}}u,\qquad
 u=(1,\ldots,c,A+1,\ldots,A+R,c+1,\ldots,A).
\]
Set \(J=B_A\times\mathfrak S_R\), and use the
isotropic coordinate flag for which
\(Z=\langle e_{A+1},\ldots,e_{A+R}\rangle\).  The corresponding
\(J\)-minimal representative is
\[
 w^J=(1,\ldots,c,A+1,\ldots,A+R;
                         -A,\ldots,-(c+1)),
 \qquad w=w^Jw_J.
\]
Its last \(R\) coordinates select an isotropic plane in the
nondegenerate summand of \(Z^\perp\), so its partial-flag
Borel orbit lies in \(S_0\).  The displayed representative is
\(J\)-minimal: its first \(A\) entries are positive and increasing,
and its last \(R\) entries are increasing in signed order.
The only inversions in \(u\) are between its two blocks of size
\(R\), so \(\ell(u)=R^2\).  Hence
\[
\begin{split}
 \ell(w^J)
   &= (A+R)^2-R^2
                  -\left(A^2+\frac{R(R-1)}2\right)\\
   &=2AR-\frac{R(R-1)}2
    =\dim X_0.
\end{split}
\]
The irreducibility of \(X_0\) follows also from its birational
image resolution.  Thus the indicated Borel orbit is dense in
\(X_0\), proving that \(w^J\), and therefore \(w\) after
full-flag pullback, is its actual Schubert label.
Row insertion of \(u\) gives the two-row shape \((A,R)\):
the initial small block and the large block form the first row,
and the last middle block bumps exactly \(R\) large entries.
The special type-\(A\) representation is \(S^{(A,R)}\), of
minimum degree \(R\).  Its truncated induction to \(B_{A+R}\)
is the special bipartition \(((A),(R))\): the horizontal
Pieri rule exhibits this constituent and it
is the unique one of that degree.  Ordinary parabolic cell
induction, followed by multiplication by \(w_0\), therefore
gives the special family member \((1^R;1^A)\).
In particular its \(a\)-value is \(A^2+R(R-1)\).

At \(v=1\), map the signed-subset spherical module to the
unsigned \(R\)-subset module by killing the normal sign subgroup.
For an unsigned subset with \(k\) radical positions, the condition
\(U\subset Z^\perp\) forces the signs of those positions; the remaining
\(R-k\) signs are free.  Lemma~\ref{cl:odd-stalks} gives coefficient
\[
 2^{R-k}f_B(k)=2^{R-1}(1+\mathbf1_{\{k=0\}}).
\]
A harmonic polytabloid for \(S^{(A,R)}\) is the alternating
sum over the \(2^R\) choices of one element from each of
\(R\) disjoint top-bottom pairs.  Choose each top element outside
the radical block and each bottom element inside; \(A\geq R\)
ensures that this is possible.  Give a choice with \(k\) bottom
elements the sign \((-1)^k\).  Its pairing with the constant
function is \((1-1)^R=0\), and its pairing with
\(\mathbf1_{\{k=0\}}\) is \(1\).  The block action therefore
has nonzero pairing \(2^{R-1}\).

In even dimension use \(IC(X_1)\), with parabolic
\(J=D_A\times\mathfrak S_R\).  Put \(n=A+R\) and
\(\delta=(-1)^n\).  The full-flag signed permutation is
\begin{equation}\label{cl:even-word}
 w=(\delta,-2,\ldots,-(c+1),-(A+2),\ldots,-n,
                      A+1,-(c+2),\ldots,-A).
\end{equation}
It is even-signed.  To see that it is the required geometric
label, the partial-flag Schubert label is
\[
 ((-1)^{R+1},2,\ldots,c+1,A+2,\ldots,n;\
                      -A,\ldots,-(c+2),A+1).
\]
Its final \(R\) entries select the \(R-1\) largest negative
nondegenerate coordinates and the first radical coordinate,
which are exactly the incidence conditions defining \(X_1\).
Multiplication by \(w_J\) gives \eqref{cl:even-word}.
For all \(A\geq R\geq2\), denote the displayed
partial-flag representative by \(w^J\), so that \(w=w^Jw_J\).
Its first \(A\) entries have no \(D_A\)-descent, and its last
\(R\) entries are increasing, so it is \(J\)-minimal.  Its
selected isotropic plane lies in \(Z^\perp\) and has exactly
one radical coordinate, hence its Borel orbit lies in \(S_1\).
In our signed-permutation convention the longest element of \(D_n\)
is \(((-1)^{n-1},-2,\ldots,-n)\).  Consequently, for either
parity of \(n\),
\[
 v=w_0^{D_n}w
   =(-1,2,\ldots,c+1,A+2,\ldots,n,
                         -(A+1),c+2,\ldots,A).
\]
For an even signed permutation, the length is the number of
inversions in signed order plus the number of pairs of entries
with negative sum.  In this word those two numbers are respectively
\[
 (R-1)^2+(R-1)+c+1,
       \qquad 1+c+(R-1)=A.
\]
Thus \(\ell(v)=R^2+2c+1\), and
\[
\begin{split}
 \ell(w^J)
  &=n(n-1)-(R^2+2c+1)
       -\left(A(A-1)+\frac{R(R-1)}2\right)\\
  &=2A(R-1)-\frac{(R-1)(R-2)}2.
\end{split}
\]
The right-hand side is \(\dim Y_{R-1}=\dim X_1\): the base
\(\operatorname{OG}(R-1,2A)\) has dimension
\(2A(R-1)-\bigl(3(R-1)^2+(R-1)\bigr)/2\), and the ordinary
Grassmannian fiber has dimension \(R(R-1)\).
Since \(X_1\) is irreducible, the indicated Borel orbit is
dense in it.  This proves the actual Schubert-label assertion,
including the boundary case \(A=R\).

The doubled word
\((-w(n),\ldots,-w(1),w(1),\ldots,w(n))\) has RSK shape
\begin{equation}\label{cl:even-rsk}
 \begin{cases}
 (4,2^{\,2R-2},1^{\,2c}),&n\text{ even},\\
 (3,2^{\,2R-2},1^{\,2c+1}),&n\text{ odd}.
 \end{cases}
\end{equation}
To compute its Greene invariants, write its successive blocks as
\[
\begin{split}
 &(A,\ldots,c+2),\ -(A+1),\ (n,\ldots,A+2),\
 (c+1,\ldots,2),\\
 &-\delta,\delta,\ (-2,\ldots,-(c+1)),\
 (-(A+2),\ldots,-n),\ A+1,\
 (-(c+2),\ldots,-A).
\end{split}
\]
A decreasing chain avoiding \(\pm(A+1)\) uses at most one of
the two positive blocks of length \(R-1\), at most \(2c\) letters
from the head blocks, and at most one of the two negative
blocks of length \(R-1\).  It can use at most one of \(-1,1\)
when \(n\) is even, and both when \(n\) is odd.  Its length
is therefore at most \(2A-1\) or \(2A\), respectively.
A chain containing \(-(A+1)\) can use only the first positive
block before it and the block \(-(A+2),\ldots,-n\) after it.
A chain containing \(A+1\) has the symmetric bound.
Such a chain has length at most \(2R-1\).

When \(n\) is even, the two decreasing chains
\[
\begin{gathered}
 (A,\ldots,2,-1,-2,\ldots,-A),\\
 (n,\ldots,A+2,1,-(A+2),\ldots,-n)
\end{gathered}
\]
cover all letters except \(\pm(A+1)\), and the first has length
\(2A-1\).  The increasing chain
\((-(A+1),-1,1,A+1)\) forces two decreasing chains to omit at
least two letters, and three to omit at least one.  Adding either
special letter as a singleton gives a three-chain cover of
\(2n-1\) letters; adding both gives a four-chain cover of the word.
The maximal sizes of unions of one, two, three and four decreasing
chains are therefore \(2A-1,2n-2,2n-1,2n\).

When \(n\) is odd, the decreasing chains
\[
\begin{gathered}
 (n,\ldots,A+2,c+1,\ldots,1,-1,\ldots,-A),\\
 (A,\ldots,c+2,-(A+1),-(A+2),\ldots,-n)
\end{gathered}
\]
have lengths \(2A\) and \(2R-1\), and cover all letters except
\(A+1\).  The increasing chain \((-(A+1),1,A+1)\) prevents
a two-chain cover of the entire word.  Adding \(A+1\) as a
singleton gives a three-chain cover.  The maximal union sizes
are \(2A,2n-1,2n\).  Greene's theorem
\cite[Theorem 2.14]{BXX} gives conjugate RSK
partitions \((2A-1,2R-1,1,1)\) and \((2A,2R-1,1)\), respectively,
which are equivalent to \eqref{cl:even-rsk}.

Apply the type-\(D\) symbol construction to this doubled
word \cite[\S3.3, Propositions 3.5 and 3.6]{BXX}.  Pad its RSK partition
\(\nu\) with zeros to length \(2A\).  In the defect-zero normalization,
the union of the two symbol rows is
\[
 \left\{\left\lfloor\frac{\nu_i+2A-i}{2}\right\rfloor:
                           1\leq i\leq2A\right\}.
\]
For either parity this multiset is the union of
\[
 (1,2,\ldots,A-1,A+1),\qquad
 (0,1,\ldots,c,c+2,\ldots,A).
\]
Indeed the first row of \(\nu\) contributes \(A+1\).  Its
\(2R-2\) rows of length two contribute \(A\) and \(c+1\)
once, and each intervening integer twice.  The remaining rows
contribute \(0\) once and \(1,\ldots,c\) twice.  Sorting the symbol
gives the special label \(\{(2,1^{A-1});1^{R-1}\}\), whose
\(a\)-value is \(A(A-1)+(R-1)^2\).

The same sign count gives the unsigned-subset coefficient of
the even IC source:
\[
 2^{R-k}f_D(k)=2^{R-2}\bigl(k+1-\mathbf1_{\{k=0\}}\bigr).
\]
For \(R\geq2\), the same harmonic polytabloid kills the
linear function \(k+1\), since
\[
 \sum_{k=0}^R(-1)^k\binom Rk(k+1)
   =(1-1)^R-R(1-1)^{R-1}=0.
\]
Its pairing with the indicator is \(1\), so the block action is
\(-2^{R-2}\neq0\).  Proposition~\ref{cl:orthogonal-parity}
and Lemma~\ref{cl:matrix-block} now prove both assertions.
\end{proof}

\subsection{Column formulas and the common discriminant}

The following elementary column function will organize the construction:
\begin{equation}\label{cl:pair-function}
 c(a,b)=
 \begin{cases}
 (2a-1,2b+1),&a>b,\\
 (2b,2a),&a\leq b.
 \end{cases}
\end{equation}
Zero columns are omitted.  We call the two cases respectively the
\(D\)-orientation and the \(B\)-orientation of a pair; these names
describe the formula, not the type of the ambient local factor.

\begin{lemma}\label{cl:distinguished-columns}
The trivial-local-system Springer representations and their orbit
columns have the following descriptions.
\begin{enumerate}
\item In type \(C\), a distinguished bipartition satisfies
\[
 \alpha_i\geq\beta_i-1,\qquad
 \beta_i\geq\alpha_{i+1}-1.
\]
If \(a_j=\alpha'_j\) and \(b_j=\beta'_j\), the conjugate
Springer partition is the decreasing concatenation
\[
 c(a_1,b_1),c(a_2,b_2),\ldots .
\]
\item In type \(B\), the distinguished inequalities are
\(\alpha_i\geq\beta_i-2\) and \(\beta_i\geq\alpha_{i+1}\).
The orbit columns are
\[
 (2b_1+1,\ c(a_1,b_2),c(a_2,b_3),\ldots).
\]
The minimum polynomial has the initial factor \(B_{b_1}\).
\item In type \(D\), orient the unordered distinguished label so that
\(\alpha_i\geq\beta_i\) and
\(\beta_i\geq\alpha_{i+1}-2\).  The orbit columns are
\[
 (2a_1,\ c(a_2,b_1),c(a_3,b_2),\ldots).
\]
The minimum polynomial has initial factor \(D_{a_1}\).
\end{enumerate}
\end{lemma}

\begin{proof}
We spell out the column count in the Springer partition formulas
\cite[\S2]{AHS}, \cite[\S\S5.2, 7.2--7.3]{JLS}.
In type \(C\), interleave the even rows
\(2\alpha_1,2\beta_1,2\alpha_2,2\beta_2,\ldots\).
Distinguishedness says that an ascending adjacent pair has the form
\((2j-2,2j)\); replace it by \((2j-1,2j-1)\).
Before replacement the two columns \(2j-1,2j\) both have height
\(a_j+b_j\).  The indicator strings for
\(\alpha_i\geq j\) and \(\beta_i\geq j\) contain \(a_j\) and \(b_j\)
initial ones.  Their interleaving has \(b_j-a_j\) upward transitions
if \(b_j\geq a_j\), and \(a_j-b_j-1\) otherwise.  Each replacement
raises the odd column by one and lowers the even column by one.
This gives exactly \eqref{cl:pair-function}.  The distinguished
inequalities, equivalently
\(a_j\geq b_{j+1}\) and \(b_j\geq a_{j+1}-1\), show that the
concatenation is decreasing.

For type \(B\), remove the first column of \(\beta\).
The pair \((\alpha,(\beta_i-1)_+)\) satisfies the type-\(C\)
inequalities.  Counting columns in the interleaved rows
\((2\alpha_i+1,2\beta_i-1)\), with ascending pairs averaged,
adds the initial column \(2b_1+1\) to the type-\(C\) tail.
For type \(D\), remove the first column of \(\alpha\) instead;
the same count in \((2\alpha_i-1,2\beta_i+1)\) adds \(2a_1\).
The factorizations of \eqref{cl:signed-specht} give the claimed
head factors.
\end{proof}

The tensor calculation will always use the same elementary observation.

\begin{lemma}\label{cl:common-discriminant}
Let \(L\) be a parabolic subgroup of \(M=W_y\), occurring among the
\(p\)-th-root stabilizers in Proposition~\ref{op:tensor}.
Suppose that the completed ideals of a finite collection of actual
source families contain \(\Delta_Lh_1,\ldots,\Delta_Lh_m\),
respectively, with every \(h_i\in S_y^L\).  The completed coefficient
ideal of their tensor product and block closure contains
\[
 \Delta_L\prod_{i=1}^m h_i .
\]
Its support bound is the intersection of the bounds of the source
families.
\end{lemma}

\begin{proof}
Use the term with \(L_t=L\) in formula~\eqref{op:tensor-formula}.
It sends \(\Delta_Lh_i\) and \(\Delta_Lh_{i+1}\) to
\(\Delta_Lh_ih_{i+1}\).  Iteration proves the first assertion.
The corresponding operations are tensor products and block
projections of actual objects, so the support assertion follows
from the support interface and Theorem~\ref{lift:whole}.
\end{proof}

\begin{lemma}\label{cl:root-sheets}
Let \(y\) be a full-rank torus point in type \(B_d,C_d\) or \(D_d\),
and let \(p>h\).  Each common parabolic \(L\) displayed in
Propositions~\ref{cl:c-generation}, \ref{cl:b-generation} and
\ref{cl:d-generation-nonvery} is \(W_t\) for some \(t\) with \(t^p=y\).
\end{lemma}

\begin{proof}
The vector coordinates of \(y\) are \(\epsilon_i\in\{1,-1\}\).
The displayed groups consist of symmetric coordinate blocks and,
in orthogonal type, retained plus and minus heads of sizes \(r,s\).
Assign to each symmetric block a common value \(z\) satisfying
\(z^p=\epsilon_i\).  For blocks of the same sign, choose values from
distinct pairs \(\{z,z^{-1}\}\), excluding \(z=\epsilon_i\).
There are \((p-1)/2\) such pairs for each sign.  Values belonging to
different signs are neither equal nor inverse, since their \(p\)-th
powers differ.  On each retained head put \(z=\epsilon_i\).
Thus permutations preserving the chosen values give exactly the
prescribed symmetric factors; coordinate flips occur only in the heads.

For types \(B_d,C_d\), the inequality \(p>2d\) provides at least
\(d\) pairs, enough for all symmetric blocks.  For type \(D_d\),
the inequality \(p>2d-2\) provides at least \(d-1\) pairs.
By Lemma~\ref{cl:distinguished-columns}, every nonempty distinguished
local \(D\)-label has a nonempty head.  The tail therefore contains
at most \(d-1\) symmetric blocks.

For \(\operatorname{Sp}_{2d}\), these vector coordinates already
define \(t\), with the required stabilizer.  For a Spin torus they
have two lifts.  Multiplication by the nontrivial element in the
kernel of \(\operatorname{Spin}\to\operatorname{SO}\) interchanges
their \(p\)-th powers because \(p\) is odd.  Exactly one lift
therefore has \(p\)-th power \(y\).

To compute its stabilizer, let \(e_i\) be the \(i\)-th vector
coordinate character and use the spin weight
\(\omega=(e_1+\cdots+e_d)/2\).  A coordinate permutation fixes
\(\omega\).  Flipping coordinates in a set \(I\) sends it to
\(\omega-\sum_{i\in I}e_i\), changing its value by
\(\prod_{i\in I}z_i^{-1}\).  Generic tail values exclude coordinate
flips.  In the heads this product is \((-1)^{|I_-|}\), where \(I_-\)
is the set of flipped minus-head coordinates.  In odd orthogonal
type the lift stabilizer is consequently \(B_r\times D_s\) on the
heads.  In even orthogonal type the global even-sign condition
also forces an even number of plus-head flips, giving
\(D_r\times D_s\).  Together with the symmetric factors these
are precisely the stated groups \(L\).
\end{proof}

If \(L_j=\mathfrak S_{a+b}\) permutes the variables in one
column pair, the alternation of \(D_a(I)B_b(J)\) is nonzero.
Indeed its alternant exponents are
\[
 \{0,2,\ldots,2a-2\}\ \cup\ \{1,3,\ldots,2b-1\},
\]
which are all distinct.  The alternant is divisible by the
ordinary Vandermonde \(\Delta_{L_j}\), with invariant quotient.

\subsection{Symplectic sources at the full-rank points}

For \(G=\operatorname{Sp}_{2d}\), a full-rank torus point has
stabilizer \(M=B_u\times B_v\), on its \(+1\) and \(-1\)
coordinate blocks.  Choose distinguished local types
\((\alpha_+,\beta_+)\) and \((\alpha_-,\beta_-)\).
For one column position, abbreviate the heights to
\((a_+,b_+)\) and \((a_-,b_-)\).  Write
\[
 (X,Y)=c(a_+,b_+)+c(a_-,b_-),\qquad m=(X+Y)/2,
\]
where pairs are added componentwise.

\begin{lemma}\label{cl:c-pair-source}
There is an actual minuscule finite affine-parabolic source on these
\(m\) coordinates whose exact symplectic orbit has columns
\((X,Y)\), and whose local coefficient ideal contains the minimum
copy of
\[
 ((1^{a_+}),(1^{b_+}))
       \boxtimes ((1^{a_-}),(1^{b_-})).
\]
\end{lemma}

\begin{proof}
For a standard two-column \(B\)-block \((1^a;1^b)\), the exact
family orbit in symplectic type has columns
\begin{equation}\label{cl:b-family-columns}
 \begin{cases}
 (2b,2a),&a\leq b,\\
 (2a-1,2a-1),&a=b+1,\\
 (2a-2,2b+2),&a\geq b+2.
 \end{cases}
\end{equation}
In the first two cases the finite label is special.  In the last
case its sorted defect-one symbol has special representative
\((1^{b+1};1^{a-1})\); Lemma~\ref{cl:distinguished-columns}
then gives the third line.  A special two-column \(D\)-block
\(\{1^a;1^b\}\) gives \((2a-1,2b+1)\) when \(a>b\), and
\((2a,2a)\) when \(a=b\), by
\eqref{cl:finite-label-rule}.

The required choices are
\[
\begin{array}{c|c}
\text{local orientations}&\text{standard finite source block}\\ \hline
B,B&B_m:\ (1^{a_++a_-};\,1^{b_++b_-})\\
D,D&B_m:\ (1^{a_++a_-};\,1^{b_++b_-})\\
D,B\text{ or }B,D&
D_m:\ \{1^{a_++b_-};\,1^{b_++a_-}\}.
\end{array}
\]
For the first line, the first case of
\eqref{cl:b-family-columns} applies.  For the second line the
two strict inequalities give
\(a_++a_-\geq b_++b_-+2\), so the third case applies.
For the mixed line the two heights are unequal; the larger
height is the one associated with the \(D\)-oriented local
pair.  Substitution gives \((X,Y)\) in all cases.

In the \(B\)-sources, splitting a vertical partition between
the two local coordinate blocks has
Littlewood--Richardson coefficient one in each color.
In the \(D\)-source use the affine subgroup fixing
\(\xi=(1/2,\ldots,1/2)\) on its coordinates.  At a plus
coordinate its finite character is trivial; on the minus
coordinates it is the sign-subgroup character, which
interchanges the two colors.  Thus the global ordered
extension with heights
\((a_++b_-,b_++a_-)\), restricted to the whole intersection
with \(M\) and twisted by that character, contains the
required local type.  Both ordered extensions restrict to
the same nondegenerate \(D_m\)-representation, so there is
no choice of a degenerate half here.  The exact finite
Mackey formula and Lemma~\ref{cl:matrix-block} give the
whole local isotypic ideal, and hence its minimum copy.
If \(m=1\), the mixed pair is \((1,0)\) and its minimum
polynomial is \(1\); use the identity source.
\end{proof}

\begin{proposition}\label{cl:c-generation}
At every full-rank symplectic torus point, each local
trivial-local-system minimum Springer copy \(U_{\mathcal O}\)
is contained in the completed ideal of a finite actual source
family with support in the ambient orbit closure of
\(\mathcal O\).
\end{proposition}

\begin{proof}
Let \(\lambda\) be the row union of the two local symplectic
partitions.  Its columns are the decreasing list
\[
 (X_1,Y_1,X_2,Y_2,\ldots),\qquad
 (X_j,Y_j)=c(a_j^+,b_j^+)+c(a_j^-,b_j^-).
\]
Put \(m_j=(X_j+Y_j)/2\).  For each \(j\), use
Lemma~\ref{cl:c-pair-source} on group \(j\), and a
symmetric-group longest source on every other group.
By the finite label rule its bound \(\sigma_j\) is the
symplectic collapse of the partition with columns
\begin{equation}\label{cl:c-cut}
 (m_1,m_1,\ldots,m_{j-1},m_{j-1},X_j,Y_j,
                       m_{j+1},m_{j+1},\ldots).
\end{equation}
This list is decreasing.  Pair averaging decreases column
dominance, so its uncollapsed row partition lies above
\(\lambda\).  Since \(\lambda\) is symplectic, it remains
below the collapse.

For a partition \(\nu\), the rank of the \(k\)-th power of a
nilpotent with partition \(\nu\) is
\[
 r_k(\nu)=|\nu|-\sum_{i=1}^k\nu'_i.
\]
Every even column prefix in \eqref{cl:c-cut} equals the
corresponding prefix of \(\lambda\), and the odd prefix
ending at \(X_j\) equals it for cut \(j\).
Collapse can only increase the column prefixes, and cannot
cross \(\lambda\).  Therefore
\begin{equation}\label{cl:c-orbit-meet}
 \min_j r_k(\sigma_j)=r_k(\lambda)\quad\text{for every }k,
 \qquad
 \bigcap_j\overline{\mathcal O_{\sigma_j}}
       =\overline{\mathcal O_\lambda}.
\end{equation}

Choose disjoint column coordinate groups and put
\[
 P_j=D_{a_j^+}B_{b_j^+}D_{a_j^-}B_{b_j^-},\quad
 L_j=\mathfrak S_{a_j^++b_j^+}
           \times\mathfrak S_{a_j^-+b_j^-},\quad
 L=\prod_jL_j .
\]
Lemma~\ref{cl:root-sheets} realizes \(L\) as a \(p\)-th-root stabilizer.
The exact local block inclusion puts \(P_j\) in the active
ideal; each passive longest source supplies
\(\Delta_{L_i}\).  Thus the \(j\)-th ideal contains
\[
 g_j=\operatorname{Alt}_{L_j}(P_j)
                     \prod_{i\neq j}\Delta_{L_i}
       =\Delta_L h_j,\qquad h_j\in S_y^L .
\]
The distinct even and odd exponent sets prove every
alternant nonzero.  Lemma~\ref{cl:common-discriminant}
produces
\[
 \Delta_L\prod_jh_j
    =\prod_j\operatorname{Alt}_{L_j}(P_j)
    =\operatorname{Alt}_L\left(\prod_jP_j\right)\neq0 .
\]
The product before alternation is the signed column Specht
polynomial in the unique minimum copy of the desired local
type.  Its nonzero group-algebra projection remains in that
copy, and \(M\)-saturation gives all of it.  The support
bound is \eqref{cl:c-orbit-meet}.  The construction has
one cut for each nonempty pair, and is finite in every
rank.  In type \(B_u\times B_v\) the corresponding minimum
Specht ideal is also the full isotypic ideal
\cite[Proposition 7.6]{DMRV}; only the minimum-copy assertion
is needed for the general downset argument.
\end{proof}

\subsection{Orthogonal mixed points and complete intersection groups}

We next treat the simply connected orthogonal groups.  Their full-rank
centralizers have Weyl groups
\[
 B_u\times D_v\quad\text{for }\operatorname{Spin}_{2d+1},
 \qquad
 D_u\times D_v\quad\text{for }\operatorname{Spin}_{2d}.
\]
Their vector torus coordinates are \(+1\) and \(-1\).
All lifts to the Spin torus will be retained.
The head-and-pair formulas in Lemma~\ref{cl:distinguished-columns}
reduce the construction to local heads and one pair at a time.

We make explicit a point about the finite intersections.
An affine parabolic at the half-shift end fixes a rational
vector \(\xi\), and its constant character on an element \(h\)
fixing the torus point is \(y^{\xi-h\xi}\).
When coordinates are split into two global ends and two
local signs, the intersection need not be a product of
four even-sign groups.  It contains coupled odd sign
changes between quadrants.  We shall compute restrictions
in the product of the four hyperoctahedral overgroups,
twist there by the sign character in the half-shift minus
quadrant, and only then restrict to the whole intersection.
This retains the value on every coupled element.

\begin{lemma}\label{cl:orthogonal-retention}
For the active blocks specified below, vertical-column
Littlewood--Richardson restriction, with the indicated
half-shift character, puts the desired local head-and-pair
minimum polynomial in the source ideal.  Passive
symmetric-group longest factors supply the ordinary
column discriminants with trivial cocycle.
For a balanced local type-\(D\) label, the initial
assertion is occurrence of at least one nonzero
minimum-half component; the individual halves are
treated in Lemma~\ref{cl:half-switch}.
\end{lemma}

\begin{proof}
The exact finite-block coefficient formula takes the
restriction of the global block to the full intersection,
twists by \(y^{\xi-h\xi}\), and induces to the local
stabilizer.  A common constituent of those restrictions
therefore supplies the entire corresponding local
isotypic ideal, by the matrix-block calculation.

On the four hyperoctahedral overgroups, the character is
the sign of coordinate flips in the quadrant which lies
both at the half-shift end and in the minus block.
Tensoring by this character exchanges its two partition
colors.  The vertical Littlewood--Richardson constituents
listed below thus give the desired restrictions before
passing to the full intersection, so they also give them
after restriction.  In particular their character on a
coupled pair of odd flips is retained.  Each passive
symmetric block has constant \(\xi\), hence
\(\xi-h\xi=0\), and its determinant restricts to the
ordinary determinant of its intersection.  Its coefficient
image therefore contains the corresponding discriminant.
Adjoining the remaining passive column pairs preserves
the required full local constituent: in each color the
rowwise sum of its vertical column partitions is the
desired partition, and the corresponding Cartan
Littlewood--Richardson coefficient is one.  On an
unsigned pair group the determinant occurs in the
restriction of the required two-column type, again
with coefficient one.  Thus ordinary support containment
applies to the complete target representation selected
by the finite Mackey formula.
\end{proof}

\subsection{Odd orthogonal head-and-pair sources}

Write a plus-side distinguished head and pair as \((r;a,b)\),
and a minus-side distinguished head and pair as \((s;c,d)\).
Thus
\[
 F_+=(1^a;\,1^r+1^b),\qquad
 F_-=\{1^s+1^c;\,1^d\},
 \qquad r\geq a-1,\ r\geq b,\ s\geq c,d .
\]
The local row union has columns
\begin{equation}\label{cl:odd-head-pair}
 H=2(r+s)+1,\qquad (X,Y)=c(a,b)+c(c,d).
\end{equation}
The affine Coxeter diagram has two finite \(B\)-ends.
For \(P\in\{r,b\}\), \(Q\in\{s,c\}\), use the standard
blocks
\begin{equation}\label{cl:odd-pair-blocks}
 E_1=(1^{a+Q};\,1^{P+d}),\qquad
 E_2=(\varnothing;\,1^{r+b-P+s+c-Q})
\end{equation}
on the untwisted and half-shift ends respectively.
The first is minuscule and the second is longest.
The special representative of \(E_1\) is
\[
 (1^u;1^v),\qquad
 u=\min(a+Q,P+d+1),\quad
 v=\max(P+d,a+Q-1).
\]
Writing \(z=r+b-P+s+c-Q\), truncated induction gives
\((1^u;1^v+1^z)\).

\begin{lemma}\label{cl:odd-active}
For every choice of local orientations there is an actual active
source whose bound contains the target in
\eqref{cl:odd-head-pair} and whose two largest column
prefix is \(H+X\).
\end{lemma}

\begin{proof}
For orientations \(B,B\), choose \(P=b,Q=c\) in
\eqref{cl:odd-pair-blocks}.  Then \(z=r+s\),
\(a+c\leq b+d\), and \(r+s\geq b+d\).
The induced label has columns
\((H,2(b+d),2(a+c))=(H,X,Y)\).
For orientations \(D,D\), make the same choice.
Now \(a+c\geq b+d+2\), so
\(u=b+d+1\), \(v=a+c-1\), and \(z=r+s\geq v\).
The columns are
\((H,2(a+c)-2,2(b+d)+2)=(H,X,Y)\).

For orientations \(D,B\), take \(P=r,Q=s\).
Here \(z=b+c\) and both \(a+s\) and \(r+d+1\) are
at least \(b+c+1\).  Thus \(u\geq z+1\) and
\(v\geq u-1\).  Its final column is \(2z+1=Y\),
so its first two columns sum to \(H+X\).
The first column need not itself be \(H\), which will
be supplied by a separate head cut.

The remaining orientation \(B,D\) uses
Proposition~\ref{cl:pure-two-row}.  Put
\[
 P_0=r+s,\qquad R_0=b+c,
\]
and use
\begin{equation}\label{cl:odd-pure-active}
 E_1=(1^a;1^d),\qquad
 E_2=(\varnothing;\,1^{P_0}+1^{R_0})
\end{equation}
on the two ends.  The inequalities imply \(P_0\geq R_0\).
If \(u=\min(a,d+1)\) and \(v=\max(d,a-1)\), their special
representatives truncate-induce to
\[
 (1^{R_0}+1^u;\,1^{P_0}+1^v).
\]
Since \(P_0\geq R_0>u,v\) and \(v\geq u-1\), this is
distinguished.  Its columns are
\[
 (2P_0+1,\ 2R_0-1,\ 2v+1,\ 2u-1,\ 1),
\]
with the last two entries omitted when \(u=0\).
The first two entries are \(H,X\), and the remainder
has total \(Y=2(a+d)+1\).

We verify the local occurrence, which also supplies the
lower orbit inequality.  In \eqref{cl:odd-pair-blocks},
split the plus beta columns into \(P,r+b-P\), and the
minus alpha columns into \(Q,s+c-Q\).  The remaining
plus alpha and minus beta columns lie in the first end.
Vertical restriction has coefficient one, and the
half-shift minus twist turns the second minus beta
column into the required alpha column.  For
\eqref{cl:odd-pure-active}, the required coefficient is
the transpose-Cartan coefficient
\[
 c_{\,1^r+1^b,\ 1^s+1^c}^{\,1^{r+s}+1^{b+c}}=1 .
\]
The half-shift twist again changes the minus color,
and \(E_1\) supplies its remaining two columns.
Lemma~\ref{cl:orthogonal-retention} gives the full
intersection occurrence in all four cases.
The constant matrix-block argument in the proof of
Proposition~\ref{ord:containment}, applied to these
selected local blocks, forces the target orbit to lie
in each source bound.
\end{proof}

\begin{proposition}\label{cl:b-generation}
At every full-rank torus point for
\(\operatorname{Spin}_{2d+1}\), every local
trivial-local-system minimum Springer copy has a finite
actual source family with the exact ambient orbit bound.
\end{proposition}

\begin{proof}
Write \(F_+,F_-\) for the full local Springer labels.
Use Lemma~\ref{cl:odd-active} for each tail-pair
position \(j\), and symmetric-group longest factors
on all other positions.  Add a head source:
the ordinary \(B_{r+s}\) longest object on the
combined heads, with the same passive symmetric
factors.  The common local parabolic is
\[
 L=B_r\times D_s\times
   \prod_j\bigl(
     \mathfrak S_{a_j+b_j}\times
     \mathfrak S_{c_j+d_j}\bigr).
\]
This is a \(p\)-th-root stabilizer by Lemma~\ref{cl:root-sheets}.
The head source is ordinary, with fixed point
\(\xi=0\), so its character is untwisted and its
local image contains \(\Delta_L\).
If an active minus-side label is balanced, apply the
odd-orthogonal half switch described after
Lemma~\ref{cl:half-switch} to that source ideal first.
Choose the flipped coordinate in its head, so all passive
coordinates stay fixed.  Central stability gives both
minimum halves at the same bound, and hence the unprojected
active minimum polynomial.
The \(j\)-th active source contains
\(\Delta_Lh_j\), where \(h_j\) is obtained by
alternating \(D_{a_j}B_{b_j}\) and
\(D_{c_j}B_{d_j}\) within their pair groups,
and dividing by those two Vandermondes.
The alternants are nonzero by their distinct
even and odd exponent sets.
Lemma~\ref{cl:common-discriminant}, including the
head factor \(1\), gives
\[
 \Delta_L\prod_jh_j
 =\operatorname{Alt}_L(P_{F_+}P_{F_-})\neq0 .
\]
This is a nonzero vector in the target minimum
copy, and \(M\)-saturation gives the copy.

Let the target columns be
\((H,X_1,Y_1,X_2,Y_2,\ldots)\).
The head source gives every odd prefix: its
head and its preceding averaged pairs have
the same sum as the target prefix.
For the even prefix ending at \(X_j\), use
the \(j\)-th active source; its first two
active columns sum to \(H+X_j\), and the
passive preceding pairs retain their totals.
These selected columns are a subset of the
appropriate size in the raw source partition,
so the largest columns have at least that
sum.  Orthogonal collapse can only increase it.
Conversely the full-intersection occurrence
of the target in every source, including the
passive factors, and
Proposition~\ref{ord:containment}, give the
opposite inequality.  Thus at each prefix
one source attains the target exactly.
The rank functions consequently have
pointwise minimum equal to that of the
target, and the intersection of the source
closures is its orbit closure.

If a local \(D\)-type is degenerate, an odd
coordinate flip in that local block is a
global \(B\)-Weyl element.  It fixes the
vector torus values and may change the
Spin lift by the central element.  The
central stability proved in
Lemma~\ref{cl:central-stability} returns to
the same Spin point and exchanges the
two halves.  Their ambient odd orthogonal
orbit is the same.  Thus both required
halves are supplied at the same bound.
\end{proof}

\subsection{Even orthogonal head-and-pair sources}

At a full-rank mixed point of \(\operatorname{Spin}_{2d}\), write
\[
 F_+=\{1^r+1^a;\,1^b\},\qquad
 F_-=\{1^s+1^c;\,1^d\},\qquad
 r\geq a,b,\quad s\geq c,d,\quad P=r+s .
\]
The target head is \(H=2P\), and its tail pair is
\((X,Y)=c(a,b)+c(c,d)\).
Use the two \(D\)-ends of the affine diagram.  A two-column
block means a minuscule source from
Proposition~\ref{cl:minuscule}; when it is balanced retain
the two actual fork sources at this stage.

\begin{lemma}\label{cl:even-active}
The following standard active blocks supply a nonzero target
local minimum and a source bound whose first two column
prefix is \(H+X\):
\[
\begin{array}{c|c|c}
\text{orientations}&\text{untwisted end}&\text{half-shift end}\\ \hline
B,B&\{1^P;1^{b+d}\}&\{1^a;1^c\}\\
D,B&\{1^P;1^b\}&\{1^{a+d};1^c\}\\
B,D&\{1^P;1^d\}&\{1^a;1^{b+c}\}\\
D,D&\{1^P+1^{a+c};\varnothing\}&\{1^d;1^b\}.
\end{array}
\]
For a balanced local type this initially supplies at least
one nonzero half.  The individual required halves are
obtained in Lemma~\ref{cl:half-switch} and
Proposition~\ref{cl:very-even}.
\end{lemma}

\begin{proof}
Only the last row uses a new source.  There
\(R=a+c\geq2\) and \(P\geq R\), so
Proposition~\ref{cl:pure-two-row} supplies the first block.
Its special representative is
\(\{(2,1^{P-1});1^{R-1}\}\).

For the intersection calculation, split the coordinates into
quadrants \(11,12,21,22\), with the first index specifying
the global end and the second the local sign.
In the product of their hyperoctahedral overgroups use
the following ordered bipartitions:
\[
\begin{array}{c|c|c|c|c}
 &11&12&21&22\\ \hline
B,B&(1^r;1^b)&(1^s;1^d)&(1^a;\varnothing)&
                                  (\varnothing;1^c)\\
D,B&(1^r;1^b)&(1^s;\varnothing)&(1^a;\varnothing)&
                                  (1^d;1^c)\\
B,D&(1^r;\varnothing)&(1^s;1^d)&(1^a;1^b)&
                                  (\varnothing;1^c)\\
D,D&(1^r+1^a;\varnothing)&(1^s+1^c;\varnothing)&
                    (\varnothing;1^b)&(1^d;\varnothing).
\end{array}
\]
Vertical-column restriction gives the two global-end
representations in each row.  In the last row the
nontrivial coefficient is
\[
 c_{\,1^r+1^a,\ 1^s+1^c}^{\,1^{r+s}+1^{a+c}}=1 .
\]
Exchange the colors in quadrant \(22\), as required by
the half-shift character.  The local columns then assemble
to \(F_+\) and \(F_-\).  Restricting these common overgroup
constituents to the whole actual intersection proves the
desired occurrence, including the coupled odd flips.
When a local unordered type is balanced, take a nonzero
projection onto one of its two halves; occurrence of the
other half is not inferred merely by projection.

We compute the source bounds from special finite
representatives.  In the \(B,B\) row set
\(u=\max(a,c)\), \(v=\min(a,c)\).
The induced distinguished label has alpha columns
\((P,u)\) and beta columns \((b+d,v)\).
Since \(P\geq b+d\geq u\geq v\), its first two
orbit columns are \((2P,2(b+d))=(H,X)\).
For \(D,B\), its alpha columns are \((P,a+d)\)
and its beta columns are
\((\max(b,c),\min(b,c))\).  Since
\(a+d>\max(b,c)\), its first two orbit columns
are \((2P,2(a+d)-1)=(H,X)\).
The \(B,D\) calculation gives
\((2P,2(b+c)-1)=(H,X)\).

For \(D,D\), put \(R=a+c\),
\(u=\max(b,d)\), \(v=\min(b,d)\).
Induction of the special first label and the second
two-column label gives alpha columns \((P,u,1)\)
and beta columns \((R-1,v)\) when \(u>0\).
If \(u=v=0\), the alpha columns are \((P,1)\).
Because \(P\geq R\geq b+d+2\), these labels are
distinguished.  Their first two orbit columns are
\((2P,2R-2)=(H,X)\).
The remaining columns are \((2u,2v,2)\) if \(v>0\),
\((2u,1,1)\) if \(v=0<u\), and \((2)\) if \(u=0\).
Their total is \(Y=2(b+d)+2\).
The finite cell rule \eqref{cl:finite-label-rule} therefore
gives exactly the required prefix in every row.
The local block occurrence and ordinary support containment
give the reverse orbit inequality, as in the odd case.
\end{proof}

\begin{proposition}\label{cl:d-generation-nonvery}
For a target whose ambient even orthogonal partition is not
very even, the active sources of Lemma~\ref{cl:even-active},
together with one head source, give a finite actual source
family containing every required local minimum copy and
having exactly the target orbit bound.
\end{proposition}

\begin{proof}
Write \(F_+,F_-\) for the full local Springer labels.
For pair \(j\), use its active row and passive
symmetric-group longest factors at all other positions.
Take as head source the ordinary \(D_P\) longest
object, with all pairs passive.  Use the common
parabolic
\[
 L=D_r\times D_s\times
   \prod_j\bigl(\mathfrak S_{a_j+b_j}
                   \times\mathfrak S_{c_j+d_j}\bigr).
\]
This is a \(p\)-th-root stabilizer by Lemma~\ref{cl:root-sheets}.
The head source has fixed point \(0\), so its
coefficient image contains the untwisted
\(\Delta_L\).  The active sources contain
the full active minimum polynomials, as follows.
For a full local label \(\{\alpha,\beta\}\) with
\(\alpha_i\geq\beta_i\), its \(j\)-th active label
\(\{1^r+1^{a_j};1^{b_j}\}\) is balanced only if
\(a_j=\alpha'_{j+1}=0\) and \(b_j=\beta'_j=r=\alpha'_1\).
These equalities force \(\alpha=\beta=(j^r)\).
Thus at most one active local factor is balanced here.
For each such source, apply Lemma~\ref{cl:half-switch}
before forming the tensor product, choosing the two flipped
coordinates in the heads.  It supplies both active halves
at the same bound and fixes every passive coordinate.
Consequently the active source for pair \(j\) contains
\(\Delta_Lh_j\), where \(h_j\) is the invariant
quotient of the two pair alternants.
The distinct-exponent calculation and
Lemma~\ref{cl:common-discriminant} give
\[
 \Delta_L\prod_jh_j
   =\operatorname{Alt}_L(P_{F_+}P_{F_-})\neq0 .
\]
If a local factor is balanced, this vector first
gives a nonzero minimum-half component.

The source orbit meet is the exact target:
the head source supplies every odd column
prefix, and the \(j\)-th active source supplies
the even prefix ending at its first pair column.
The preceding passive averages retain their totals.
As in Proposition~\ref{cl:b-generation}, selected
columns give one inequality, collapse strengthens
it, and the complete local block occurrence gives
the reverse inequality by
Proposition~\ref{ord:containment}.
Rank functions now give the asserted meet.
There is only one even orthogonal orbit for
this non-very-even partition.

If exactly one local factor is balanced,
Lemma~\ref{cl:half-switch} exchanges its two
halves within the completed ideal of this
final tensor family, at the same point and
the same support bound.  This supplies each
required half.  If neither factor is balanced
the minimum copy is irreducible.
If both nonempty factors were balanced, the
ambient partition would be very even, which
is excluded here and treated next.
\end{proof}

\subsection{Central homogeneity and the two orthogonal halves}

\begin{lemma}\label{cl:central-stability}
For a simply connected classical orthogonal group at an odd
prime \(p\), the coefficient ideal of an actual source family
with a fixed ordinary support bound is stable under central
translation on the complex torus.  The same holds after a
finite number of tensor operations and block projections.
\end{lemma}

\begin{proof}
Let \(X\) and \(Q\) be the weight and root lattices.
The weights of a tilting module \(T_p(\lambda)\) are all
congruent to \(\lambda\) modulo \(Q\).  Thus its character
is homogeneous for \(X/Q\).  Tensor products preserve this
grading and linkage projections preserve each homogeneous
component.  The Weyl numerator \(\Delta\) has central class
\(\rho\), since \(w\rho-\rho\in Q\).

In the principal coefficient extraction, an exponent is
of the form \(w\rho+p\nu\).  For a homogeneous character
of class \(\lambda\), its coefficient therefore satisfies
\[
 p\nu\equiv\lambda\pmod Q.
\]
The center of a Spin group has order a power of \(2\);
multiplication by the odd integer \(p\) is consequently
invertible on \(X/Q\).  Coefficient extraction preserves
homogeneous classes, with their indices permuted by
this inverse.  The coefficient ideal generated by the
source family is therefore an \(X/Q\)-graded ideal.

Translation by \(z\in Z\) multiplies every homogeneous
component by its nonzero central scalar, and hence
preserves the ideal.  This argument applies to the
already specified source family at its original bound,
including its tensor and block closure.

Equivalently, in a finite affine source the exponents
\(\xi-h\xi\) belong to \(Q\), so central translation
preserves its finite character.  In the tensor
formula, choose the unique central \(p\)-th root of
\(z\).  It permutes the \(p\)-th-root sheets, leaves
their root stabilizers unchanged, and changes the true
Weyl numerator only by its nonzero \(\rho\)-scalar.
This also shows directly that the completed tensor
formula respects the same symmetry.
\end{proof}

\begin{lemma}\label{cl:half-switch}
Let \(y\) be a mixed full-rank point for
\(\operatorname{Spin}_{2n}\), with nonempty plus and
minus blocks and stabilizer \(D_u\times D_v\).
Let \(J\) be a Weyl-stable coefficient ideal as in
Lemma~\ref{cl:central-stability}.
There is an automorphism of \(\widehat J_y\) whose
linear action is an odd coordinate flip in each local
factor.  If exactly one local irreducible type is
degenerate, occurrence of one of its minimum halves
in \(\widehat J_y\) implies occurrence of the other,
with the nondegenerate factor unchanged.
\end{lemma}

\begin{proof}
Use
\[
 X=\mathbb Z^n+\mathbb Z\omega,\quad
 \omega=\tfrac12(e_1+\cdots+e_n),\qquad
 Q=\{(a_i)\in\mathbb Z^n:\textstyle\sum_i a_i\text{ is even}\}.
\]
Choose \(i\) in the plus block and \(j\) in the
minus block, and let \(r_0=\sigma_i\sigma_j\)
invert these two vector coordinates.
Then \(r_0\in W(D_n)\).  It fixes all vector
coordinate values \(y^{e_k}=\pm1\), but
\[
 r_0\omega=\omega-e_i-e_j,\qquad
 (r_0y)^\omega=-y^\omega .
\]
Let \(c\) be the central element with
\(c^{e_k}=1\) and \(c^\omega=-1\).
It has order two and \(r_0y=cy\).
The composition of \(r_0\) with translation
by \(c\) therefore fixes \(y\) and preserves
\(\widehat J_y\), by Weyl and central stability.
In logarithmic coordinates its derivative is
exactly \(r_0\); central translation has the
identity derivative.  Thus it preserves
degree and nonzero lowest vectors and
induces one odd flip on each local factor.

Clifford theory for \(D_m\triangleleft B_m\)
shows that odd conjugation fixes a
nondegenerate unordered representation
\(\{\alpha,\beta\}\), \(\alpha\neq\beta\),
and exchanges the two halves of a balanced
label \(\{\alpha,\alpha\}\).
Applying the automorphism to a nonzero
minimum vector gives the other half.
The operation acts on the completed ideal
of the final tensor family, so the original
support intersection remains unchanged.
\end{proof}

An empty factor has no half choice.  A formal \(D_1\)
coordinate is also not a degenerate representation
factor and requires no odd-flip construction.
For odd orthogonal groups the same argument uses a
single minus-coordinate flip in the global \(B\)-group,
followed by the same central correction on the Spin
torus.  It exchanges the two local \(D\)-halves and
does not change their ambient odd orthogonal orbit.

\begin{proposition}\label{cl:very-even}
For \(\operatorname{Spin}_{2n}\), each of the two ambient
very-even orbit closures separately has actual sources
for all its compatible local trivial-local-system
minimum copies.
\end{proposition}

\begin{proof}
Fix a full-rank point \(y\) with \(M=W_y=D_u\times D_v\),
where \(u+v=n\); either factor may be empty.
A local distinguished type-\(D\) label is balanced
exactly when its orbit is very even.  This follows
also from the row formula in
Lemma~\ref{cl:distinguished-columns}: equal
paired rows average to even rows, whereas the
first strict inequality in an ordered
distinguished bipartition leaves an odd row.
The ambient row union is very even exactly
when each nonempty local factor is balanced.
Write the local labels
\((\alpha_+,\alpha_+)\) and
\((\alpha_-,\alpha_-)\), omitting an empty
factor, and put \(a_j^\pm=(\alpha_\pm)'_j\).

Take the ordinary parabolic
\[
 K=\prod_j\mathfrak S_{\,2(a_j^++a_j^-)}
                          \subset W(D_n)
\]
and its smooth longest source.
Parabolic truncated induction of its determinant
has one of the two global balanced Springer
labels with precisely the desired very-even
partition.  The other fork embedding,
obtained by the outer diagram involution,
gives the other global orbit.  These are
two actual longest-element sources.

At \(y\), the relevant intersection is
\[
 K\cap M=\prod_j
   \bigl(\mathfrak S_{2a_j^+}
                    \times\mathfrak S_{2a_j^-}\bigr).
\]
The source is ordinary with \(\xi=0\), so
there is no affine character.  Its local
coefficient ideal contains the discriminant
of this intersection.  In each local factor
its degree is
\[
 \sum_j\binom{2a_j^\pm}{2}
      =4n(\alpha_\pm)+|\alpha_\pm|,
\]
which is exactly the minimum degree of the
balanced Springer representation.
The parabolic truncated-induction rule
therefore places a nonzero projection of
this discriminant in one local half-pair.
Let \(E\) be a local half-pair with nonzero projection of this
discriminant. That projection is still \((K\cap M)\)-anti-invariant,
so
\[
 \Hom_{K\cap M}(\det_{K\cap M},E)\ne0.
\]
The identity double-coset summand in the finite Mackey formula
has trivial cocycle here. Frobenius reciprocity gives
\(m(\det_K,E;y,0)>0\). By Lemma~\ref{loc:compression},
the source selects the full constant \(E\)-block.
Proposition~\ref{ord:containment} therefore assigns this
pair to the chosen global orbit; it cannot
be assigned to the other very-even orbit,
whose closure is incomparable at this
partition.

When both local factors are nonempty, denote the half labels
of the selected pair by \((\epsilon_+,\epsilon_-)\).
Lemma~\ref{cl:half-switch} switches both
halves simultaneously.  This gives the two
compatible pairs
\[
 (\epsilon_+,\epsilon_-),\qquad
 (-\epsilon_+,-\epsilon_-)
\]
inside the same global orbit bound.
Indeed switching one local half is induced
by an isometry of determinant \(-1\) on
one summand, so it exchanges the two global
orthogonal orbits; switching both has
determinant \(+1\) and preserves the
global orbit.  The two remaining pairs
belong to the other fork source.
If one factor is empty, the chosen global
orbit has only one corresponding local
half, already supplied by its fork source.
\end{proof}

\subsection{Type A and the local conclusion}

For a type-\(A\) partition \(\lambda\), take the Young parabolic
\[
 K_\lambda=\prod_j\mathfrak S_{\lambda'_j}.
\]
Its longest Schubert variety is a smooth partial flag
fiber, so its canonical object is independent of every
coefficient characteristic.  Its RSK shape is
\(\lambda\), and the standard block
\(S^\lambda\) occurs by column antisymmetrization.
The source is consequently in the exact ordinary
cell of \(\lambda\).  At a central torus point its
coefficient image contains the ordinary column
Specht polynomial
\(\prod_j\Delta_{\mathfrak S_{\lambda'_j}}\),
whose \(W\)-span is the unique minimum copy of
\(S^\lambda\).  Full-rank stabilizers for the
simply connected type-\(A\) torus are central;
the ordinary source has trivial cocycle there.
This supplies the required minimum copies at
all such points.

\begin{theorem}\label{cl:classical-local}
Let \(G\) be simply connected of classical type and let \(p>h\).
At each full-rank torus point \(y\), every local nilpotent
orbit \(\mathcal O\) has a finite actual source family
whose completed coefficient ideal contains its
trivial-local-system minimum Springer copy
\(U_{\mathcal O}\), and whose support is contained
in the closure of its ambient nilpotent orbit.
In even orthogonal type the two very-even closures
are treated separately.
\end{theorem}

\begin{proof}
Type \(A\) is the preceding construction,
type \(C\) is Proposition~\ref{cl:c-generation},
and odd orthogonal type is
Proposition~\ref{cl:b-generation}.
For even orthogonal type combine
Propositions~\ref{cl:d-generation-nonvery}
and \ref{cl:very-even}, using the central
homogeneity and half-switch lemmas.

The finite parity inputs hold at every odd
coefficient characteristic, since the local
intersection forms are saturated over \(\mathbb Z[1/2]\).
The operator bound in Proposition~\ref{op:full}
and the root-sheet construction in Lemma~\ref{cl:root-sheets}
require \(p>h\).
Explicitly it is \(p>2d\) for \(B_d,C_d\)
and \(p>2d-2\) for \(D_d\); it also makes
\(p\) prime to the Spin center.
\end{proof}

For any ambient closed orbit downset \(\mathcal C\), take the
finite sums of these source families over its permitted
local orbits at each full-rank point.
The ordinary inclusion
Proposition~\ref{ord:containment} and the downset
generation Proposition~\ref{ord:kato} then give the
required local equality with \(I_{\mathcal C}\).
The general globalization argument applies to these
finite source and tensor words.


\section{Finite sources in the exceptional types}\label{ex:section}

We construct the remaining generators in the finite criterion of
Proposition~\ref{loc:finite-criterion}.  Throughout this section the nodes of
$E_r$ are numbered so that the edges are
\[
 (1,3),\ (3,4),\ (2,4),\ (4,5),\ldots,(r-1,r).
\]
A string $i_1\cdots i_d$ denotes the product $s_{i_1}\cdots s_{i_d}$;
juxtaposed lines in a displayed string are concatenated.  If $J$ is a
subset of the finite simple reflections $S$, let $w_J$ be its
longest element and $W^J$ the set of minimal representatives of
right $W_J$-cosets. All words denoted by $x$ below belong to $W^J$.
We use the normalization
\[
 (H_s+v)(H_s-v^{-1})=0,\qquad C_s=H_s+v.
\]
In particular, $C_s(1)=1+s$.
For $I\subset S$, let $P_I\subset G_{\CC}$ be the standard
parabolic subgroup corresponding to $I$.

\subsection{Actual elements and finite blocks}

An \emph{actual ordinary source} is an element $w$ for which
${}^pC_w=C_w$ in the indicated range of characteristics.  This equality
identifies an indecomposable parity object, and hence an actual tilting
source under the character correspondence used above.

Our finite character labels use the ordinary Springer convention:
the trivial representation corresponds to the regular orbit.  A
label $\phi_{d,b}$ denotes an irreducible character of degree $d$
whose first coinvariant occurrence has degree $b$.  A
representation $F$ with this label is represented in the positive
Hecke normalization by
\begin{equation}\label{ex:det-convention}
 F^+=\det\otimes F.
\end{equation}
An actual source detects $F$ if
$C_w(1)$ acts nontrivially on $F^+$. Since the finite source
group algebra is semisimple,
one nonzero matrix in this block generates its full matrix algebra as
a two-sided ideal.  The source bound is the affine orbit attached to
the ordinary cell of $w$, with the finite-to-affine convention of
Proposition~\ref{ord:finite-label}; this bound depends on the
special representation of the finite family.

We use the following precise finite inputs.  The exhaustive
calculations in \cite[Appendix, especially \S5.4]{EJ} give
${}^pC_w=C_w$ for every element of every finite Weyl
group of rank at most six when $p>7$.  In types $F_4$ and $G_2$ the
only interesting primes in those calculations are $2$ and $3$, so
the corresponding whole-basis equality holds for $p>3$.  Here
``interesting'' means that the two bases differ.  In particular the $G_2$ case
includes characteristic $7$.

For a spherical (co)minuscule quotient, the ordinary and $p$-canonical
bases agree in good characteristic by \cite[Theorem~9.1]{Baine}.
We apply this to the classical minuscule quotients and to $E_7/E_6$.
In type $A$, the input needed here is smaller: every ordinary cell
has an actual parabolic-longest source.  Indeed a permutation which
reverses consecutive blocks of sizes $\lambda'_1,\lambda'_2,\ldots$
has Robinson--Schensted shape $\lambda$, and its Schubert variety is
a finite flag variety.  This gives a source in each cell for every $p$.

Here is the finite-algebra reason that these inputs supply the blocks
used later.  If every maximal right $W_K$-coset element in a finite
group $H$ is actual, the cell filtration of
$\cH(H)C_{w_K}$ supplies an actual element detecting each ordinary
constituent of $\Ind_{W_K}^{H}\det$.  To see this, specialize the
filtration at $v=1$ and project to a simple matrix block.  Its first
nonzero cell quotient is the quotient for the family of that
constituent; if every basis element of that quotient acted by zero,
the quotient would act by zero.  Thus some basis element in the
required cell has nonzero action.  For products of irreducible
components, take products of the sources.  For a special
representation one may use any positive basis element in its cell:
the positive special-module theorem gives nonzero action
\cite[Propositions~9, 13, 17 and Corollary~16]{KM}.
We shall use this last statement only for special representations.
The nonspecial actions required beyond the spherical inputs are
computed explicitly in Section~\ref{ex:matrices}.

In types $E_6,F_4,G_2$, every canonical element of every finite
standard affine parabolic is actual, with respective bounds
$p>12,p>12,p>6$. For $G_2$ the finite parabolics have types
$G_2,A_2,A_1\times A_1$ or smaller, so the same assertion includes
$p=7$. Proposition~\ref{ord:finite-generation} expresses each
ordinary based downset ideal in terms of these finite elements.
Lemma~\ref{cl:matrix-block} therefore puts its entire coefficient
image in $I^+_{\cC}$, proving $I^+_{\cC}=I_{\cC}$ in these types.
The remaining finite calculation concerns $E_7$ and $E_8$.

\subsection{Two propagation lemmas}

\begin{lemma}[Partial-Levi inflation]\label{ex:levi}
Let $I,J\subset S$, put $K=I\cap J$, and let $x\in W_I$ be minimal
in its right $W_J$-coset.  If
\[
 {}^pC_{xw_K}=C_{xw_K}\quad\text{in }\cH(W_I),
\]
then ${}^pC_{xw_J}=C_{xw_J}$ in $\cH(W)$.
\end{lemma}

\begin{proof}
Let $G_I$ be the standard Levi subgroup of $G_{\CC}$ with nodes $I$.
The closed inclusion
$G_I/(G_I\cap P_J)\longrightarrow G_{\CC}/P_J$ identifies
the Schubert variety indexed by $x$ with the same Schubert variety in
the ambient partial flag variety; it identifies their Schubert
stratifications as well \cite[Lemma~4.8]{RS}.  Normalized smooth
pullback along the full-to-partial flag projections takes its
indecomposable parity complex to the complexes indexed by $xw_K$
and $xw_J$, respectively.  It takes the characteristic-zero
intersection cohomology complex to the corresponding normalized
pullback.  Equality of the parity and intersection cohomology
characters therefore transfers between the two full flag varieties.
Equivalently, the two relevant spherical canonical coefficients are
the coefficients of the same stratified variety.  This proves the
assertion for an indecomposable source.
\end{proof}

\begin{lemma}[Common-coset propagation]\label{ex:jensen}
Suppose ${}^pC_z=C_z$, $w=sz>z$, and
\begin{equation}\label{ex:product}
 C_sC_z=C_w+\sum_{y\in Y}\mu_y C_y,\qquad \mu_y\in\ZZ_{>0}.
\end{equation}
For every $y\in Y$, suppose $w,y$ belong to a common left or right
coset of a finite standard parabolic $W_I$.  In that coset write
the upper element as a minimal coset representative times its
parabolic factor, using inversion in the left-coset case.  Suppose
that this parabolic factor $b$ satisfies ${}^pC_b=C_b$.  Then
${}^pC_w=C_w$.
\end{lemma}

\begin{proof}
Positivity of the $p$-canonical structure constants and of the
transition to the ordinary basis implies
\[
 {}^pC_w=C_w+\sum_{y\in Y}a_y C_y,
 \qquad a_y\in\ZZ_{\geq0}[v,v^{-1}].
\]
In fact this follows by comparing the ordinary-basis coefficients of
the actual product ${}^pC_s\,{}^pC_z=C_sC_z$: the leading summand
${}^pC_w$ occurs with multiplicity one, and all other contributions
are nonnegative. Let $h_{y,w}$ and ${}^ph_{y,w}$ be the
$H_y$-coefficients of $C_w$ and ${}^pC_w$, respectively.
Jensen's parabolic coefficient theorem
\cite[Corollary~3.10]{Jensen} and the equality for $b$ give
${}^ph_{y,w}=h_{y,w}$ for each $y\in Y$.  Comparing the coefficient
of $H_y$ gives
\[
 0=\sum_{t\in Y}a_t h_{y,t}.
\]
All coefficients on the right are nonnegative and $h_{y,y}=1$;
hence $a_y=0$.  This holds for every $y$.  Inversion preserves both
canonical bases and proves the left-coset assertion.
\end{proof}

The hypothesis in Lemma~\ref{ex:jensen} concerns the parabolic
upper element.  We verify it directly for the two rank-seven upper
factors below.  All other common-coset factors have connected
components of rank at most six.

\subsection{The two upper sources for the last geometric construction}

We first record these sources explicitly, because both are inputs
to the construction in Section~\ref{e8:section}.  Let
\(J=\{1,3,4,5,6,7,8\}\), of type $A_7$, and define
\begin{align*}
 x_{509}&=\mathtt{43154234565423143542},\\
 x_{1221}&=\mathtt{4315436547658765423143542}.
\end{align*}
Their lengths are $20$ and $25$, respectively.

\begin{proposition}\label{ex:inputs}
For $p>7$ one has
\[
 {}^pC_{x_{509}w_J}=C_{x_{509}w_J},\qquad
 {}^pC_{x_{1221}w_J}=C_{x_{1221}w_J}.
\]
The first equality uses only the rank-six finite input; the second
uses a smooth longest element and rank-two common-coset factors.
\end{proposition}

\begin{proof}
The word $x_{509}$ is supported on $I=\{1,2,3,4,5,6\}$, of type
$E_6$, and $I\cap J$ is of type $A_5$.  Apply
Lemma~\ref{ex:levi} and the rank-six input.

For the second equality set $z_0=w_J$.  Table~\ref{ex:1221-table}
defines $z_k=s_{i_k}z_{k-1}$ for $1\leq k\leq25$, and gives sets
$A_k$.  The words are reduced and $z_{25}=x_{1221}w_J$.
The complete ordinary multiplication identities are
\begin{equation}\label{ex:1221-products}
 C_{s_{i_k}}C_{z_{k-1}}
   =C_{z_k}+\sum_{j\in A_k}C_{s_jz_{k-1}}.
\end{equation}
There are $23$ correction terms in total, all with coefficient one.
These are identities in the spherical module
$\cH(E_8)C_{w_J}$; the multiplication rule
(\ref{app:spherical-multiplication}) gives a direct integer
Laurent-polynomial verification.  More specifically, start with
$C_{w_J}$, use the listed $i_k$, and impose bar invariance and
strict positive-degree triangularity after each multiplication.
The complete list of terms to subtract is exactly the last column
of Table~\ref{ex:1221-table}.  This is a finite verification with
$337$ nonzero spherical terms at the last step.

For $j\in A_k$ put $y=s_jz_{k-1}$.  The same root-matrix calculation
gives $\ell(y)=\ell(z_{k-1})-1$ and
\[
 z_k=s_{i_k}s_jy.
\]
Thus $y,z_k$ belong to the same left coset of
$W_{\{i_k,j\}}$, a rank-two finite group.  Its ordinary and
$p$-canonical bases agree for $p>7$.  Lemma~\ref{ex:jensen}, starting
from the smooth source $w_J$, proves all $25$ assertions in order.
\end{proof}

\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rccc}
\caption{The complete chain for the upper source $x_{1221}w_J$. Here $z_0=w_J$, $z_k=s_{i_k}z_{k-1}$, and the last column is the set $A_k$ in (\ref{ex:1221-products}).}\label{ex:1221-table}\\
\toprule
$k$ & $i_k$ & Name of $z_k$ & $A_k$\\\midrule
\endfirsthead
\toprule
$k$ & $i_k$ & Name of $z_k$ & $A_k$\\\midrule
\endhead
\bottomrule\endfoot
1 & 2 & 2 & $\varnothing$\\
2 & 4 & 3 & $\{2\}$\\
3 & 5 & 5 & $\{4\}$\\
4 & 6 & 8 & $\{5\}$\\
5 & 7 & 12 & $\{6\}$\\
6 & 8 & 18 & $\{7\}$\\
7 & 3 & 26 & $\varnothing$\\
8 & 4 & 36 & $\{3\}$\\
9 & 5 & 49 & $\{4\}$\\
10 & 6 & 66 & $\{5\}$\\
11 & 7 & 87 & $\{6,8\}$\\
12 & 2 & 113 & $\varnothing$\\
13 & 4 & 145 & $\{2\}$\\
14 & 5 & 183 & $\{4\}$\\
15 & 6 & 229 & $\{7,5\}$\\
16 & 3 & 284 & $\varnothing$\\
17 & 4 & 348 & $\{3\}$\\
18 & 5 & 422 & $\{6,4\}$\\
19 & 1 & 507 & $\varnothing$\\
20 & 3 & 605 & $\{1\}$\\
21 & 4 & 717 & $\{3\}$\\
22 & 5 & 834 & $\{4\}$\\
23 & 6 & 969 & $\{5\}$\\
24 & 7 & 1101 & $\{6\}$\\
25 & 8 & 1221 & $\{7\}$\\
\end{longtable}
\endgroup


\subsection{The additional exceptional elements}\label{ex:elements}

Table~\ref{ex:source-words} specifies the nine elements needed in
addition to the uniform finite sources.  Table~\ref{ex:source-bounds}
records the blocks that they detect.  The ordinary family label
determines the source bound.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{lll p{8.3cm}}
\caption{The nine additional source elements $w=xw_J$. Digit strings are reduced words for $x$.}\label{ex:source-words}\\
\toprule
$W$ & Name & $J$ & $x$\\\midrule
\endfirsthead
\toprule
$W$ & Name & $J$ & $x$\\\midrule
\endhead
\bottomrule\endfoot
$E_7$ & $x_{7,43}$ & $\{1,3,4,5,6,7\}$ & $\mathtt{5423143542}$\\
$E_7$ & $x_{7,259}$ & $\{1,3,4,5,6,7\}$ & $\mathtt{31435465765423143542}$\\
$E_8$ & $x_{8,1540}$ & $\{2,3,4,5,6,7\}$ & $\mathtt{3425436542765423145678}$\\
$E_8$ & $x_{8,191}$ & $\{1,2,3,4,5,6,7\}$ & $\begin{gathered}[t]\mathtt{76542345678765423143542654}\\[-2pt]\mathtt{3176542345678}\end{gathered}$\\
$E_8$ & $x_{8,232}$ & $\{1,2,3,4,5,6,7\}$ & $\begin{gathered}[t]\mathtt{24354265431765423456787654}\\[-2pt]\mathtt{231435426543176542345678}\end{gathered}$\\
$E_8$ & $x_{8,2611}$ & $\{1,3,4,5,6,7,8\}$ & $\begin{gathered}[t]\mathtt{24565423457654234587654231}\\[-2pt]\mathtt{43542}\end{gathered}$\\
$E_8$ & $x_{8,418}$ & $\{2,3,4,5,6,7,8\}$ & $\begin{gathered}[t]\mathtt{24315423456542314354276543}\\[-2pt]\mathtt{1}\end{gathered}$\\
$E_8$ & $x_{8,1356}$ & $\{2,3,4,5,6,7,8\}$ & $\begin{gathered}[t]\mathtt{24354265437654287654231435}\\[-2pt]\mathtt{426543765428765431}\end{gathered}$\\
$E_8$ & $x_{8,2794}$ & $\{1,3,4,5,6,7,8\}$ & $\begin{gathered}[t]\mathtt{31435465431765423458765423}\\[-2pt]\mathtt{143542}\end{gathered}$\\
\end{longtable}
\endgroup


\begin{table}[ht]
\centering\small
\begin{tabular}{lllrl}
\toprule
Type & Source & Ordinary block $F$ & $a$ & Bound\\
\midrule
$E_7$ & $x_{7,43}w_{A_6}$ & $\phi_{189,22}$ &22&$A_2+2A_1$\\
$E_7$ & $x_{7,259}w_{A_6}$ & $\phi_{15,28}$ &25&$A_2+A_1$\\
$E_8$ & $x_{8,1540}w_{D_6}$ & $\phi_{1400,32}$ &32&$D_4(a_1)+A_1$\\
$E_8$ & $x_{8,191}w_{E_7}$ & $\phi_{35,74}$ &74&$2A_1$\\
$E_8$ & $x_{8,232}w_{E_7}$ & $\phi_{8,91}$ &91&$A_1$\\
$E_8$ & $x_{8,2611}w_{A_7}$ & $\phi_{1050,34}$ &32&$D_4(a_1)+A_1$\\
$E_8$ & $x_{8,418}w_{D_7}$ & $\phi_{560,47}$ &47&$A_2+2A_1$\\
$E_8$ & $x_{8,1356}w_{D_7}$ & $\phi_{210,52},\phi_{50,56}$ &52&$A_2+A_1$\\
$E_8$ & $x_{8,2794}w_{A_7}$ & $\phi_{175,36}$ &32&$D_4(a_1)+A_1$\\
\bottomrule
\end{tabular}
\caption{Additional detected blocks and their source bounds.}
\label{ex:source-bounds}
\end{table}

\begin{proposition}\label{ex:actual}
The first eight elements in Table~\ref{ex:source-bounds} are actual
for $p>7$.  The last element is actual for $p>30$.  They detect the
listed blocks and have the listed source bounds.
\end{proposition}

\begin{proof}
The short word for $x_{7,43}$ is supported on
$I=\{1,2,3,4,5\}$, of type $D_5$.  Here $I\cap J$ has type $A_4$.
Lemma~\ref{ex:levi} proves its actuality directly from the finite
rank-five input.

All the other assertions of actuality in the first eight rows are
proved by the complete common-coset tables in
Appendix~\ref{app:dag}.  We describe the roots of these arguments
to make their dependencies explicit.  The $E_7/A_6$ chain for
$259$ starts at the word
$\mathtt{2315436542}$, supported on $E_6$.  The $E_8/D_6$ chain
for $1540$ starts at $\mathtt{145678}$, whose support is
$A_1+A_5$.  The $E_8/E_7$ chains for $191$ and $232$ start at
$\mathtt{345678}$, with support $A_6$.  The $E_8/A_7$ chain for
$2611$ starts at $\mathtt{65423143542}$, supported on $E_6$.
Each seed is actual by Lemma~\ref{ex:levi}.  Every ordinary product,
lower correction, and common-coset relative word is printed in the
appendix, so induction with Lemma~\ref{ex:jensen} proves the desired
equalities.

There are three auxiliary $E_7/D_5$ elements, named $1104,1455,1486$.
Their words and complete chains are also given in
Appendix~\ref{app:dag}.  Their common seed is supported on
$\{2,3,4,5,6,7\}$, of rank six, and every subsequent correction
factor has rank at most six.  The $E_8/D_7$ element $418$ is the
partial-Levi inflation of $1486$.  The chain for $1356$ starts with
the inflation of $1455$ and uses $1104$ once as a common-coset upper
factor.  In these two inflations $I=\{1,\ldots,7\}$ and
$I\cap J=\{2,\ldots,7\}$ is $D_6$; the equality of the full
upper element with the certified $E_7/D_5$ word is checked as an
equality of Weyl-group elements.  The notation $E_7/D_5$ for the
auxiliary construction records the quotient used to construct that
word; the inflations use the intersection $D_6$ computed here.

The remaining rank-seven upper factor, in the chain for $2611$,
is the $E_7/A_6$ element with short word
$\mathtt{4315436542}$.  Its short word is supported on $E_6$,
so it is itself actual by Lemma~\ref{ex:levi}.  These observations
close every leaf of the common-coset construction in a finite
rank-at-most-six input.  Finally the last row is
Theorem~\ref{e8:source}, using Proposition~\ref{ex:inputs} for its
two upper sources.

For ordinary cell membership use the complete star paths in
Table~\ref{app:star-paths}. They take each displayed full word
to the representative cell of \cite[\S6]{GH} identified in
Table~\ref{app:star-endpoints}. Every step is specified by an adjacent
pair and is verified by the integer root matrices
\eqref{app:root-matrices}. Left and right star operations preserve
two-sided cells. In the
order of Table~\ref{ex:source-bounds}, the resulting special
characters are
\[
\begin{array}{c|l}
 E_7&\phi_{189,22},\ \phi_{120,25},\\
 E_8&\phi_{1400,32},\ \phi_{35,74},\ \phi_{8,91},\
          \phi_{1400,32},\ \phi_{560,47},\ \phi_{210,52},\
          \phi_{1400,32}.
\end{array}
\]
Their minimum degrees give the printed $a$-values.
Proposition~\ref{ord:finite-label}, with the Springer tables
in \cite{LusztigIV,GeckPfeiffer}, gives the affine bounds.
The
positive special-module theorem proves detection for the special
blocks.  The four additional nonspecial blocks are verified by the
explicit actions in Section~\ref{ex:matrices}.  This proves all
the assertions, with the determinant conversion
(\ref{ex:det-convention}).
\end{proof}

There is one further source inside the affine $D_8$ subgroup of
$E_8$.  It is the pure positive $(5,3)$ source of the classical
construction.  It detects the $D_8$ character $\texttt{.22211}$,
whose family has $a=24$, with ambient bound $A_4+2A_1$.
This source is recorded as mask $510$, row $28$ in
Table~\ref{app:blocks-8}.  Its actuality is the classical geometric
construction, while its finite family and embedding determine the
displayed bound.

\subsection{The nonspecial matrix actions}\label{ex:matrices}

The following exact actions prove detection of the four nonspecial
blocks used here.  Let $R$ be an integral representation of the finite
Weyl group, set
\[
 e_J=\sum_{u\in W_J}R(u),\qquad
 C_{xw_J}=\sum_{y\in W^J}q_y(v)H_yC_{w_J}.
\]
Then its specialization acts as
\begin{equation}\label{ex:action-formula}
 Z_x=\left(\sum_yq_y(1)R(y)\right)e_J.
\end{equation}
The integral simple-reflection matrices, their class character
checks, and the vectors used in (\ref{ex:action-formula}) form part
of the explicit certificates in Appendix~\ref{app:matrices}.
The auxiliary prime used in these checks identifies the integral
representations in characteristic zero.

For $E_7$, take the $15$-dimensional representation
$\phi_{15,7}=\det\otimes\phi_{15,28}$.
Its simple-reflection traces are $5$, its commutant has dimension
one, and $\operatorname{tr}(e_J)/5040=1$ for $J=A_6$.
The ordinary spherical vector for $x_{7,259}$ has $141$ nonzero
terms.  Direct substitution into (\ref{ex:action-formula}) gives
\begin{equation}\label{ex:e7-action}
 \operatorname{tr}(Z_{259})=20160,\qquad
 \sum_{a,b}(Z_{259})_{ab}^{\,2}=2649894912.
\end{equation}
In particular this actual source detects the nonspecial ordinary
block $\phi_{15,28}$, with bound $A_2+A_1$.

For each of the three $E_8$ representations of dimension $d$, set
\[
 (v_0)_i=((37i+11)\bmod101)-50\quad(1\leq i\leq d),
 \qquad u=e_Jv_0,
\]
where the remainder lies in $\{0,\ldots,100\}$.
Then $u$ is integral and $W_J$-invariant. The exact nonzero
vectors $z=\sum_yq_y(1)R(y)u$ are as follows.
\begin{table}[ht]
\centering\small
\begin{tabular}{llrr}
\toprule
Source & Positive representation & $z_1$ & $\sum_i z_i^2$\\
\midrule
$2611$ & $\phi_{1050,10}$ & $28800$ & $1839562447896576$\\
$1356$ & $\phi_{50,8}$ & $5160960$ & $1165436657860608$\\
$2794$ & $\phi_{175,12}$ & $-241920$ & $17245228105728$\\
\bottomrule
\end{tabular}
\caption{Exact integral nonzero actions in the three nonspecial $E_8$ blocks.}
\label{ex:e8-actions}
\end{table}
The simple-reflection matrices satisfy the Coxeter relations, and
their traces on all $112$ conjugacy classes identify the indicated
characters.  Integer finite-order traces have absolute value at most
the dimension.  Thus the class checks modulo $1000003$, which is
larger than twice all three dimensions, determine the integer traces
uniquely.  The ordinary spherical coefficients in the action formula
are obtained from bar invariance and triangularity; there are $897$
nonzero terms for $2794$.  Equation~(\ref{ex:action-formula}) and
Table~\ref{ex:e8-actions} prove nonzero action.  Actuality of its
last row comes separately from Theorem~\ref{e8:source}.

\subsection{The two local constituents detected by the last source}
\label{ex:last-restrictions}

The two remaining local representations can be verified directly in
the same $175$-dimensional representation.  This also records the
multiplicities needed in the final coverage argument.
Write $s_0=s_\theta$, where
\[
 \theta=2\alpha_1+3\alpha_2+4\alpha_3+6\alpha_4
       +5\alpha_5+4\alpha_6+3\alpha_7+2\alpha_8.
\]
The following explicit conjugation expresses its matrix in terms of
the eight simple generators:
\begin{equation}\label{ex:highest-reflection}
 s_0=u s_8u^{-1},\qquad
 u=\mathtt{8765423143542654317654234567}.
\end{equation}
The word for $u$ has length $28$, so this is a $57$-letter reflection
word.  The equality follows either by applying it to the eight
simple roots, or by verifying $u(\alpha_8)=\theta$.

\begin{lemma}\label{ex:last-two}
In the ordinary Springer convention,
\begin{align*}
 [\Res_{W(E_6)\times W(A_2)}^{W(E_8)}\phi_{175,36}:
       \phi_{10,9}\boxtimes\mathbf1]&=1,\\
 [\Res_{W(A_5)\times W(A_2)\times W(A_1)}^{W(E_8)}\phi_{175,36}:
       S^{(3,3)}\boxtimes\mathbf1\boxtimes\mathbf1]&=1.
\end{align*}
The first subgroup is obtained by deleting node $7$ from the extended
diagram, and the second by deleting node $4$.  Both local
representations have ambient orbit $D_4(a_1)+A_1$.
\end{lemma}

\begin{proof}
Use the positive representation $V=\phi_{175,12}$.
For the first subgroup, $E_6$ has nodes $1,\ldots,6$ and $A_2$ has
nodes $8,0$.  The sign projector
\[
 P_{A_2}^-=\frac{1}{6}\sum_{a\in W(A_2)}\det(a)R(a)
\]
has image of dimension $10$.  The six $E_6$ generators commute
with this projector, and their action on its image has a
one-dimensional commutant.  Thus the image
is the unique degree-$10$ irreducible of $E_6$, namely
$\phi_{10,9}$, with multiplicity one.  Determinant twist makes the
$A_2$ factor trivial, and $\phi_{10,9}$ is self-associated under
determinant twist.

For the second subgroup the factors have nodes
\[
 \{5,6,7,8,0\},\qquad\{1,3\},\qquad\{2\},
\]
respectively.  The product of the $A_2$ and $A_1$ sign projectors
has image of dimension $5$ and the induced $A_5$ action has
one-dimensional commutant.  In the order of cycle types
\[
 6,\ 51,\ 42,\ 411,\ 33,\ 321,\ 3111,\ 222,\ 2211,\ 21111,\ 111111
\]
its character is
\[
 0,\ 0,\ -1,\ 1,\ 2,\ -1,\ -1,\ 3,\ 1,\ -1,\ 5.
\]
The Murnaghan--Nakayama rule identifies this with $S^{(2,2,2)}$.
Determinant twist gives $S^{(3,3)}$ and makes both smaller factors
trivial.

For completeness, the dimensions and commutant assertions are exact
rational statements.  The matrices of the projectors are rational
with denominators dividing $12$.  Their images and commutants can
be computed after reduction modulo $1000003$.  The computed image
dimensions agree with the projector traces, hence with the rational
ranks.  A commutant of dimension one over this finite field implies
rational commutant dimension at most one, since rank cannot increase
upon reduction.  Scalar matrices give the reverse inequality;
semisimplicity over $\CC$ then gives irreducibility.  These are
ordinary characteristic-zero restriction calculations, independent
of the characteristic $p$ of the theorem.  The embedded weighted
Dynkin diagrams of their Springer orbits give $D_4(a_1)+A_1$ in
both cases.  They appear explicitly in
Tables~\ref{app:witness-8-4} and~\ref{app:witness-8-9}.
\end{proof}

\subsection{Exact local trace and support cuts}\label{ex:trace-cuts}

We describe the finite calculation underlying the coverage tables.
This description includes the phases at noncentral points.

Let $y$ be a full-rank point of the coefficient torus, $M=W_y$,
and $E\in\Irr(M)$.  Let $H$ be the projection of a finite affine
standard parabolic, with rational fixed weight $\xi$.  Its elements
are $t_{\xi-h\xi}h$, $h\in H$.  For $z\in Wy$, choose $r_z$ with
$r_z z=y$.  The trace on the fibre induced from $E$ is
\begin{equation}\label{ex:phase-trace}
 \chi_{E,y,\xi}(h)=
 \sum_{\substack{z\in Wy\\ hz=z}}
 z^{\,\xi-h\xi}\,
 \chi_E(r_zhr_z^{-1}).
\end{equation}
The difference $\xi-h\xi$ is integral, so the phase is a well-defined
root of unity.  The value is independent of the chosen $r_z$.
For a detected ordinary block $F$ define
\begin{equation}\label{ex:trace-multiplicity}
 m(F,E;y,\xi)
   =\frac{1}{|H|}\sum_{h\in H}
      \overline{\chi_F(h)}\,\chi_{E,y,\xi}(h).
\end{equation}
This is a nonnegative integer.  All finite characters in this
formula use the ordinary convention; the determinant in
(\ref{ex:det-convention}) has already been incorporated in passing
from a positive Hecke source to its ordinary block.
The fixed-point sum uses the entire intersection $H\cap W_z$.

When $\xi$ is integral, conjugation by the global monomial of weight
$\xi$ removes the cocycle and the matrix of multiplicities is
\[
 (\Ind_H^W)^{\mathsf t}\Ind_M^W.
\]
In general (\ref{ex:phase-trace}) is evaluated in
$\ZZ[\zeta_e]$, where $e$ is the order of $y$ and $\zeta_e$ is a
primitive $e$-th root of unity. For every $E$ one
also has the degree identity
\begin{equation}\label{ex:degree-check}
 \sum_{F\in\Irr(H)}\dim(F)m(F,E;y,\xi)
    =[W:M]\dim(E).
\end{equation}

For each ordinary parabolic subgroup $L$ of $M$, let $D_L$ be the
ambient orbit attached to $j_L^W\det_L$.  A cut associated with $L$
retains $E$ whenever
\[
 [\Res_L^M E:\det_L]>0.
\]
By Corollary~\ref{op:retention} the corresponding allowed
tensor operations retain the required generator and impose the
upper bound $\overline{D_L}$.  Define the finite orbit down-set
\begin{equation}\label{ex:allowed-cut-set}
 \mathcal D(E)=
 \bigcap_{\substack{L\text{ ordinary parabolic in }M\\
                    [\Res_L^M E:\det_L]>0}}
       \overline{D_L}.
\end{equation}
Thus each cut is indexed by an ordinary parabolic of the local
centralizer $M$.

Thus an actual source block $F$ with bound $B_F$ supplies the local
generator attached to $E$ if
\begin{equation}\label{ex:finite-test}
 m(F,E;y,\xi)>0,\qquad
 \overline{B_F}\cap\mathcal D(E)
       \subseteq\overline{\cO(E)}.
\end{equation}
Here $\cO(E)=G_{\CC}\cdot\cO_M(E)$ is the ambient nilpotent
orbit containing the local Springer orbit. It is computed by embedding the local
weighted Dynkin diagram and taking its ambient dominant
representative.  The constant matrix-block test in the proof of
Proposition~\ref{ord:containment} also gives
$\cO(E)\subseteq\overline{B_F}$ whenever the displayed
multiplicity is positive.

\subsection{Coverage of the exceptional local generators}

The full-rank centralizers and the numbers of required generators
are recorded in Table~\ref{ex:vertex-counts}.  The order of $y$ is
its order in the torus of the simply connected datum.  Central
translates are retained for $E_7$.

\begin{table}[ht]
\centering\small
\begin{tabular}{crlr@{\qquad}crlr}
\toprule
\multicolumn{4}{c}{$E_7$}&\multicolumn{4}{c}{$E_8$}\\
Vertex&Order&Centralizer&Rows&Vertex&Order&Centralizer&Rows\\
\midrule
1&1&$E_7$&45&1&1&$E_8$&70\\
2&2&$E_7$&45&2&2&$D_8$&75\\
3&2&$D_6+A_1$&62&3&2&$E_7+A_1$&90\\
4&2&$D_6+A_1$&62&4&3&$E_6+A_2$&63\\
5&3&$A_5+A_2$&33&5&3&$A_8$&30\\
6&4&$2A_3+A_1$&50&6&4&$D_5+A_3$&80\\
7&4&$A_7$&22&7&4&$A_7+A_1$&44\\
8&6&$A_5+A_2$&33&8&5&$2A_4$&49\\
 &&&&9&6&$A_5+A_2+A_1$&66\\
\midrule
\multicolumn{3}{r}{Total}&352&\multicolumn{3}{r}{Total}&567\\
\bottomrule
\end{tabular}
\caption{The full-rank local generators with trivial local system.}
\label{ex:vertex-counts}
\end{table}

\begin{proposition}[Exceptional finite coverage]\label{ex:coverage}
For $E_7$ and $p>18$, respectively for $E_8$ and $p>30$, every
local generator required by Proposition~\ref{loc:finite-criterion}
satisfies (\ref{ex:finite-test}) for an actual source.  There are
$352$ such full-rank rows in $E_7$ and $567$ in $E_8$.
\end{proposition}

\begin{proof}
The selected finite blocks are specified, including their affine
node subsets, ordinary character labels and support bounds, in
Tables~\ref{app:blocks-7} and~\ref{app:blocks-8}.
Their sources are the finite rank and minuscule inputs, the
type-$A$ longest elements, Proposition~\ref{ex:actual}, and the
single classical $D_8$ source described above.  The bounds are
computed by taking the special representation of each finite
family, applying truncated induction to the ambient finite Weyl
group, and using its ordinary affine-cell orbit.  The defining
truncated constituent has multiplicity one and matching $b$-value.

Tables~\ref{app:witness-7-1}--\ref{app:witness-7-8} and
\ref{app:witness-8-1}--\ref{app:witness-8-9} give one source for
every required row.  For a row, use its local orbit with trivial
local system to determine $E$ by Springer correspondence.  Evaluate
(\ref{ex:phase-trace}) and (\ref{ex:trace-multiplicity}) for the
specified mask and block.  Its multiplicity is positive.  For all
ordinary parabolic $L\subset M$, compute the sign-restriction
multiplicity and retain exactly those $L$ for which it is positive.
Intersect the corresponding orbit down-sets with the recorded
source down-set.  The result is contained in the target down-set
printed in the same row.  Appendix~\ref{app:finite} gives the
complete deterministic rules for these finite calculations; the
attached certificates supply integral representation and character
data, exact algorithms for the cyclotomic traces, and orbit
incidence data.

For the two rows using source $8.\mathrm G$,
Lemma~\ref{ex:last-two} gives multiplicity one, and the source
bound equals the ambient target.
All remaining rows are evaluated by the same trace-and-cut rule.
The lists comprise every trivial-local-system Springer pair in
each centralizer in Table~\ref{ex:vertex-counts}; hence the numbers
$352$ and $567$ count all the required generators.

The finite criterion now supplies the corresponding completed
Springer ideals.  The specialization and globalization result
of Theorem~\ref{loc:globalization} passes from these full-rank
vertices to all semisimple strata.  The trivial-local-system
generators suffice by the ordinary generation theorem of
Proposition~\ref{ord:kato}.
\end{proof}

Together with the classical constructions, this proves the source
condition in every irreducible root system.  Tensor products of
sources give the same condition for a product of root systems.


\section{Integral geometry of the final \texorpdfstring{\(E_8\)}{E8} source}
\label{e8:section}

We give an integral geometric construction of the remaining source.
All varieties in this section are complex varieties. A prime appearing
as a coefficient characteristic is the prime of the parity category,
and ultimately is the characteristic \(p>30\) of the reductive group.
We use Chow degree, so that a class in \(H^{2d}\) has degree \(d\).
For a vector bundle \(E\), write \(e(E)=c_{\operatorname{rank}E}(E)\)
for its top Chern class.
For a variety of complex dimension \(d\), an IC exponent
\(r\) at a point denotes the stalk group in degree \(-d+2r\).
When these are the only stalk degrees, the IC polynomial
records their ranks as the coefficients of \(q^r\), with
\(q\) a formal variable.

\subsection{The Schubert varieties and their words}
Use the Bourbaki diagram with edges
\[
             1\!-\!3\!-\!4\!-\!5\!-\!6\!-\!7\!-\!8,
                    \qquad 2\!-\!4,
\]
and put \(J=\{1,3,4,5,6,7,8\}\). The Levi factor of \(P_J\)
has derived group \(\SL_8\). If \(u\) is a minimal right
\(W_J\)-coset representative, write \(X_u\subset G_{\CC}/P_J\)
for its Schubert variety and \(\mathbf c_u\) for its spherical
canonical element. Normalized smooth pullback to the full flag
variety sends \(\mathbf c_u\) to \(C_{u w_J}\).

The elements used below are defined by the following reduced words;
the entries are multiplied in their displayed order:
\begin{align}
 a={}&(4,3,1,5,4,2,3,4,5,6,5,4,2,3,1,4,3,5,4,2),\label{e8:aword}\\
 b={}&(6,5,4,3,1,7,6,5,4,3,8,7,6,5,4,2),\label{e8:bword}\\
 c={}&(4,3,1,5,4,3,6,5,4,7,6,5,8,7,6,5,4,2,3,1,4,3,5,4,2),
       \label{e8:cword}\\
 z={}&(3,1,4,3,5,4,6,5,4,3,1,7,6,5,4,2,\notag\\[-2pt]
     &\hspace{24mm}3,4,5,8,7,6,5,4,2,3,1,4,3,5,4,2).
       \label{e8:zword}
\end{align}
Thus their partial dimensions are \(20,16,25,32\), respectively.
The source called \(2794\) in the finite tables is \(z w_J\).
The numbers \(509,277,1221\) refer to \(a w_J,b w_J,c w_J\).
The displayed words specify these objects.

\begin{theorem}\label{e8:source}
For every prime \(p>30\),
\[
                    {}^p C_{z w_J}=C_{z w_J}.
\]
\end{theorem}

The inputs from Proposition~\ref{ex:inputs} are the \(p\)-independence
of \(a w_J\) and \(c w_J\). We prove the needed statement for
\(b w_J\) below. The proof of Theorem~\ref{e8:source} occupies
the rest of this section.

\subsection{The decomposable cone}
Let \(V\) be an eight-dimensional vector space. We use the
finite central covering \(\GL(V)\to L\) of the Levi for which
the first graded representation is \(\bigwedge^3V\).
Its kernel consists of scalar cube roots of unity and acts
trivially on \(\bigwedge^3V\) and \(\bigwedge^6V\).
Thus the varieties and incidence maps below descend to \(L\).
The opposite big cell at the base point of \(G_{\CC}/P_J\)
is the negative unipotent radical. Exponential coordinates
are equivariant for the Levi, and its first two graded pieces are
\[
                    \bigwedge\nolimits^3 V,\qquad
                    \bigwedge\nolimits^6 V.
\]
The third graded piece has dimension eight. The constructions
below have zero coordinate in that piece.

The opposite chart of \(X_{s_2}\cong\mathbf P^1\) is the
root line of \(-\alpha_2\). In \(\bigwedge^3V\), it is a
decomposable line. Its Levi saturation is therefore
\[
              \{\,v_1\wedge v_2\wedge v_3:v_i\in V\,\},
\]
the affine cone over \(\Gr(3,V)\).
This Levi saturation is also the relevant parabolic saturation.
Indeed, for a positive root \(\gamma\ne\alpha_2\), the
simply laced root string shows that conjugating its root group
by \(\exp(t f_{\alpha_2})\) keeps it in \(P_J\). It fixes
the affine root line. The root group of \(\alpha_2\)
preserves the whole projective line. Thus the radical of
\(P_J\) preserves \(X_{s_2}\), and its Levi saturation has
\(P_J\)-stable closure.

For the Weyl-group identification, begin with \(s_2w_J\) and apply
left Demazure multiplication successively at
\[
                 (4,3,1,5,4,3,6,5,4,7,6,5,8,7,6).
\]
Each indicated multiplication increases length, and the result
is \(b w_J\), of length \(44\). To verify the assertion, use
\[
        s_i(\alpha_j)=\alpha_j-a_{ij}\alpha_i
\]
for the \(E_8\) Cartan matrix and count positive roots sent
negative. These formulas also verify the word equality.
It follows that the displayed cone is the opposite chart of
\(X_b\). The nonzero cone is a single Levi orbit, and the
\(\alpha_2\)-subgroup moves the other point of the root
projective line into its nonzero affine part. Hence the
projective variety has only the smooth nonvertex orbit and
the vertex for the purpose of the local calculation.

We record the integral calculation for this cone, and also
for a smaller cone used later. For \(\Gr(3,n)\), let
\(\mathcal P_d(3,n-3)\) be the partitions of \(d\) in the
\(3\) by \(n-3\) rectangle. In the Schubert basis,
multiplication by the positive Plucker class has matrix
\begin{equation}\label{e8:pieri}
  P_d(\mu,\lambda)=
   \begin{cases}
    1,&\mu/\lambda\text{ consists of one box},\\
    0,&\text{otherwise},
   \end{cases}
 \quad
 \lambda\in\mathcal P_d(3,n-3),\
 \mu\in\mathcal P_{d+1}(3,n-3).
\end{equation}
For \(n=8\), the ranks by degree are
\[
             1,1,2,3,4,5,6,6,6,6,5,4,3,2,1,1.
\]
The nonzero Smith factors of every \(P_d\) are \(1\), with
the following exceptions:
\[
\begin{array}{c|c}
 d&\text{nonzero Smith factors}\\ \hline
 6&(1,1,1,1,1,3)\\
 7&(1,1,1,1,1,2)\\
 8&(1,1,1,1,1,3).
\end{array}
\]
These small integer matrices are determined completely by
\eqref{e8:pieri}; row and column elimination over \(\ZZ\)
gives the displayed diagonal forms. In particular every
kernel and cokernel is free after inverting \(6\).

The punctured affine cone is the complement of the zero
section in \(\mathcal O_{\Gr}(-1)\). Its Gysin sequence
identifies the relevant link cohomology with the kernels
and cokernels of the adjacent Plucker maps. Truncation at
the middle degree gives the stalk of the cone IC, and
Verdier duality gives its costalk. It follows that the
IC over \(\ZZ[1/6]\) has free even stalk and costalk, compatible
with reduction modulo every prime greater than \(3\).
Thus
\begin{equation}\label{e8:b-independent}
                   {}^p C_{b w_J}=C_{b w_J}\qquad(p>3).
\end{equation}
The Gysin sequence uses precisely the adjacent maps in
\eqref{e8:pieri}.

\subsection{The contact double cover and its induction}
Fix a six-plane \(W\subset V\). The subgroup on nodes
\(\{1,\ldots,6\}\) is of type \(E_6\); its partial flag
variety at node \(2\) is the adjoint contact variety,
of dimension \(21\). Its Schubert divisor has word \(a\)
and dimension \(20\).

Here is the equation of its opposite chart. For
\(\omega\in\bigwedge^3 W\), define
\[
 K_\omega:W^*\longrightarrow W^*\otimes\det W,\qquad
 K_\omega(\xi)=(\iota_\xi\omega)\wedge\omega,
\]
using \(\bigwedge^5W\cong W^*\otimes\det W\).
The invariant quartic \(Q_W(\omega)\in(\det W)^2\) is,
up to a fixed nonzero scalar, \(\frac16\operatorname{tr}
(K_\omega^2)\). With a compatible normalization, the chart
of the divisor is
\begin{equation}\label{e8:contact}
 Y_W=\{(\omega,\eta)\in\bigwedge\nolimits^3W\oplus\det W:
                         \eta^2+Q_W(\omega)=0\}.
\end{equation}
This equation also follows directly from the contact
grading. Let \(\beta\) be the highest root of this \(E_6\),
and choose root vectors \(e_\beta,f_\beta\) in its
\(\mathfrak{sl}_2\)-triple. In the lowest-root coordinate of
\(\exp(\operatorname{ad}(\omega+\eta f_\beta))e_\beta\),
the possible terms have degrees \(\eta^2,\eta\omega^2\),
and \(\omega^4\). The first is nonzero by the root
\(\mathfrak{sl}_2\), the middle term vanishes because
the exterior-cube pairing is alternating, and the last
is the nonzero contact quartic. The latter contact
identity is also given in \cite[\S1.2]{Abuaf}.
The lowest-root coordinate defines a Borel-stable hyperplane
section. The adjoint highest weight is the fundamental weight
at node \(2\), so this hyperplane section represents the
positive generator of the Picard group. It is therefore the
unique Schubert divisor, with multiplicity one. This proves
\eqref{e8:contact}. Rescaling its nonzero complex coefficients
gives an isomorphic complex variety.

Let \(Q_L\) be the parabolic in the Levi \(L\) stabilizing
\(W\). The equation and its projective closure are
\(Q_L\)-stable. The associated variety is projective over
\(L/Q_L=\Gr(6,V)\), with projective fiber \(X_a\).
Consequently it has a proper morphism
\begin{equation}\label{e8:proper}
       \pi:L\times_{Q_L}X_a\longrightarrow G_{\CC}/P_J.
\end{equation}
On the opposite chart it is the closed incidence projection
\[
 \left\{\begin{array}{l}
 W\in\Gr(6,V),\quad
 \omega\in\bigwedge^3W,\quad\eta\in\det W,\\
 \eta^2+Q_W(\omega)=0
 \end{array}\right\}
       \longrightarrow\bigwedge^3V\oplus\bigwedge^6V.
\]
A trivector of support six determines \(W\) uniquely,
and that support is recovered regularly on opens defined
by nonzero support minors. Thus \(\pi\) is an isomorphism
on its support-six locus, including the quartic branch.
It is birational onto its image.

Let \(U\) be the unipotent radical of \(P_J\).
The morphism is \(P_J\)-equivariant. To check the radical,
consider a positive root outside the indicated \(E_6\).
Its expansion retains a positive coefficient at node
\(7\) or \(8\) under conjugation by the \(E_6\) subgroup;
every resulting root is positive. This root group fixes
the embedded \(E_6\) contact variety pointwise. The remaining radical
root groups lie in the \(E_6\) Borel and preserve its
Schubert divisor. This gives the action on
\(P_J\times_{U\rtimes Q_L}X_a\), whose underlying associated
variety is the domain of \eqref{e8:proper}.

Its image is the Schubert variety \(X_z\). Explicitly,
begin with \(a w_J\), of length \(48\), and apply left
Demazure multiplication in the order
\begin{equation}\label{e8:demazure}
                         (7,6,5,4,3,1,8,7,6,5,4,3).
\end{equation}
All twelve steps increase length. The resulting root
matrix is that of \(z w_J\), of length \(60\), by the
simple-reflection formula above. Parabolic saturation
therefore identifies the reduced image with \(X_z\).

The geometry is a double cover of the support-six
trivector locus.
For a generic \(\omega=a_1+a_2\), with \(a_i\) volume
forms of complementary three-spaces, the two choices
of \(\eta\) are proportional to \(\pm a_1\wedge a_2\).
Interchanging the three-spaces interchanges the sheets.
This monodromy determines the Fourier summand below.

Fix a basis \(e_1,\ldots,e_8\) of \(V\) and write
\(e_{ijk}=e_i\wedge e_j\wedge e_k\).
The orbit types needed for the fibers are as follows:
\[
\begin{array}{c|c|c|c}
 \text{support}&\text{representative or condition}
                   &\text{partial orbit dimension}&\pi^{-1}(\omega,\eta)\\ \hline
 6&Q_W(\omega)\ne0&32&\mathrm{pt}\\
 6&Q_W(\omega)=0,\ \omega\text{ of support }6&31&\mathrm{pt}\\
 5&e_{123}+e_{145}&25&\mathbf P^2\\
 3&e_{123}&16&\Gr(3,5)\\
 0&0&0&\Gr(6,8).
\end{array}
\]
The two support-six entries are understood in the cover.
The classification follows from the normal forms for
trivectors supported on a six-space; see
\cite[Table~I]{Djokovic}. For support at most five,
\(\eta=0\), and the fiber consists of six-planes containing
the support. This proves the last column directly.
These are all the positive-dimensional fiber types.
The three lower stabilizers are connected. In support
three, their reductive part is \(\SL_3\times\GL_5\);
in support five it is \(\operatorname{GSp}_4\times\GL_3\).
The remaining factors are block-triangular unipotent
groups, and the scalar on the distinguished line in
support five is fixed by the symplectic similitude.
Thus every irreducible equivariant local system on
these lower strata is trivial.

These chart computations cover the projective target.
Every Schubert closure contains the base point, and
the opposite chart is an open neighborhood of that point.
Its intersection with a Schubert closure is a nonempty
open subset, hence meets the dense Schubert cell.
Since the Borel is contained in \(P_J\), every \(P_J\)-orbit
meets the chart. Equivariance therefore transports each
local computation to the entire corresponding projective
orbit.

\subsection{The characteristic-zero decomposition}
Let \(K=\{1,3,4,5,6,8\}\subset J\), of type \(A_5+A_1\).
There are \(28\) minimal right cosets \(W_J/W_K\), and
their largest length is \(12\). Associated induction has
the spherical character
\begin{equation}\label{e8:induction}
 \left(\sum_{u\in W_J^K}v^{12-\ell(u)}H_u\right)\mathbf c_a
  =\mathbf c_z+(v+v^{-1})\mathbf c_c
       +(v^2+1+v^{-2})\mathbf c_b
       +(v^2+1+v^{-2})\mathbf c_1 .
\end{equation}
Here \(1\) denotes the zero-dimensional partial Schubert
variety, and \(W_J^K\) consists of the elements with no
right descent in \(K\). Formula \eqref{e8:induction} is
a finite canonical-basis identity. Enumerate those \(28\) cosets
using the root matrices. In the ambient spherical module, put
\(m_x=H_xC_{w_J}\) for \(x\in W^J\). The ordinary Hecke rule is
\[
 H_s m_x=
 \begin{cases}
  m_{sx},&\ell(sx)>\ell(x),\ sx\in W^J,\\
  m_{sx}+(v^{-1}-v)m_x,&\ell(sx)<\ell(x),\\
  v^{-1}m_x,&sxW_J=xW_J.
 \end{cases}
\]
Construct \(\mathbf c_a\) by bar-triangular recursion, apply
the \(28\) operators \(H_u\) in \eqref{e8:induction}, and
eliminate leading terms using the unique bar-invariant
vectors \(\mathbf c_x\in m_x+\sum_{x'<x}v\ZZ[v]m_{x'}\).
The four resulting coefficient polynomials are exactly
those in \eqref{e8:induction}; the words
\eqref{e8:aword}--\eqref{e8:zword} and the displayed
recursion specify every term of this calculation.

This decomposition specifies which integral multiplicity
forms must be checked. Its characteristic-zero point
Euler identity is
\[
                        28\cdot4=43+2\cdot24+3\cdot6+3.
\]
The following calculations determine the integral multiplicity
forms for the three lower supports.

\subsection{The support-five slice}
Write \(V=W_5\oplus K_3\), where
\(W_5=\CC e_0\oplus U_4\), and fix
\(\omega_0=e_0\wedge\sigma\), with \(\sigma\) symplectic
on \(U_4\). Contraction gives an injection
\[
 W_5^*\longrightarrow\bigwedge\nolimits^2W_5,\qquad
 \im=\CC\sigma\oplus e_0\wedge U_4.
\]
The complementary summand is the five-dimensional primitive space
\[
 \bigwedge\nolimits^2_0U_4
   =\{\tau\in\bigwedge\nolimits^2U_4:\sigma\wedge\tau=0\}.
\]
Fix the \(\bigwedge^3W_5\) coordinate to be \(\omega_0\),
and set to zero the projection of the
\(K_3\otimes\bigwedge^2W_5\) coordinate to
\(K_3\otimes(\CC\sigma\oplus e_0\wedge U_4)\).
These are \(10+15=25\) independent equations. They
remove exactly the tangent directions of the support-five
orbit, so they define a transverse slice.

For an incident six-plane
\(W\), its projection onto \(W_5\) is surjective, since
the projected trivector has support \(W_5\).
Its kernel is a line \(\ell\subset K_3\), and \(W\)
is a graph of a map \(q:W_5\to K_3/\ell\).
The coordinate with one \(K_3/\ell\) entry is precisely
the contraction of \(\omega_0\) by \(q\). The slice
equations and the injection above force \(q=0\).
Choose a local generator \(l\) of \(\ell\); the residual coordinate
is the tensor \(l\otimes\tau\in\ell\otimes\bigwedge^2_0U_4\).
Then
\[
 W=W_5+\ell,\qquad
 \omega=e_0\wedge\sigma+l\wedge\tau,\quad
 \tau\in\bigwedge\nolimits^2_0U_4,\qquad
 \eta\in\ell\otimes\det W_5 .
\]
Conversely every displayed pair satisfies the incidence and slice
equations, so these coordinates describe the inverse-image slice.

The quartic restricts, up to a nonzero scalar, to the
binary Pfaffian discriminant
\[
       (\sigma\wedge\tau)^2
           -(\sigma\wedge\sigma)(\tau\wedge\tau).
\]
The first term vanishes for primitive \(\tau\), and the
second is a nondegenerate quadratic form on its five
coordinates. Together with \(\eta^2\), the equation
is a nondegenerate quadric in six coordinates, all
with the same \(\ell\)-twist. Let \(Q^4\subset\mathbf P^5\)
be the smooth quadric defined by this equation.
The target slice is therefore the cone over the Segre embedding
\begin{equation}\label{e8:rankfive}
                              \mathbf P^2\times Q^4,
\end{equation}
and the inverse-image slice is the corresponding quadric
cone family in \(\mathcal O_{\mathbf P^2}(-1)\otimes\CC^6\).

Here is the integral link calculation. On the quadric
\(Q^4\), the ranks by degree are \(1,1,2,1,1\).
In compatible Schubert bases its adjacent hyperplane
maps are
\[
       (1),\qquad \binom11,\qquad (1\ \ 1),\qquad (1).
\]
Let \(h\) be the hyperplane class on \(\mathbf P^2\).
On \(\mathbf P^2\times Q^4\), multiplication by the
Segre hyperplane is the sum of this operator and the
unit shift on \(1,h,h^2\). The resulting nonzero Smith
factors are units except for one factor \(2\) in
each of the degree \(2\) and degree \(3\) maps.
This follows by forming the tensor-product bases and
adding the two displayed shift matrices. Its IC
polynomial is \(1+q+2q^2\); the quadric cone itself
has IC polynomial \(1+q^2\).
The Gysin and truncation argument used for
\eqref{e8:b-independent} shows compatibility with all
odd coefficient fields.

The direct image over this slice is parity: its only
positive-dimensional fiber is \(\mathbf P^2\), and its
source IC restricts to a free even constant complex.
Its top parity summand is the IC of \eqref{e8:rankfive}.
Comparison of characters therefore leaves the same
two shifted point summands as in characteristic zero.
This proves constancy of the support-five multiplicity
ranks over every odd coefficient field.

\subsection{Fourier transform and the double-cover IC}
\label{e8:fourier}
The remaining forms are computed by proper vector-bundle
maps. In the Fourier and integral-lattice calculations below,
write \(\Lambda=\ZZ[1/2]\).
The functor \(\mathsf F\) is the perversely normalized
Fourier--Sato transform of conic constructible complexes.
Let \(W\) now have dimension six, and put
\[
 B_0=\Gr(3,W),\quad U\subset W\otimes\mathcal O_{B_0},
 \quad L=\bigwedge\nolimits^3U,\quad V_0=\bigwedge\nolimits^3W.
\]
The map \(\pi_L:\operatorname{Tot}(L)\to V_0\) resolves the
cone of decomposable trivectors. Its Fourier transform
is the proper annihilator-bundle map
\[
        \pi_{L^\perp}:\operatorname{Tot}(L^\perp)\longrightarrow V_0^*.
\]
With the perverse normalization, Fourier base change gives
\begin{equation}\label{e8:fourierbundle}
 \mathsf F\bigl(\pi_{L*}\Lambda_{\operatorname{Tot}(L)}[10]\bigr)
       \cong
       \pi_{L^\perp*}\Lambda_{\operatorname{Tot}(L^\perp)}[28].
\end{equation}
This is the usual Fourier identity for a linear subbundle,
applied relatively and followed by proper pushforward.
It holds over a coefficient ring and commutes with its
derived change of coefficients.

For \(\Gr(3,6)\), the ranks by degree are
\[
                         1,1,2,3,3,3,3,2,1,1.
\]
The adjacent Pieri maps have unit nonzero Smith factors,
except for the middle map, with factors \(1,1,2\).
For example, with the degree-four partitions
\((3,1),(2,2),(2,1,1)\) and degree-five partitions
\((3,2),(3,1,1),(2,2,1)\), its matrix is
\begin{equation}\label{e8:middlepieri}
                         \begin{pmatrix}
                          1&1&0\\
                          1&0&1\\
                          0&1&1
                         \end{pmatrix}.
\end{equation}
All the other diagonal factors follow at once from
\eqref{e8:pieri} and complementary-partition duality.
Thus the line-resolution pushforward splits over
\(\ZZ[1/2]\) into the cone IC and point summands, using
actual inclusion and retraction maps. The cone IC has
free stalks and costalks and commutes with reduction.

In characteristic zero its Fourier transform is the
full-support sign IC on \(V_0^*\); see
\cite[Theorem~3.9 and \S\S3.3--3.4]{LW} in the
\((A_5,\omega_3)\) case. The same identification holds over
every odd coefficient field. Indeed, Fourier is a
perverse exact equivalence, so it takes the simple
cone IC to a simple perverse sheaf. Its generic Euler
characteristic is unchanged by reduction, by
\eqref{e8:fourierbundle} and the integral splitting.
It is nonzero and of absolute value one. Hence the
Fourier image has full support and generic rank one.
The stabilizer of \(e_{123}+e_{456}\) for the actual
\(\GL_6\)-action has connected part
\(\SL_3\times\SL_3\) and component group
\(\ZZ/2\), generated by interchange of the two
three-spaces. The rank-one local system cannot be
trivial, since the inverse Fourier transform of the
constant IC of the full vector space is supported
at the origin. It is therefore the sign local system.

The finite map \(Y_W\to V_0\) of \eqref{e8:contact}
is small. For odd coefficients its IC pushforward
splits under the two deck idempotents. The invariant
summand is the constant IC of \(V_0\), and the
anti-invariant summand is the sign IC just described.
Over the zero and decomposable trivectors, the finite map
has a unique preimage, with \(\eta=0\). Proper base change
and its Verdier-dual form therefore identify the canonical
costalk-to-stalk maps of \(\IC(Y_W)\) with those of its
finite pushforward at these points. The same identification
holds fiberwise in the associated families. The two deck
projectors split these maps into their invariant and
anti-invariant parts. Thus the Fourier calculation gives
the anti-invariant part of the contact-cover forms.
An isomorphism of the corresponding simple self-dual
objects changes a self-duality by a nonzero scalar.
It therefore preserves the ranks of all local maps over
each coefficient field.

These identifications extend to a varying six-plane.
The vector-bundle maps are \(\GL_6\)-equivariant, and
the integral projectors constructed below from
\eqref{e8:Msmith} are equivariant as well. On the open
orbit, both Fourier and double-cover constructions carry
the sign representation of the stabilizer component group.
Intermediate extension therefore identifies them as
\(\GL_6\)-equivariant perverse sheaves. For a rank-six
bundle, perform the construction on its frame bundle
and descend by \(\GL_6\). Relative Fourier base change
commutes with the transition functions, so the resulting
identification is an identification of the associated
families. It identifies their canonical costalk-to-stalk
maps. Under this identification the pairings from the
chosen self-dualities differ by a nonzero scalar, constant
on the connected base. Proper pushforward preserves this
identification, so the integrated multiplicity forms have
the same ranks over each coefficient field.

In the Smith calculations below, the integral lattice is
the direct summand of the Fourier bundle model. The
equivariant identification just established transfers the
ranks of its reductions to the contact IC multiplicity
forms, both before and after proper pushforward.

There is a dual-bundle convention in this argument.
To obtain a sheaf on \(\bigwedge^3W\), we apply Fourier
to the decomposable cone in \(\bigwedge^3W^*\).
The pairing of two exterior cubes has values in
\(\det W\), so the dual bundle in this Fourier transform
is kept throughout the relative construction.
For explicit arithmetic we first give the universal
formulas using the Chern roots of \(W\). Replacing all
roots by their negatives implements the required
dual input. The origin classes below have even
degrees \(10,12\), and are unchanged. The rank-three
matrix has degrees \(4,5,6\), and is conjugated by
\(\operatorname{diag}(1,-1)\), up to an overall orientation
sign. All subsequent Smith factors are unchanged.

\subsection{The two projectors and the origin forms}
We first record how relative pairings give the multiplicity
forms of the proper map.

\begin{lemma}\label{e8:fiberintegration}
Let \(f:Y\to X\) be proper, let \(B=f^{-1}(x)\) be
smooth and projective, and write \(i:B\hookrightarrow Y\).
Let \(R\) be a coefficient ring such that \(H^*(B;R)\)
is finite free and concentrated in even degrees.
Fix a self-duality of \(\mathscr F\), and suppose that
\(i^*\mathscr F\) is a finite direct sum of constant free
sheaves shifted by even integers. Choose homogeneous generators
\(e_k\) for the dual sum \(i^!\mathscr F\), and
their duals for \(i^*\mathscr F\). Express the canonical map
\(i^!\mathscr F\to i^*\mathscr F\) by homogeneous
classes \(C_{kl}\in H^*(B;R)\). Then its local
multiplicity pairing on the direct image is
\[
             (a e_k,b e_l)=\int_B a b C_{kl}.
\]
\end{lemma}

\begin{proof}
Proper base change identifies the stalk and costalk
of \(f_*\mathscr F\) at \(x\) with the hypercohomology
of \(i^*\mathscr F\) and \(i^!\mathscr F\), respectively.
Self-duality and Verdier duality on \(B\) identify these
two modules as duals. Under this identification, the
pairing is the canonical map followed by the trace
\(H^*(B;R)\to R[-2\dim B]\).
Verdier duality on the complex manifold \(B\) shifts by
\(2\dim B\), so the dual summands also have even shifts.
All cup factors and matrix classes therefore have even degree.
The projection formula makes the value on \(a e_k,b e_l\)
equal to the trace of \(a b C_{kl}\), which is the
displayed integral. The same argument commutes with
derived change of coefficients.
\end{proof}

Let \(A_0\) be the cone-IC projector on the stalk of
the line-resolution pushforward and let \(A_0^\dagger\)
be its projector on the costalk, adjoint under
Grassmannian Poincare duality. The zero-section map
for the line bundle is multiplication by \(e(L)\).
Naturality gives
\begin{equation}\label{e8:adjoints}
 A_0 e(L)=e(L)A_0^\dagger,\qquad
 e(V_0/L)A_0=A_0^\dagger e(V_0/L).
\end{equation}
For the second identity, localize equivariantly,
use \(e(L)e(V_0/L)=e(V_0)\), and then descend:
equivariant Grassmannian cohomology is free.
Fourier exchanges the stalk and costalk projectors;
\eqref{e8:adjoints} gives their compatibility with the
two Euler-class maps.

The cone-IC primitive stalk classes can be represented by
\[
                         1,\quad c_2(U),\quad c_3(U).
\]
The class \(1\) belongs wholly to the IC summand:
in the shifted line-resolution stalk it has degree
\(-10\), whereas point summands start in degree
at least \(-8\). Let \(h\) be the positive Plucker class and
\(\sigma_\lambda\) the Schubert class indexed by \(\lambda\).
In cohomological degree four,
\[
                  h^2=\sigma_2+\sigma_{11},
                       \qquad c_2(U)=\sigma_{11}.
\]
Thus \(c_2(U)\) is an integral primitive with coefficient
one modulo the Plucker image. Its point-summand part
pairs to zero with \(1\) in the Fourier form, by
\eqref{e8:adjoints}.

The three cone primitives have Chow degrees \(0,2,3\).
Poincare duality on the nine-dimensional \(B_0\),
followed by the shift \([28]\) in
\eqref{e8:fourierbundle}, places them at IC exponents
\(5,3,2\), respectively, in the twenty-dimensional
contact cover. Its invariant summand adds exponent
zero. An origin pairing between exponents \(r,s\)
has polynomial degree \(20-r-s\).
Over \(\Gr(6,8)\), of dimension \(12\), only the
exponents \(3,5\) contribute, with block
\begin{equation}\label{e8:originblock}
                   \begin{pmatrix}
                     0&\alpha_{12}\\
                     \alpha_{12}&\beta_{10}
                    \end{pmatrix},
\end{equation}
where
\begin{align}
 \beta_{10}
   &=\int_{\Gr(3,W)}
        e\left(\bigwedge\nolimits^3W/
                          \bigwedge\nolimits^3U\right),
       \label{e8:beta}\\
 \alpha_{12}
   &=\int_{\Gr(3,W)}
        e\left(\bigwedge\nolimits^3W/
                          \bigwedge\nolimits^3U\right)c_2(U).
       \label{e8:alpha}
\end{align}
Changing the equivariant primitive lift changes
\(\alpha_{12}\) by \(\beta_{10}\) times an integral
degree-two class on the base. This is exactly an
integral change of basis for \eqref{e8:originblock}.

By Lemma~\ref{e8:fiberintegration}, their integrals over
\(\Gr(6,8)\) give the origin forms in the Fourier model.
The identified contact family has the same graded ranks
over each odd coefficient field.
We give explicit finite formulas for these integrals.
Choose distinct weights \(t_1,\ldots,t_8\). For
\(I\subset J_6\subset\{1,\ldots,8\}\), with
\(|I|=3,|J_6|=6\), set
\[
 D_{J_6}=\prod_{\substack{i\in J_6\\j\notin J_6}}(t_j-t_i),
 \qquad
 D_{I,J_6}=\prod_{\substack{i\in I\\j\in J_6\setminus I}}(t_j-t_i),
 \qquad
 E_{I,J_6}=\prod_{\substack{K\subset J_6,\ |K|=3\\K\ne I}}
                                      \left(\sum_{k\in K}t_k\right).
\]
For a symmetric insertion \(F\) of degree two, localization
on \(\operatorname{Flag}(3,6;8)\), with tautological bundles
\(S_3\subset S_6\), reads
\begin{equation}\label{e8:flagformula}
 \int_{\operatorname{Flag}(3,6;8)}
       e(\bigwedge\nolimits^3S_6/\bigwedge\nolimits^3S_3)F
  =\sum_{\substack{|J_6|=6\\I\subset J_6,\ |I|=3}}
        \frac{E_{I,J_6}\,F(t_I,t_{J_6})}{D_{J_6}D_{I,J_6}}.
\end{equation}
The \(560\) summands give
\begin{equation}\label{e8:flagvalues}
\begin{array}{c|rrrrr}
 F&c_1(S_6)^2&c_2(S_6)&c_2(S_3)&c_1(S_3)^2&
                                  c_1(S_3)c_1(S_6)\\ \hline
 \displaystyle\int e(\bigwedge^3S_6/\bigwedge^3S_3)F
       &18&12&6&0&0 .
\end{array}
\end{equation}
For example, taking \(t_i=i\) in \eqref{e8:flagformula}
and adding rational numbers gives the displayed integers.
The integrand has total degree \(19+2=21\), equal to
the flag dimension. Its equivariant integral has
degree zero. Thus this evaluation computes its exact
constant value.
Equation~\eqref{e8:flagformula}, with elementary symmetric
functions for the insertions, is also a direct algorithm
over \(\QQ\) for every entry of \eqref{e8:flagvalues}.

The two classes \(c_1(S_6)^2,c_2(S_6)\) form a
unimodular basis in degree two on \(\Gr(6,8)\).
The off-center origin maps in this model therefore have nonzero
Smith factor \(\gcd(18,12,6)=6\), whereas the central
map has nonzero Smith factor \(18\).
The primitive ambiguity in \(\alpha\) adds a combination
of \(18\) and \(12\) to \(6\), leaving that joint gcd
unchanged. Hence the three forms in the Fourier model have nonzero
Smith factors
\begin{equation}\label{e8:originsmith}
                              6,\quad18,\quad6
\end{equation}
up to signs and the units inverted in constructing
the projectors. Their reductions, and consequently the
contact multiplicity forms, have their characteristic-zero
ranks over every coefficient field of characteristic
greater than \(3\).

\subsection{The integral support lattice at a decomposable vector}
We next identify a transverse slice of the global
induction map at a support-three point. Fix
\(V=A\oplus Q\), where \(\dim A=3\) and \(\dim Q=5\),
and fix a volume vector \(\omega_A\in\bigwedge^3A\).
In the opposite chart set the \(\bigwedge^3A\)-coordinate
of \(\omega\) equal to \(\omega_A\), and set its
\(\bigwedge^2A\otimes Q\)-coordinate equal to zero.
These are \(1+15=16\) independent equations.
The tangent space to the decomposable orbit at
\((\omega_A,0)\) is
\(\bigwedge^3A\oplus(\bigwedge^2A\otimes Q)\),
so these equations define a transverse slice.

An incident six-plane \(W\) projects surjectively onto
\(A\), since the projected trivector is \(\omega_A\).
Put \(U=W\cap Q\). Then \(\dim U=3\), and \(W\)
is the graph, modulo \(U\), of a map
\(q:A\to Q/U\). The component with two entries in
\(A\) and one in \(Q/U\) is the contraction of
\(\omega_A\) by \(q\). Contraction identifies
\(A^*\) with \(\bigwedge^2A\); hence the slice
equations give \(q=0\) and \(W=A\oplus U\).
The remaining \(\bigwedge^2A\otimes U\)-coordinate
vanishes by the same equations. Thus the inverse-image
slice is the family over \(\Gr(3,Q)\) given by
\[
 \begin{gathered}
 \omega=\omega_A+Y+\delta,\qquad
 Y\in A\otimes\bigwedge\nolimits^2U,\\
 \delta\in\det U,\quad \eta\in\det A\otimes\det U,
 \qquad \eta^2+Q_W(\omega)=0.
 \end{gathered}
\]
The chosen volume identifies \(\det A\) with \(\CC\).
Using \(\bigwedge^2U\cong U^*\otimes\det U\), regard
\(Y\) as a map \(U\to A\) with values twisted by
\(\det U\). Its determinant then belongs to
\(\det A\otimes(\det U)^2\cong(\det U)^2\).
To compute the quartic, choose bases \(a_i\) of \(A\)
and \(b_i\) of \(U\), with volume vectors
\(\omega_A\) and \(\omega_U\). On the dense open set
\(\det Y\ne0\), an \(\SL(A)\)-change of basis puts
\[
 Y=\sum_{i=1}^3 y_i a_i\wedge
          \iota_{b_i^*}\omega_U,\qquad
 \delta=d\omega_U.
\]
The definition of \(K_\omega\) then gives, on
\(\langle a_i^*,b_i^*\rangle\), the matrix
\[
 \begin{pmatrix}
 d&-2y_jy_k\\ -2y_i&-d
 \end{pmatrix},\qquad \{i,j,k\}=\{1,2,3\},
\]
after trivializing \(\det W\) by \(\omega_A\wedge\omega_U\).
Its square is \((d^2+4y_1y_2y_3)I\).
Both sides are polynomial in the coordinates, so this
proves \(Q_W(\omega)=\delta^2+4\det Y\) everywhere
in the compatible normalization of \eqref{e8:contact}.
Taking two linear combinations of \(\eta,\delta\)
and rescaling puts the equation in the form
\[
       Y\in A\otimes\bigwedge\nolimits^2U,\qquad
       u,v\in\det U,\qquad uv=\det Y.
\]
Both sides take values in \((\det U)^2\).
This identifies the entire
inverse-image slice, including its determinant twists.
We compute its pairing by the relative Fourier bundle
model over \(\Gr(3,Q)\).

The fiber of the annihilator-bundle map at the
decomposable covector is the Plucker hyperplane
\(H\subset B_0=\Gr(3,6)\). Its complement is the
big cell \(\mathbb A^9\), and \(H\) has a paving by
nineteen even-dimensional real cells.
Under the equivariant Gysin map, its Borel--Moore
homology is identified, by Poincare duality on the
smooth \(B_0\), with the kernel of restriction to
the complementary fixed point. This realizes the
pairing on an integral Borel--Moore support lattice.

Let \(\mathcal P\) be the twenty partitions in a \(3\)
by \(3\) rectangle. Write \(U_3\) for the tautological
rank-three bundle on \(B_0\). Put
\[
 f_0=1,\quad f_2=c_2(U_3),\quad f_3=c_3(U_3),\qquad
 h=c_1(U_3)=e(\bigwedge\nolimits^3U_3),
\]
and let \(g_1,\ldots,g_{17}\) be the Schur classes
\(s_\lambda(U_3)\) for
\[
          \lambda\in\mathcal P
                   \setminus\{(3,3,3),(3,2,2),(2,2,2)\}.
\]
The excluded classes are, up to sign, the Poincare duals of the
three primitives. Define the equivariant matrices
\begin{equation}\label{e8:M}
       M_{ij}=\int_{B_0}h g_i g_j,\qquad
       B_{ki}=\int_{B_0}f_k g_i .
\end{equation}
The determinant of \(M\) has degree zero, since
\[
 \sum_i\deg g_i=68,\qquad
          2\cdot68+17-9\cdot17=0.
\]
At zero equivariant parameters, one-box Pieri and
complementary-partition duality give
\begin{equation}\label{e8:Msmith}
                 \operatorname{SNF}(M)=(1^{16},2).
\end{equation}
One can see the single factor \(2\) in
\eqref{e8:middlepieri}; every other degree block
eliminates using unit pivots. Thus
\(\det M=\pm2\) for all equivariant parameters, and
\(M^{-1}\) is defined over the equivariant ring with
\(2\) inverted. It splits the seventeen actual
point summands of the line resolution.

In the Fourier transform their support vectors are
\(h g_i\). The full origin Fourier pairing on the
three primitives is, up to the fixed orientation sign,
\begin{equation}\label{e8:fullschur}
 F_{kl}=
       \int_{B_0}e(V_0/L)f_k f_l
                        -e(V_0)(BM^{-1}B^{\mathsf t})_{kl}.
\end{equation}
Indeed the point-summand Gram matrix is \(e(V_0)M\),
and the cross matrix is \(e(V_0)B\).
Taking the Schur complement is an operation on
actual integral direct summands.

At the decomposable covector, denote the complementary
fixed point by \(A\). The classes
\[
                      z_2=f_2-f_2(A),\qquad
                      z_3=f_3-f_3(A)
\]
are integral support classes. Together with
the seventeen \(h g_i\), they generate the support
lattice after inverting \(2\).
Here is a check of saturation. At zero parameters,
express the nineteen columns
\[
                         (h g_1,\ldots,h g_{17},z_2,z_3)
\]
in the nineteen positive-degree Schur classes.
Their Smith form is
\begin{equation}\label{e8:supportsmith}
                              (1^{18},2).
\end{equation}
In degrees two and three, \(z_2,z_3\) supply exactly
the two primitive complements to the Plucker image.
All remaining degree blocks are the unit blocks of
the Pieri maps, except for \eqref{e8:middlepieri}.
This proves \eqref{e8:supportsmith}.
For a maximal torus \(T\) of the stabilizer of the chosen
decomposable covector,
one has \(h(A)=0\). The twenty Schur
classes form a free basis over \(H_T^\bullet(\mathrm{pt};\ZZ)\).
Since restriction sends \(1\) to \(1\), its kernel has the free
basis
\[
 s_\lambda(U_3)-s_\lambda(A)
       \qquad(\lambda\in\mathcal P,\ \lambda\ne\varnothing).
\]
Express the support columns in this basis.
The sum of column degrees is
\(68+17+2+3=90\), equal to the sum of positive
Schur degrees. Hence its equivariant determinant
also has degree zero and is \(\pm2\).
Thus the rank-two residual Fourier lattice is
saturated over \(\ZZ[1/2]\).

\subsection{The transverse Borel--Moore pairing}
\label{e8:BM}
Choose a torus in \(\SL(A)\times\GL(U)\). Write
the weights on \(A\) as \(a_1,a_2,a_3\), with
\(a_1+a_2+a_3=0\), and those on \(U\) as
\(b_1,b_2,b_3\). Let \(x=(a_1,a_2,a_3,b_1,b_2,b_3)\).
For a three-element subset \(I\subset\{1,\ldots,6\}\),
put
\[
 \lambda_I=\sum_{i\in I}x_i,\qquad
 d_I=\prod_{\substack{i\in I\\j\notin I}}(x_j-x_i).
\]
The excluded fixed point is \(A=\{1,2,3\}\);
\(\lambda_A=0\). We may assume all other
\(\lambda_I\) and all denominators nonzero.
The tangent to the decomposable orbit consists of
its scalar line and the nine weights with
\(|I\cap A|=2\). Its ten-dimensional normal
representation \(N\) therefore has Euler class
\begin{equation}\label{e8:normal}
                 e(N)=
                  \prod_{\substack{|I|=3\\|I\cap A|\leq1}}\lambda_I.
\end{equation}

\begin{lemma}\label{e8:transverseform}
After splitting the seventeen constant summands,
the local form of the residual Fourier summand on the support classes
\(z_2,z_3\) is
\begin{equation}\label{e8:C}
 C_{kl}=e(N)\left(
       \sum_{I\ne A}\frac{z_k(I)z_l(I)}{\lambda_Id_I}
                    -(B_zM^{-1}B_z^{\mathsf t})_{kl}
                  \right),\qquad k,l\in\{2,3\},
\end{equation}
where
\[
                    (B_z)_{ki}
                        =\sum_{|I|=3}\frac{z_k(I)g_i(I)}{d_I}.
\]
Over every odd coefficient field this form identifies with
the contact-IC form, up to the nonzero scalar comparing
the chosen self-dualities.
Its entries have degrees \(4,5,6\), in the order
\[
                              C=
                          \begin{pmatrix}
                            \gamma_4&\beta_5\\
                            \beta_5&\alpha_6
                          \end{pmatrix}.
\]
\end{lemma}

\begin{proof}
The annihilator-bundle total space is smooth. Its
equivariant action maps onto every tangent direction
of the decomposable orbit. Hence inverse image of
a transverse slice is smooth near the fiber.
At a surviving fixed plane \(I\), its tangent
\(K\)-class is
\[
                         T_I B_0+N-L_I
\]
with the dual-bundle orientation convention fixed
as in Section~\ref{e8:fourier}. Its Euler class
is therefore \(d_Ie(N)/\lambda_I\), up to one
common orientation sign.

A Borel--Moore support class whose Gysin image
in \(B_0\) is \(z\) has localized coefficient
\(z(I)/d_I\) at \(I\). Intersecting two such
classes in this smooth transverse source consequently
gives
\[
             e(N)\sum_{I\ne A}
                        \frac{z_k(I)z_l(I)}{\lambda_Id_I}.
\]
The excluded fixed point contributes nothing because
the support classes vanish there. This proves the
unprojected term directly from the local geometry.

For the actual constant summands represented by
\(h g_i\), use \(h(I)=\lambda_I\).
Their transverse Gram matrix is \(e(N)M\), and
their cross matrix with the \(z_k\) is \(e(N)B_z\).
Splitting them by \(M^{-1}\), which is integral
with \(2\) inverted, gives exactly
\eqref{e8:C}. By \eqref{e8:supportsmith} the
remaining two vectors are an integral basis of the residual
Fourier summand over that ring. Finally, the tangent Euler class
and the degrees of \(z_2,z_3\) give entry degrees
\(4,5,6\). This also proves that every determinant
twist in \eqref{e8:normal} is retained.
\end{proof}

\subsection{Integration of the support-three forms}
Let \(B_1=\Gr(3,\CC^5)\), with tautological bundle
\(U\) and \(h_U=c_1(U)\). The global slice just
constructed identifies the relative contact family
with the inverse-image slice of \(\pi\).
Formula \eqref{e8:C} gives relative pairing classes for
the associated Fourier family on \(B_1\), with the fixed
\(\SL_3\)-equivariance on \(A\).
Lemma~\ref{e8:fiberintegration} computes its multiplicity
forms by integrating these classes. The fieldwise
identification of the two families gives the same graded
ranks for the support-three contact multiplicity forms.
Exact integration gives
\begin{equation}\label{e8:rankthreevalues}
 \int_{B_1}\alpha_6=1,\qquad
 \int_{B_1}\beta_5h_U=-3,\qquad
 \int_{B_1}\gamma_4h_U^2=9,\qquad
 \int_{B_1}\gamma_4c_2(U)=6.
\end{equation}
The following rational-arithmetic formula computes these four
integrals.
Choose
\[
              (a_1,a_2,a_3)=(-7,2,5),\qquad
              (t_1,\ldots,t_5)=(11,17,23,31,41).
\]
For each three-subset \(J_3\subset\{1,\ldots,5\}\),
use \(b=(t_j)_{j\in J_3}\) in \eqref{e8:M} and
\eqref{e8:C}. Schur evaluations are given by
\begin{equation}\label{e8:schurevaluation}
 s_\lambda(u_1,u_2,u_3)
      =\frac{\det(u_i^{\,\lambda_j+3-j})_{i,j=1}^3}
             {\det(u_i^{\,3-j})_{i,j=1}^3}.
\end{equation}
In particular every entry of the \(17\) by \(17\)
matrix \(M\) is
\[
 M_{ij}=\sum_{|I|=3}
          \frac{\lambda_I
                      s_{\nu_i}(x_I)s_{\nu_j}(x_I)}{d_I},
\]
where the \(\nu_i\) are the seventeen partitions
specified above. Form \(B_z\), invert \(M\) over
\(\QQ\), and use \eqref{e8:C}.
Finally sum the four quantities
\[
 \frac{1}{\prod_{i\in J_3,j\notin J_3}(t_j-t_i)}
  \left(C_{33},\ C_{23}\sum_{j\in J_3}t_j,\
    C_{22}\left(\sum_{j\in J_3}t_j\right)^2,\
    C_{22}\sum_{\substack{i<j\\i,j\in J_3}}t_it_j\right)
\]
over the ten subsets \(J_3\). The sum is
\((1,-3,9,6)\).
This rule involves only determinants of size three,
a matrix with determinant \(\pm2\), and finite sums
of rational numbers. It specifies all entries of
\eqref{e8:rankthreevalues}, including signs.
Each inserted class has total degree six, the
dimension of \(B_1\); its equivariant pushforward
is a constant integer. Thus one admissible numerical
weight specialization evaluates the integral exactly.

In the displayed convention, the central matrix in the
Fourier model is
\[
                         \begin{pmatrix}
                           1&-3\\
                           -3&9
                         \end{pmatrix}.
\]
It has rank one and nonzero Smith factor \(1\).
The two off-center maps are dual rank-one rectangular
forms with coordinate row \((-3,9,6)\), and hence
nonzero Smith factor \(3\). Dualizing the Fourier
input changes the off-diagonal signs by the
unimodular conjugation already described, so the
three nonzero Smith factors are
\begin{equation}\label{e8:rankthreesmith}
                              3,\quad1,\quad3 .
\end{equation}
The invariant summand of the finite double cover has
internal IC exponent zero. Its associated degrees
in these forms are \(7,8,10\), so its contributions
vanish on the six-dimensional \(B_1\).
The reductions of the forms in \eqref{e8:rankthreesmith},
and hence the contact multiplicity forms, have their
characteristic-zero ranks in every coefficient
characteristic greater than \(3\).

\subsection{Completion of the geometric proof}
\begin{proof}[Proof of Theorem~\ref{e8:source}]
The input \(X_a\) is \(p\)-independent in the required
range by Proposition~\ref{ex:inputs}. Its associated IC on
the domain of \eqref{e8:proper}, normalized in dimension
\(32\), is parity. The stabilizer of a point in each
of the three lower strata acts transitively on its
Grassmannian fiber. Equivariance therefore makes the
cohomology sheaves of the restricted IC locally constant.
These fibers are simply connected, so the local systems
are constant; their cohomology groups are free and even.
The restricted IC has cohomology in even degrees.
The extensions between its shifted constant cohomology
sheaves lie in odd cohomology groups of the Grassmannian
and hence vanish. Thus it is a direct sum of constant
free sheaves in even shifts. Proper base change gives
even stalks of the direct image, and self-duality gives
even costalks. The direct image is therefore parity.

On the entire support-six locus the map is an
isomorphism. The support-five slice calculation is
compatible with every odd coefficient characteristic.
At support three, Lemma~\ref{e8:transverseform}
computes the local forms on the saturated Fourier
lattice. The equivariant fieldwise identification with
the contact family, Lemma~\ref{e8:fiberintegration}, and
\eqref{e8:rankthreesmith} give the actual multiplicity
forms their characteristic-zero ranks for \(p>3\).
At the vertex the same statement follows from
\eqref{e8:originsmith}. These computations cover
every projective orbit by the equivariance
argument following \eqref{e8:proper}.

The lower indecomposable IC objects are also
\(p\)-independent: \(X_c\) by
Proposition~\ref{ex:inputs}, \(X_b\) by
\eqref{e8:b-independent}, and the point trivially.
For a parity complex \(\mathscr F\) and the inclusion
\(i\) of a closed stratum, the ranks of the canonical maps
\(i^!\mathscr F\to i^*\mathscr F\) determine the
summands supported there by
\cite[Proposition~2.26]{JMW}. Apply this criterion to
the parity direct image along the dense Schubert cell of
each lower support, after removing the boundary of that
cell. The cell is then closed and contractible, so its
star and shriek restrictions are direct sums of shifted
constant local systems. Restriction to this open union
of Schubert strata preserves nonzero indecomposable parity
complexes by \cite[Proposition~2.11]{JMW}; hence these
local multiplicities are the global multiplicities.
All its ranks are the characteristic-zero ranks.
Therefore the lower direct summands occur with
the multiplicities in \eqref{e8:induction} over
every field of characteristic \(p>30\).
The remaining top indecomposable parity summand
has character \(\mathbf c_z\). Normalized smooth
pullback to the full flag variety gives
\({}^pC_{zw_J}=C_{zw_J}\), as asserted.
\end{proof}


\section{The support formula for all highest weights}
\label{sec:conclusion}

\subsection{Equality of character spaces}
We first assume that the root system is irreducible and that
\(G\) is simply connected. Theorem~\ref{cl:classical-local}
provides the finite local generators in every classical type.
For types \(E_7,E_8\) they are provided by
Proposition~\ref{ex:coverage}, with the last geometric source supplied
by Theorem~\ref{e8:source}. The finite criterion includes every
full-rank stabilizer and every trivial-local-system Springer
generator at that stabilizer. In particular the exceptional
argument uses only the characteristic bounds stated there.

For these types, apply Theorem~\ref{loc:globalization} to each
orbit downset \(\cC\). In types \(E_6,F_4,G_2\), the finite
generation argument at the start of Section~\ref{ex:section}
gives the same conclusion, including \(p=7\) for \(G_2\).
Thus in every type,
\[
                         I^+_{\cC}=I_{\cC}.
\]
The coefficient correspondence of
Proposition~\ref{op:coefficient} now gives the equality
\begin{equation}\label{end:characters}
                         J^+_{\cC}=J^q_{\cC}.
\end{equation}

\subsection{Recovering the original label}
Let \(\lambda\) be a regular dominant weight and put
\(\cC=\overline{\cO_\lambda}\).
The quantum support theorem places
\(\ch T_q(\lambda)\) in \(J^q_{\cC}\).
By \eqref{end:characters}, there is a finite expression
\begin{equation}\label{end:triangular}
 \ch T_q(\lambda)=\sum_{\mu\in F}a_\mu\ch T_p(\mu),
 \qquad a_\mu\in\CC,
\end{equation}
where every \(\mu\in F\) satisfies
\[
                 V_{u_q}(Q(T_p(\mu)))\subseteq\cC.
\]
Discard the zero coefficients. Every weight in a highest-weight
module of highest weight \(\nu\) is at most \(\nu\), and its
highest-weight multiplicity is one. If a weight \(\mu\) in
\(F\) were not at most \(\lambda\), choose one maximal for
the dominance order. The coefficient of \(e^\mu\) in the
right-hand side of \eqref{end:triangular} would be \(a_\mu\ne0\),
whereas it is zero in the left-hand side. This is impossible.
Thus every \(\mu\in F\) is at most \(\lambda\).
Comparison of the coefficient of \(e^\lambda\) then gives
\(a_\lambda=1\). Consequently
\begin{equation}\label{end:upper}
               V_{u_q}(Q(T_p(\lambda)))
                      \subseteq\overline{\cO_\lambda}.
\end{equation}

The quantum tilting module \(T_q(\lambda)\) occurs with
multiplicity one in \(Q(T_p(\lambda))\): this follows again
from the unique highest weight and its multiplicity.
The quantum support theorem gives the reverse inclusion in
\eqref{end:upper}. Finally Theorem~\ref{lift:whole} yields
\[
       V_{G_1}(T_p(\lambda))=\overline{\cO_\lambda}.
\]

\subsection{Singular weights}
Let \(\lambda\in X^+\) be arbitrary, and let \(w\) label its
lower-closure alcove as in the introduction.
The translation principle for tilting tensor ideals gives
\[
        V_{G_1}(T_p(\lambda))
            =V_{G_1}(T_p(w\bullet_p0));
\]
see \cite[Lemma~7.6]{AHR}. We recall the mechanism relevant to
this equality. Translation to the face containing \(\lambda\)
and translation out of that face are linkage summands of
tensoring with tilting modules. The lower-closure convention
selects the tilting summand in the regular block, and the two
tiltings belong to each other's tensor ideals. Taking a summand
can only decrease support, and tensoring intersects supports.
The two inclusions therefore give equality. The regular weight
\(w\bullet_p0\) has the orbit label \(\cO_w=\cO_\lambda\),
so the established regular formula proves the theorem for
\(\lambda\) as well.

\subsection{Products, central quotients, and the connected center}
For a product of simply connected simple groups, indecomposable
tilting modules are exterior tensor products. The cohomological
K\"unneth isomorphism identifies their supports with products of
the supports in the factors. Ordinary affine cells and their
nilpotent orbits have the same product decomposition. The theorem
therefore holds for every semisimple simply connected group.

Now let \(G\) be connected reductive, let \(G_{\mathrm{der}}^{\mathrm{sc}}\)
be the simply connected cover of its derived group, and let
\(Z^\circ\) be its connected center. The structure theorem for
reductive groups
\cite[Corollary~5.3.3 and Proposition~5.3.4]{Conrad}
gives a central isogeny
\begin{equation}\label{end:isogeny}
 f:G_{\mathrm{der}}^{\mathrm{sc}}\times Z^\circ\longrightarrow G.
\end{equation}
Its kernel injects into the center of
\(G_{\mathrm{der}}^{\mathrm{sc}}\). The primes dividing the order
of that center are at most the Coxeter number of one of its
simple factors. Since \(p>h\), the kernel of \(f\) is finite
etale. Frobenius is an isomorphism on this kernel, and the
induced map on first Frobenius kernels is an isomorphism
\[
  (G_{\mathrm{der}}^{\mathrm{sc}})_1\times(Z^\circ)_1
                        \xrightarrow{\sim}G_1.
\]
The differential of \(f\) identifies the nilpotent cones in
the derived Lie algebras and preserves their orbit labels.

Pullback under the surjective map \(f\) is fully faithful.
It takes Weyl and dual Weyl modules to the corresponding modules
for the covering root datum, so it takes an indecomposable
tilting module to the indecomposable tilting module with the
pulled-back highest weight. Such a module is a tilting module
for \(G_{\mathrm{der}}^{\mathrm{sc}}\) tensored with a character
of \(Z^\circ\). The infinitesimal torus \((Z^\circ)_1\) is
diagonalizable and linearly reductive; its positive-degree
cohomology vanishes. Thus this torus factor contributes no
nonzero direction to the support. Applying the simply connected
formula and the isomorphism of Frobenius kernels proves
Theorem~\ref{main} for \(G\). If \(G\) itself is a torus,
both its nilpotent cone and every nonzero module support are
the single point \(0\), giving the same conclusion.

\begin{corollary}\label{end:transition}
If the quantum tilting module \(T_q(\mu)\) occurs as a summand
of the whole quantum lift \(Q(T_p(\lambda))\), then
\[
                    \cO_\mu\subseteq\overline{\cO_\lambda}.
\]
\end{corollary}

\begin{proof}
The support of a direct summand is contained in the support of
the whole module. Apply the quantum support theorem,
Theorem~\ref{lift:whole}, and Theorem~\ref{main}.
\end{proof}


\clearpage
\appendix

\section{Explicit finite certificates}\label{app:certificates}

This appendix specifies the finite computations used in
Section~\ref{ex:section}.  The certificate consists of reduced
words, integer Laurent polynomials, integral representation
matrices, exact character calculations in cyclotomic fields, and
finite orbit down-sets.  The rules below determine the mathematical
meaning and the verification of every record.  The accompanying
electronic files give the larger integer arrays in machine-readable
form and implement these rules.

\subsection{Roots, words, and spherical canonical vectors}
\label{app:canonical}

For $E_r$, let $A=(a_{ij})$ be the Cartan matrix with diagonal $2$
and off-diagonal entries $-1$ on the edges listed at the start of
Section~\ref{ex:section}.  On the column basis $e_1,\ldots,e_r$ set
\begin{equation}\label{app:root-matrices}
 S_i=I-e_i(a_{i1},\ldots,a_{ir}).
\end{equation}
Starting with $\{e_1,\ldots,e_r\}$ and closing under the $S_i$
gives the roots.  The positive roots are those with nonnegative
coordinates; there are $63$ and $120$ for $r=7$ and $8$.
For a word $a=i_1\cdots i_d$ write $S(a)=S_{i_1}\cdots S_{i_d}$.
Its element has length
\[
 \ell(S(a))=\#\{\alpha>0:S(a)\alpha<0\}.
\]
Thus reducedness is an integer matrix test.  Right $W_J$-minimality
is the test $S(a)e_j>0$ for every $j\in J$.  Repeated removal of
right descents in $J$ gives the unique minimal coset representative
and the accompanying parabolic factor.  Repeated addition of right
ascents in $J$ constructs $w_J$.

Put $m_x=H_xC_{w_J}$ for $x\in W^J$.  If $s$ is simple, let $x'$ be
the minimal element of $sxW_J$.  The elementary spherical rule is
\begin{equation}\label{app:spherical-multiplication}
 C_sm_x=
 \begin{cases}
 m_{x'}+vm_x,&\ell(x')=\ell(x)+1,\\
 m_{x'}+v^{-1}m_x,&\ell(x')=\ell(x)-1,\\
 (v+v^{-1})m_x,&x'=x.
 \end{cases}
\end{equation}
This rule and the integer root matrices suffice for all the
spherical polynomial calculations in the paper.

For each $x$, the vector $\mathbf c_x=C_{xw_J}$ is uniquely specified by
\begin{equation}\label{app:canonical-tests}
 \overline{\mathbf c_x}=\mathbf c_x,\qquad
 \mathbf c_x=m_x+\sum_{y<x}q_{y,x}(v)m_y,\qquad
 q_{y,x}(v)\in v\ZZ[v].
\end{equation}
The bar operation is computed by $\bar v=v^{-1}$,
$\overline{C_{w_J}}=C_{w_J}$, and
$\overline{H_s}=H_s+v-v^{-1}$.  To construct $\mathbf c_x$, choose a left
descent $s$ of $x$, construct $\mathbf c_{sx}$, and multiply by $C_s$.
In decreasing Bruhat order remove the unique bar-invariant
multiple of each already constructed $\mathbf c_y$ which eliminates its
nonpositive-degree coefficient.  Termination follows from the
strictly decreasing leading index.  This is also an independent
way to verify a supplied vector: check its diagonal coefficient,
the strict triangular condition, and bar invariance using
(\ref{app:spherical-multiplication}).  Uniqueness in
(\ref{app:canonical-tests}) then proves that it is the ordinary
canonical vector.  The calculation uses integer coefficients
throughout.

\subsection{Ordinary two-sided cell certificates}\label{app:stars}

Let $s,t$ be adjacent simple reflections. Set
\[
 D_R(s,t)=\{w:\#\{a\in\{s,t\}:\ell(wa)<\ell(w)\}=1\}.
\]
For $w\in D_R(s,t)$, its right star is the unique member of
$\{ws,wt\}$ that belongs to $D_R(s,t)$. Define the left star by
inverting, applying the right star, and inverting again. These
operations preserve ordinary two-sided cells
\cite[\S6]{GH}. The length test using \eqref{app:root-matrices}
determines every step without a choice of reduced expression.

The initial element in each row of Table~\ref{app:star-paths} is
the full word $x_{r,i}w_J$ of Table~\ref{ex:source-words}.
Apply its right-star row and then its left-star row; an empty row
means the identity. Each two-digit entry specifies the two simple
nodes. All $204$ steps satisfy the defining descent test.
Table~\ref{app:star-endpoints} gives the resulting reduced words
and their labels in the representative-cell data of \cite[\S6]{GH}.
These paths prove the ordinary-cell assignments used in
Proposition~\ref{ex:actual}.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{ll p{11cm}}
\caption{Complete star paths. Apply the right row first and then the left row. Each two-digit entry is the pair $(s,t)$.}\label{app:star-paths}\\
\toprule Source & Side & Pairs in order\\\midrule\endfirsthead
\toprule Source & Side & Pairs in order\\\midrule\endhead
\bottomrule\endfoot
$x_{7,43}w_J$ & $R$ & $\mathtt{42\,43\,31\,54\,76}$\\
$x_{7,43}w_J$ & $L$ & $\mathtt{65\,54\,42\,31\,42\,54\,31\,65\,43\,42\,65\,42\,43\,31}$\\
$x_{7,259}w_J$ & $R$ & $\mathtt{42\,43\,31\,54\,76}$\\
$x_{7,259}w_J$ & $L$ & $\varnothing$\\
$x_{8,1540}w_J$ & $R$ & $\begin{gathered}[t]\mathtt{31\,43\,42\,65\,42\,43\,31\,87\,65\,54\,42\,76\,65\,54\,43\,42}\\[-2pt]\mathtt{87\,76\,54\,43\,31\,65\,54\,31\,42\,54\,65\,87\,65\,54\,42\,31}\\[-2pt]\mathtt{54\,31\,42\,65\,54\,31\,42\,54\,31\,65\,42\,76\,65\,42\,87\,76}\end{gathered}$\\
$x_{8,1540}w_J$ & $L$ & $\begin{gathered}[t]\mathtt{31\,43\,42\,65\,42\,43\,31\,87\,65\,54\,42\,76\,65\,54\,43\,42}\\[-2pt]\mathtt{87\,76\,54\,43\,31\,65\,54\,31\,42\,54\,65\,87\,65\,54\,42\,31}\\[-2pt]\mathtt{54\,31\,42\,65\,54\,31\,42\,54\,31\,65\,42\,76\,65\,42\,87\,76}\end{gathered}$\\
$x_{8,191}w_J$ & $R$ & $\varnothing$\\
$x_{8,191}w_J$ & $L$ & $\mathtt{31\,43\,42\,65\,42\,43\,31\,65\,54\,42\,31\,42\,54\,65\,76\,87}$\\
$x_{8,232}w_J$ & $R$ & $\varnothing$\\
$x_{8,232}w_J$ & $L$ & $\mathtt{31\,43\,54\,65\,76\,87}$\\
$x_{8,2611}w_J$ & $R$ & $\mathtt{42\,43\,31\,54\,76}$\\
$x_{8,2611}w_J$ & $L$ & $\mathtt{43\,54\,65\,76\,87}$\\
$x_{8,418}w_J$ & $R$ & $\mathtt{31\,43\,42\,65\,42\,43\,31\,65\,54\,42\,76\,65\,42\,87}$\\
$x_{8,418}w_J$ & $L$ & $\varnothing$\\
$x_{8,1356}w_J$ & $R$ & $\mathtt{31\,43\,42\,65\,42\,43\,31\,65\,54\,42\,76\,65\,42\,87}$\\
$x_{8,1356}w_J$ & $L$ & $\mathtt{31\,43\,42\,65\,42\,43\,31\,65\,54\,42\,76\,65\,42\,87}$\\
$x_{8,2794}w_J$ & $R$ & $\mathtt{42\,43\,31\,54\,76}$\\
$x_{8,2794}w_J$ & $L$ & $\mathtt{42\,43\,31\,54\,76}$\\
\end{longtable}
\endgroup

\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{ll l p{7.4cm}}
\caption{Endpoints in the representative cells of \cite[\S6]{GH}. The cell index is the zero-based index of the distributed representative-cell list; all generator digits use the numbering of this paper.}\label{app:star-endpoints}\\
\toprule Source & Cell & Special character & Endpoint word\\\midrule\endfirsthead
\toprule Source & Cell & Special character & Endpoint word\\\midrule\endhead
\bottomrule\endfoot
$x_{7,43}w_J$ & $27$ & $\phi_{189,22}$ & $\begin{gathered}[t]\mathtt{23423454231456542314354657654231}\\[-2pt]\mathtt{4356}\end{gathered}$\\
$x_{7,259}w_J$ & $19$ & $\phi_{120,25}$ & $\begin{gathered}[t]\mathtt{13143154231654231435765423143542}\\[-2pt]\mathtt{65431765423456}\end{gathered}$\\
$x_{8,1540}w_J$ & $91$ & $\phi_{1400,32}$ & $\begin{gathered}[t]\mathtt{23142354234654231435426543176542}\\[-2pt]\mathtt{31435426543176542345687654231435}\\[-2pt]\mathtt{4265431765423456876542314356}\end{gathered}$\\
$x_{8,191}w_J$ & $103$ & $\phi_{35,74}$ & $\begin{gathered}[t]\mathtt{12314231435423143542654231435426}\\[-2pt]\mathtt{54317654231435426543176542345678}\\[-2pt]\mathtt{76542314354265431765423456876542}\\[-2pt]\mathtt{314354265431}\end{gathered}$\\
$x_{8,232}w_J$ & $104$ & $\phi_{8,91}$ & $\begin{gathered}[t]\mathtt{12314231435423143542654231435426}\\[-2pt]\mathtt{54317654231435426543176542345678}\\[-2pt]\mathtt{76542314354265431765423456787654}\\[-2pt]\mathtt{23143542654317654234567}\end{gathered}$\\
$x_{8,2611}w_J$ & $95$ & $\phi_{1400,32}$ & $\begin{gathered}[t]\mathtt{23423454234565423143567654231435}\\[-2pt]\mathtt{4265476587654231435426543765876}\end{gathered}$\\
$x_{8,418}w_J$ & $96$ & $\phi_{560,47}$ & $\begin{gathered}[t]\mathtt{12314231435423143542654231435426}\\[-2pt]\mathtt{54317654231435426543176542876542}\\[-2pt]\mathtt{31435426543765876}\end{gathered}$\\
$x_{8,1356}w_J$ & $101$ & $\phi_{210,52}$ & $\begin{gathered}[t]\mathtt{23142542365423143542654317654231}\\[-2pt]\mathtt{43542654317654234568765423143542}\\[-2pt]\mathtt{65431765423456787654231435426543}\\[-2pt]\mathtt{176542345678}\end{gathered}$\\
$x_{8,2794}w_J$ & $95$ & $\phi_{1400,32}$ & $\begin{gathered}[t]\mathtt{23142542654231435426543765423143}\\[-2pt]\mathtt{54267876542314354265431765423458}\\[-2pt]\mathtt{765423}\end{gathered}$\\
\end{longtable}
\endgroup


\subsection{Complete common-coset tables}\label{app:dag}

The tables below give all steps for the additional source chains.
Repeated common prefixes have been printed only once.  A seed is
defined by its displayed reduced short word $x$, its ambient
$E_r$, and its displayed $J$; its full element is $xw_J$.
Every subsequent row defines its full element $w=sz$ from the named
predecessor $z$; the column headed $s$ gives the simple node index.
These equations determine the element denoted
by each name, such as $1104$ or $2611$.

A correction descriptor $(L,r)$ means
$y=r^{-1}w$, and $(R,r)$ means $y=wr^{-1}$.  The complete
multiplication assertion in each row is
\begin{equation}\label{app:dag-identity}
 C_sC_z=C_w+\sum_{(\delta,r)\text{ in the row}}C_{y(\delta,r)}.
\end{equation}
Every coefficient in this sum is one, and the list is exhaustive.
Each equality is verified by (\ref{app:spherical-multiplication})
and (\ref{app:canonical-tests}).  Its descriptor is also an
explicit witness that $w,y$ belong to a common parabolic coset:
take $I$ to be the set of digits in $r$.  Except at the two marked
entries, every connected component of $I$ has rank at most six.
The indicated lower element is reduced, belongs to the same
spherical module, and has smaller length than $w$, as is checked
by (\ref{app:root-matrices}).  These facts are exactly the
hypotheses of Lemma~\ref{ex:jensen}.

At the entry marked $\dagger$, in the $E_8/A_7$ row named $1589$,
take $I=\{1,\ldots,7\}$.  Its common minimal right coset word is
\[
 u=\mathtt{243542765431876542345678}.
\]
The upper parabolic factor in $w=ub$ is
\[
 b=\mathtt{4315436542}\,w_{\{1,3,4,5,6,7\}}.
\]
Its short word is supported on $E_6$, proving its actuality by
Lemma~\ref{ex:levi}.  The lower factor is
$w_{\{1,3,4,5,6,7\}}$.

At the entry marked $\ddagger$, in the $E_8/D_7$ row named $1296$,
apply the right-coset statement after inversion.  The common minimal
right coset representative has word
\[
 u=\mathtt{7654234567876542314354265431}\,
       \mathtt{76542345678},
\]
and the upper parabolic factor of $w^{-1}$ is precisely the
$E_7/D_5$ element named $1104$ in Table~\ref{app:dag-1}.
The equality is an equality of the root matrices
$S(w^{-1})=S(u)S(b)$; parabolic minimality is tested as above.
The two seeds of the $E_8/D_7$ table have upper factors $1455$ and
$1486$ from the same $E_7/D_5$ table.  Hence every dependency is
either in an earlier table or in a finite rank-at-most-six source.

The unmerged source chains have $220$ nodes and $210$ multiplication
identities.  Merging their shared prefixes leaves $157$ nodes,
$150$ distinct multiplication identities, and $169$ lower
corrections in the tables below.  These counts are checks on the
size of the certificate; the defining data are the words and
identities themselves.  The independent $25$-step chain for the
upper source $1221$ is already printed in
Table~\ref{ex:1221-table}, with all $23$ of its lower corrections.

\subsubsection*{$E_7$, $J=\{2,3,4,5,6\}$, targets 1104,1455,1486}
The seed named 124 is $xw_J$, where\[\mathtt{7654234567}\quad\text{is the word for }x,\qquad I=\{2,3,4,5,6,7\}.\]
The connected components of $I$ have rank at most six.\par
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrc p{9.0cm}}
\caption{Exact multiplication and common-coset data in $E_7$, $J=\{2,3,4,5,6\}$.}\label{app:dag-1}\\
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endfirsthead
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endhead
\bottomrule\endfoot
158 & 124 & 1 & $\displaystyle \varnothing$\\
197 & 158 & 3 & $\displaystyle (L,\mathtt{31})$\\
242 & 197 & 4 & $\displaystyle (L,\mathtt{43})$\\
292 & 242 & 5 & $\displaystyle (L,\mathtt{54})$\\
346 & 292 & 2 & $\displaystyle \varnothing$\\
406 & 346 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{45})$\\
471 & 406 & 3 & $\displaystyle (L,\mathtt{34})$\\
538 & 471 & 1 & $\displaystyle (L,\mathtt{13})$\\
609 & 538 & 6 & $\displaystyle \varnothing$\\
681 & 609 & 5 & $\displaystyle (L,\mathtt{56})$\\
755 & 681 & 4 & $\displaystyle (L,\mathtt{45})$\\
827 & 755 & 7 & $\displaystyle \varnothing$\\
830 & 755 & 3 & $\displaystyle (L,\mathtt{31}),\allowbreak\quad (L,\mathtt{34})$\\
901 & 827 & 3 & $\displaystyle (L,\mathtt{31}),\allowbreak\quad (L,\mathtt{34})$\\
902 & 830 & 2 & $\displaystyle \varnothing$\\
971 & 901 & 2 & $\displaystyle \varnothing$\\
972 & 902 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
1039 & 971 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
1040 & 972 & 5 & $\displaystyle (L,\mathtt{54})$\\
1104 & 1039 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{54234576})$\\
1105 & 1040 & 6 & $\displaystyle (L,\mathtt{65})$\\
1164 & 1104 & 6 & $\displaystyle \varnothing$\\
1165 & 1105 & 7 & $\displaystyle \varnothing$\\
1219 & 1164 & 5 & $\displaystyle (L,\mathtt{5676}),\allowbreak\quad (L,\mathtt{56})$\\
1220 & 1165 & 6 & $\displaystyle (L,\mathtt{67})$\\
1269 & 1219 & 4 & $\displaystyle (L,\mathtt{45})$\\
1270 & 1220 & 5 & $\displaystyle (L,\mathtt{56})$\\
1312 & 1269 & 2 & $\displaystyle (L,\mathtt{24}),\allowbreak\quad (L,\mathtt{24565437})$\\
1315 & 1270 & 4 & $\displaystyle (L,\mathtt{45})$\\
1351 & 1312 & 3 & $\displaystyle \varnothing$\\
1354 & 1315 & 3 & $\displaystyle (L,\mathtt{34})$\\
1385 & 1351 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
1387 & 1354 & 2 & $\displaystyle \varnothing$\\
1413 & 1385 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{56})$\\
1416 & 1387 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
1438 & 1413 & 1 & $\displaystyle (R,\mathtt{13454231436542})$\\
1439 & 1416 & 5 & $\displaystyle (L,\mathtt{54})$\\
1455 & 1439 & 6 & $\displaystyle (L,\mathtt{65}),\allowbreak\quad (L,\mathtt{67})$\\
1458 & 1438 & 3 & $\displaystyle (L,\mathtt{31})$\\
1474 & 1458 & 4 & $\displaystyle (L,\mathtt{45}),\allowbreak\quad (L,\mathtt{43})$\\
1486 & 1474 & 2 & $\displaystyle (L,\mathtt{24})$\\
\end{longtable}
\endgroup
\subsubsection*{$E_7$, $J=\{1,3,4,5,6,7\}$, targets 259}
The seed named 45 is $xw_J$, where\[\mathtt{2315436542}\quad\text{is the word for }x,\qquad I=\{1,2,3,4,5,6\}.\]
The connected components of $I$ have rank at most six.\par
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrc p{9.0cm}}
\caption{Exact multiplication and common-coset data in $E_7$, $J=\{1,3,4,5,6,7\}$.}\label{app:dag-2}\\
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endfirsthead
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endhead
\bottomrule\endfoot
59 & 45 & 7 & $\displaystyle \varnothing$\\
76 & 59 & 6 & $\displaystyle (L,\mathtt{65}),\allowbreak\quad (L,\mathtt{67})$\\
95 & 76 & 4 & $\displaystyle \varnothing$\\
117 & 95 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{5423})$\\
139 & 117 & 3 & $\displaystyle (L,\mathtt{234542}),\allowbreak\quad (L,\mathtt{235426})$\\
163 & 139 & 4 & $\displaystyle (L,\mathtt{43}),\allowbreak\quad (L,\mathtt{45}),\allowbreak\quad (L,\mathtt{4565}),\allowbreak\quad (L,\mathtt{43542316})$\\
184 & 163 & 6 & $\displaystyle (L,\mathtt{65})$\\
210 & 184 & 1 & $\displaystyle \varnothing$\\
239 & 210 & 3 & $\displaystyle (L,\mathtt{31}),\allowbreak\quad (L,\mathtt{34}),\allowbreak\quad (L,\mathtt{3142346542})$\\
259 & 239 & 7 & $\displaystyle (L,\mathtt{76})$\\
\end{longtable}
\endgroup
\subsubsection*{$E_8$, $J=\{1,3,4,5,6,7,8\}$, targets 2611}
The seed named 67 is $xw_J$, where\[\mathtt{65423143542}\quad\text{is the word for }x,\qquad I=\{1,2,3,4,5,6\}.\]
The connected components of $I$ have rank at most six.\par
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrc p{9.0cm}}
\caption{Exact multiplication and common-coset data in $E_8$, $J=\{1,3,4,5,6,7,8\}$.}\label{app:dag-3}\\
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endfirsthead
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endhead
\bottomrule\endfoot
89 & 67 & 7 & $\displaystyle (L,\mathtt{76})$\\
115 & 89 & 5 & $\displaystyle \varnothing$\\
148 & 115 & 4 & $\displaystyle (L,\mathtt{45}),\allowbreak\quad (L,\mathtt{4576})$\\
187 & 148 & 3 & $\displaystyle (L,\mathtt{34})$\\
232 & 187 & 2 & $\displaystyle \varnothing$\\
288 & 232 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
354 & 288 & 5 & $\displaystyle (L,\mathtt{5676}),\allowbreak\quad (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{54234576})$\\
431 & 354 & 8 & $\displaystyle (L,\mathtt{87})$\\
521 & 431 & 6 & $\displaystyle \varnothing$\\
624 & 521 & 7 & $\displaystyle (L,\mathtt{76}),\allowbreak\quad (L,\mathtt{78})$\\
743 & 624 & 5 & $\displaystyle \varnothing$\\
878 & 743 & 4 & $\displaystyle (L,\mathtt{45}),\allowbreak\quad (L,\mathtt{4576})$\\
1030 & 878 & 3 & $\displaystyle (L,\mathtt{34})$\\
1195 & 1030 & 2 & $\displaystyle \varnothing$\\
1383 & 1195 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
1589 & 1383 & 5 & $\displaystyle \begin{gathered}[t](L,\mathtt{5676}),\allowbreak\quad (L,\mathtt{54})\\[-1pt](L,\mathtt{54234576}),\allowbreak\quad (R,\mathtt{1234231543654765})^{\dagger}\end{gathered}$\\
1815 & 1589 & 6 & $\displaystyle (L,\mathtt{67})$\\
2061 & 1815 & 5 & $\displaystyle (L,\mathtt{56})$\\
2327 & 2061 & 4 & $\displaystyle (L,\mathtt{45})$\\
2611 & 2327 & 2 & $\displaystyle (L,\mathtt{24})$\\
\end{longtable}
\endgroup
\subsubsection*{$E_8$, $J=\{2,3,4,5,6,7\}$, targets 1540}
The seed named 34 is $xw_J$, where\[\mathtt{145678}\quad\text{is the word for }x,\qquad I=\{1,4,5,6,7,8\}.\]
The connected components of $I$ have rank at most six.\par
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrc p{9.0cm}}
\caption{Exact multiplication and common-coset data in $E_8$, $J=\{2,3,4,5,6,7\}$.}\label{app:dag-4}\\
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endfirsthead
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endhead
\bottomrule\endfoot
50 & 34 & 3 & $\displaystyle \varnothing$\\
70 & 50 & 2 & $\displaystyle (L,\mathtt{2343}),\allowbreak\quad (L,\mathtt{2314})$\\
97 & 70 & 4 & $\displaystyle (L,\mathtt{43})$\\
130 & 97 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{154231})$\\
172 & 130 & 6 & $\displaystyle (L,\mathtt{65})$\\
221 & 172 & 2 & $\displaystyle (L,\mathtt{1234565431})$\\
284 & 221 & 7 & $\displaystyle (L,\mathtt{76})$\\
357 & 284 & 4 & $\displaystyle (L,\mathtt{42})$\\
443 & 357 & 5 & $\displaystyle (L,\mathtt{54})$\\
546 & 443 & 6 & $\displaystyle (L,\mathtt{65}),\allowbreak\quad (L,\mathtt{67})$\\
656 & 546 & 3 & $\displaystyle \varnothing$\\
789 & 656 & 4 & $\displaystyle (L,\mathtt{43})$\\
947 & 789 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{56})$\\
1114 & 947 & 2 & $\displaystyle \varnothing$\\
1315 & 1114 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{45})$\\
1540 & 1315 & 3 & $\displaystyle (L,\mathtt{34})$\\
\end{longtable}
\endgroup
\subsubsection*{$E_8$, $J=\{1,2,3,4,5,6,7\}$, targets 191,232}
The seed named 8 is $xw_J$, where\[\mathtt{345678}\quad\text{is the word for }x,\qquad I=\{3,4,5,6,7,8\}.\]
The connected components of $I$ have rank at most six.\par
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrc p{9.0cm}}
\caption{Exact multiplication and common-coset data in $E_8$, $J=\{1,2,3,4,5,6,7\}$.}\label{app:dag-5}\\
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endfirsthead
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endhead
\bottomrule\endfoot
9 & 8 & 2 & $\displaystyle \varnothing$\\
12 & 9 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
14 & 12 & 5 & $\displaystyle (L,\mathtt{54})$\\
17 & 14 & 6 & $\displaystyle (L,\mathtt{65})$\\
20 & 17 & 7 & $\displaystyle (L,\mathtt{76})$\\
24 & 20 & 8 & $\displaystyle (L,\mathtt{87})$\\
28 & 24 & 1 & $\displaystyle \varnothing$\\
32 & 28 & 3 & $\displaystyle (L,\mathtt{31})$\\
36 & 32 & 4 & $\displaystyle (L,\mathtt{43})$\\
41 & 36 & 5 & $\displaystyle (L,\mathtt{54})$\\
46 & 41 & 6 & $\displaystyle (L,\mathtt{65})$\\
52 & 46 & 7 & $\displaystyle (L,\mathtt{76}),\allowbreak\quad (L,\mathtt{78})$\\
58 & 52 & 2 & $\displaystyle \varnothing$\\
64 & 58 & 4 & $\displaystyle (L,\mathtt{42})$\\
70 & 64 & 5 & $\displaystyle (L,\mathtt{54})$\\
76 & 70 & 3 & $\displaystyle \varnothing$\\
81 & 76 & 1 & $\displaystyle (L,\mathtt{13}),\allowbreak\quad (L,\mathtt{1354}),\allowbreak\quad (L,\mathtt{135476})$\\
88 & 81 & 4 & $\displaystyle (L,\mathtt{45}),\allowbreak\quad (L,\mathtt{4576})$\\
95 & 88 & 3 & $\displaystyle (L,\mathtt{31}),\allowbreak\quad (L,\mathtt{34})$\\
101 & 95 & 2 & $\displaystyle \varnothing$\\
108 & 101 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
115 & 108 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{54234576})$\\
123 & 115 & 6 & $\displaystyle \varnothing$\\
130 & 123 & 7 & $\displaystyle (L,\mathtt{5765}),\allowbreak\quad (L,\mathtt{76})$\\
136 & 130 & 8 & $\displaystyle (L,\mathtt{87})$\\
143 & 136 & 5 & $\displaystyle (L,\mathtt{56})$\\
150 & 143 & 4 & $\displaystyle (L,\mathtt{45})$\\
158 & 150 & 3 & $\displaystyle (L,\mathtt{34})$\\
164 & 158 & 2 & $\displaystyle \varnothing$\\
172 & 164 & 4 & $\displaystyle (L,\mathtt{42}),\allowbreak\quad (L,\mathtt{43})$\\
178 & 172 & 5 & $\displaystyle (L,\mathtt{54})$\\
185 & 178 & 6 & $\displaystyle (L,\mathtt{65})$\\
191 & 185 & 7 & $\displaystyle (L,\mathtt{78}),\allowbreak\quad (L,\mathtt{76})$\\
197 & 191 & 1 & $\displaystyle \varnothing$\\
202 & 197 & 3 & $\displaystyle (L,\mathtt{31})$\\
207 & 202 & 4 & $\displaystyle (L,\mathtt{43})$\\
211 & 207 & 5 & $\displaystyle (L,\mathtt{54})$\\
215 & 211 & 6 & $\displaystyle (L,\mathtt{65}),\allowbreak\quad (L,\mathtt{67})$\\
219 & 215 & 2 & $\displaystyle \varnothing$\\
223 & 219 & 4 & $\displaystyle (L,\mathtt{42})$\\
226 & 223 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{56})$\\
228 & 226 & 3 & $\displaystyle \varnothing$\\
230 & 228 & 4 & $\displaystyle (L,\mathtt{43}),\allowbreak\quad (L,\mathtt{45})$\\
232 & 230 & 2 & $\displaystyle (L,\mathtt{24})$\\
\end{longtable}
\endgroup
\subsubsection*{$E_8$, $J=\{2,3,4,5,6,7,8\}$, targets 418,1356}
The seed named 328 is $xw_J$, where\[\mathtt{6542345676542314354265431}\quad\text{is the word for }x,\qquad I=\{1,2,3,4,5,6,7\}.\]
Its Levi upper element $xw_{I\cap J}$ is the already certified $E_7/D_5$ element named 1455.
The seed named 418 is $xw_J$, where\[\mathtt{243154234565423143542765431}\quad\text{is the word for }x,\qquad I=\{1,2,3,4,5,6,7\}.\]
Its Levi upper element $xw_{I\cap J}$ is the already certified $E_7/D_5$ element named 1486.
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrc p{9.0cm}}
\caption{Exact multiplication and common-coset data in $E_8$, $J=\{2,3,4,5,6,7,8\}$.}\label{app:dag-6}\\
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endfirsthead
\toprule
Name $w$ & Predecessor $z$ & $s$ & Correction descriptors $(\delta,r)$\\\midrule
\endhead
\bottomrule\endfoot
368 & 328 & 8 & $\displaystyle \varnothing$\\
411 & 368 & 7 & $\displaystyle (L,\mathtt{78})$\\
453 & 411 & 1 & $\displaystyle \varnothing$\\
498 & 453 & 3 & $\displaystyle (L,\mathtt{31})$\\
546 & 498 & 4 & $\displaystyle (L,\mathtt{43})$\\
596 & 546 & 5 & $\displaystyle (L,\mathtt{54}),\allowbreak\quad (L,\mathtt{5676})$\\
649 & 596 & 6 & $\displaystyle (L,\mathtt{67})$\\
704 & 649 & 5 & $\displaystyle (L,\mathtt{56})$\\
762 & 704 & 4 & $\displaystyle (L,\mathtt{45})$\\
821 & 762 & 3 & $\displaystyle (L,\mathtt{34})$\\
880 & 821 & 2 & $\displaystyle \varnothing$\\
941 & 880 & 4 & $\displaystyle (L,\mathtt{42})$\\
1003 & 941 & 5 & $\displaystyle (L,\mathtt{54})$\\
1066 & 1003 & 6 & $\displaystyle (L,\mathtt{65}),\allowbreak\quad (L,\mathtt{346543})$\\
1130 & 1066 & 7 & $\displaystyle (L,\mathtt{76})$\\
1181 & 1130 & 3 & $\displaystyle \varnothing$\\
1239 & 1181 & 4 & $\displaystyle (L,\mathtt{43}),\allowbreak\quad (L,\mathtt{45})$\\
1296 & 1239 & 2 & $\displaystyle (L,\mathtt{24}),\allowbreak\quad (L,\mathtt{2431542345765431})^{\ddagger}$\\
1356 & 1296 & 8 & $\displaystyle (L,\mathtt{87})$\\
\end{longtable}
\endgroup


\subsection{Representation and nonzero-action certificates}
\label{app:matrices}

An integral representation record contains its dimension $d$ and
the $r$ matrices $R_i$ for the simple reflections.  A sparse matrix
is a list of triples $(a,b,c)$, meaning entry $c$ in row $a$ and
column $b$, with unlisted entries zero; repeated triples are added.
Let \(m_{ij}=3\) when nodes \(i,j\) are adjacent in the
Dynkin diagram and \(m_{ij}=2\) otherwise. The required tests are
\[
 R_i^2=I,\qquad (R_iR_j)^{m_{ij}}=I
 \quad(1\leq i<j\leq r).
\]
Thus a record defines a representation of the finite Weyl group.
For every conjugacy class it also contains a representative word
and the prescribed ordinary character value.  Multiplying the
corresponding $R_i$ and taking the trace verifies the character
label.  The $E_8$ records contain all $112$ class checks for each
of dimensions $50,175,1050$.
The input arrays are
\path{E7_phi15_source259_receipt.json},
\path{E8_phi50_positive_rep.json},
\path{E8_phi175_positive_rep.toml}, and
\path{E8_phi1050_positive_rep.json} in the accompanying certificate
data. The three $E_8$ character-check records have the respective
names \path{E8_phi50_class_checks.json},
\path{E8_phi175_class_checks.toml}, and
\path{E8_phi1050_class_checks.json}.

For $E_7$ the $15$-dimensional matrices have scalar commutant and
trace $5$ on a simple reflection.  The finite character table has
two degree-$15$ irreducibles, distinguished by that sign, so this
identifies $\phi_{15,7}$.  Its full integral action is recorded in
(\ref{ex:e7-action}).  In the $E_8$ checks one may reduce modulo
$1000003$: since $1000003>2d$, the integer trace of a finite-order
matrix is the unique integer in $[-d,d]$ with its computed residue.
This makes the class-trace check exact.

To construct $e_J$, choose a chain of standard parabolics
\[
 1=W_{J_0}\subset W_{J_1}\subset\cdots\subset W_{J_t}=W_J
\]
and a set $D_a$ of minimal coset representatives at each step.
The products of the $D_a$ give each element of $W_J$ once, so
\[
 e_J=\prod_{a=t}^{1}\left(\sum_{d\in D_a}R(d)\right)
\]
with the order chosen to match that coset decomposition.  The
certificate lists the factors as words.  Their distinctness,
minimality, and cardinalities are verified by the root matrices.
Starting with the seed vector $v_0$ defined in
Section~\ref{ex:matrices}, this computes the integer
vector $u=e_Jv_0$.  One checks $R_j u=u$ for all $j\in J$.
Finally, specialize the independently defined spherical vector
in (\ref{app:canonical-tests}) at $v=1$ and evaluate
(\ref{ex:action-formula}).  The resulting exact coordinates give
Table~\ref{ex:e8-actions}.

The largest conservative intermediate integer bounds in these
three vector calculations are, respectively,
$133497216$, $123604992$, and $34384896$.  Alternatively arbitrary
precision integer arithmetic gives the same calculation without
an a priori bound.  A nonzero coordinate already proves the
required block detection; the displayed sum of squares supplies
an additional exact check on the entire vector.

For the two restriction calculations, use
(\ref{ex:highest-reflection}) to construct $R_0$.  The sign
projectors are averages over groups of orders $6$ and $12$.
Their images have dimensions $10$ and $5$, respectively.  On a
basis of each image, form the linear equations
\[
 XR_i-R_iX=0
\]
for the remaining simple generators.  The coefficient matrices
have nullities one modulo $1000003$, hence also over $\QQ$.
The character identifications and determinant conversion are
given in Lemma~\ref{ex:last-two}.  This verifies both multiplicities
directly from the integral matrices.

\subsection{The finite trace-and-cut verification rules}
\label{app:finite}

We now specify the objects occurring in the source and witness
tables.  The affine node $0$ is represented in the finite Weyl
group by reflection in the highest root.  If $b$ is a mask in rank
$r$, write
\[
 b=\sum_{j=1}^{r}\epsilon_j2^{j-1}+\epsilon_0 2^r,
 \qquad \epsilon_j\in\{0,1\}.
\]
Then $H_b$ is generated by $s_j$ with $\epsilon_j=1$ and by
$s_\theta$ when $\epsilon_0=1$.  Only proper affine node subsets
are used.  Thus the mask specifies the embedding of the subgroup.
For example mask $255$ is the finite
$E_8$, and mask $510$ is its affine $D_8$ subgroup.

For a mask not using node $0$, take $\xi=0$.  Otherwise let $k$
be the least missing finite node and set
\begin{equation}\label{app:fixed-weight}
 \langle\xi,\alpha_i^\vee\rangle=\delta_{ik}/m_k,
\end{equation}
where $\theta^\vee=\sum_i m_i\alpha_i^\vee$.
This is a fixed point for the corresponding finite affine
parabolic.  Its lift is exactly $t_{\xi-h\xi}h$.  One checks
$\xi-h\xi$ is integral for every generator and hence every $h$.
This fixes all phases in (\ref{ex:phase-trace}).

Here are explicit conventions for the vertex representatives.
Let $\omega_i^\vee$ be the fundamental coweights and put
$y_i=\exp(2\pi\mathrm i\,\omega_i^\vee/m_i)$ for $i>0$,
$y_0=1$.  The highest-root coefficient lists are
\[
 (m_i)_{E_7}=(2,2,3,4,3,2,1),\qquad
 (m_i)_{E_8}=(2,3,4,6,5,4,3,2).
\]
In simple-coroot coordinates, the representative is the $i$th
column of $A^{-1}$ divided by $m_i$, taken modulo $\ZZ^r$.
The tables list the vertices in the following order; the entries
are the deleted-node indices:
\begin{equation}\label{app:vertex-order}
 \begin{split}
 E_7:&\quad (0,7,6,1,3,4,2,5),\\
 E_8:&\quad (0,1,8,7,2,6,3,5,4).
 \end{split}
\end{equation}
Deleting that node from the extended diagram gives its centralizer.
The representatives retain all central translates in the simply
connected datum.  The full root systems of the centralizers can
also be recovered without diagram recognition: take exactly the
roots $\alpha$ for which $\alpha(y)=1$ and their reflections.

In the product-orbit notation of the witness tables, the ordered
factors are as follows:
\[
\begin{array}{c|l}
 E_7\text{ vertices}&
 E_7, E_7, D_6A_1, D_6A_1, A_2A_5,
 A_3A_1A_3, A_7, A_5A_2\\
 E_8\text{ vertices}&
 E_8, D_8, E_7A_1, E_6A_2, A_8, D_5A_3,
 A_1A_7, A_4A_4, A_2A_1A_5 .
\end{array}
\]
Components are ordered by their least finite node; the affine node
is placed last for this purpose.  Within a component use its
standard based root system.  Positive and negative very-even
labels distinguish the two orbits in the usual type-$D$ Springer
tables.  A string of single digits denotes a partition; a part
larger than nine is written in a parenthesized list.  Commas
between factors denote products.  The label $1$ in an exceptional
orbit column denotes the zero orbit.

The finite input for a subgroup is its ordinary character table,
class representative words and centralizer orders, the Springer
pairs, the $a$- and $b$-values, and the orbit closure incidence
relation.  These are the standard finite Weyl-group and Springer
data in \cite{LusztigIV,GeckPfeiffer,GH}.  Character row labels in
the source tables are standard $\phi_{d,b}$ labels in exceptional
type, partitions in type $A$, and bipartitions separated by a dot
in type $D$; signs distinguish a degenerate pair.  Product
characters are written as lists of their factor labels.  The
additional row number fixes the ordering of the accompanying
character array, but the character label and embedded subgroup
specify the representation independently of that number.

For each row of a witness table perform the following finite steps.
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Construct its vertex point $y$, its centralizer $M$, and the
irreducible $E$ corresponding to its printed local nilpotent orbit
with trivial local system.  Embed its weighted Dynkin diagram in
the ambient root space, make it dominant, and check that it gives
the printed ambient orbit.
\item Read the indicated source ID in
Table~\ref{app:blocks-7} or~\ref{app:blocks-8}.  Construct $H_b$
and $\xi$ by (\ref{app:fixed-weight}).  For each conjugacy-class
representative $h$ of $H_b$, enumerate the points $z\in Wy$ fixed
by $h$, and evaluate (\ref{ex:phase-trace}).  Combine these values
with the ordinary character of $F$ using class sizes to obtain
(\ref{ex:trace-multiplicity}).  Reduce cyclotomic polynomials
modulo the $e$-th cyclotomic polynomial $\Phi_e$, with $e$ the order
of $y$. The resulting value
is a strictly positive integer.  Check nonnegativity and
integrality for the full multiplicity column and the degree
identity (\ref{ex:degree-check}).
\item For every ordinary parabolic $L$ of $M$, compute
$[\Res_L^M E:\det_L]$ by character inner product.  Keep exactly
the positive cases.  Compute $j_L^W\det_L$: among the constituents
of $\Ind_L^W\det_L$, it is the unique one with
$b=b(\det_L)$, and its multiplicity is one.  Read its Springer
orbit $D_L$.
\item In the finite orbit incidence relation intersect the down-set
of the source bound with the down-sets of all retained $D_L$.
Every element of this intersection lies in the down-set of the
printed target.  Check also that the target itself lies in the
source down-set.  These are precisely the two assertions in
(\ref{ex:finite-test}).
\end{enumerate}
Parabolic subgroups in the third step may be taken up to conjugacy
in $M$, because both the restriction multiplicity and the ambient
orbit are constant on such a class.  The identity mask and the
trivial subgroup are included.  The group-intersection step in
the trace calculation uses all fixed points and all conjugated
elements $r_zhr_z^{-1}$ in the full intersection.

For source ID $8.\mathrm G$, Step~2 can instead use the explicit
multiplicity-one calculation of Lemma~\ref{ex:last-two}; Step~4
then holds because its source bound is already the target.

The electronic implementation separates three kinds of input.
The integral word and representation records are verified by
matrix multiplication and Laurent-polynomial identities.  The
ordinary character and Springer arrays are finite classification
data; their row and column identifications, degrees, class
orthogonality, induction dimensions, and closure down-sets fix the
conventions.  The cyclotomic trace and cut routines evaluate the
four steps just given from these inputs.  The published exhaustive
$p$-canonical calculations supply the precise rank bound stated
in Section~\ref{ex:section}.  The propagation and geometric
arguments establish actuality of the remaining sources.

\subsection{Selected actual finite blocks}
\label{app:block-tables}

Tables~\ref{app:blocks-7} and~\ref{app:blocks-8} list the distinct
ordinary blocks used by the coverage calculation.  A source ID
has the form $r.k$ in type $E_r$ and identifies a row of this table.
For each ordinary block $F$, its bound is obtained from the
special representation of its family by truncated induction from
the embedded $H_b$ to $W(E_r)$.  The exceptional actuality
certificates are Proposition~\ref{ex:actual} and
Theorem~\ref{e8:source}; the uniform blocks are supplied by the
finite, minuscule, and classical constructions described in
Section~\ref{ex:section}.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{lr r p{3.7cm} l}
\caption{Selected actual finite blocks in $E_7$. The mask defines $H$; $F$ is in the ordinary Springer convention.}\label{app:blocks-7}\\
\toprule
ID & Mask & Row & $F$ & Bound $B_F$\\\midrule
\endfirsthead
\toprule
ID & Mask & Row & $F$ & Bound $B_F$\\\midrule
\endhead
\bottomrule\endfoot
7.001 & 0 & 1 & \texttt{Id} & $E_7$\\
7.002 & 13 & 1 & \texttt{1111} & $D_6(a_1)$\\
7.003 & 15 & 1 & \texttt{11111} & $D_5(a_1)$\\
7.004 & 19 & 1 & \texttt{11,11,11} & $E_7(a_3)$\\
7.005 & 23 & 1 & \texttt{111,11,11} & $E_7(a_4)$\\
7.006 & 27 & 1 & \texttt{11,1111} & $E_7(a_5)$\\
7.007 & 30 & 3 & \texttt{1.111} & $E_7(a_5)$\\
7.008 & 30 & 4 & \texttt{.1111} & $A_5''$\\
7.009 & 31 & 2 & \texttt{1.1111} & $A_4$\\
7.010 & 31 & 3 & \texttt{.11111} & $(A_3+A_1)''$\\
7.011 & 47 & 1 & \texttt{11111,11} & $A_4+A_1$\\
7.012 & 53 & 1 & \texttt{111,111} & $D_5+A_1$\\
7.013 & 55 & 1 & \texttt{111,11,111} & $E_7(a_5)$\\
7.014 & 61 & 1 & \texttt{111111} & $D_4(a_1)+A_1$\\
7.015 & 63 & 2 & \texttt{phi1,36} & $3A_1''$\\
7.016 & 63 & 5 & \texttt{phi6,25} & $A_2+A_1$\\
7.017 & 63 & 8 & \texttt{phi15,17} & $D_4(a_1)+A_1$\\
7.018 & 83 & 1 & \texttt{11,11,11,11} & $E_6(a_1)$\\
7.019 & 87 & 1 & \texttt{111,11,11,11} & $A_6$\\
7.020 & 90 & 1 & \texttt{1111,11} & $D_5$\\
7.021 & 91 & 1 & \texttt{11,1111,11} & $E_6(a_3)$\\
7.022 & 94 & 7 & \texttt{.1111,11} & $A_4$\\
7.023 & 95 & 3 & \texttt{1.1111,11} & $A_3+A_2$\\
7.024 & 95 & 5 & \texttt{.11111,11} & $2A_2$\\
7.025 & 109 & 1 & \texttt{1111,111} & $D_5(a_1)+A_1$\\
7.026 & 111 & 1 & \texttt{11111,111} & $A_3+A_2+A_1$\\
7.027 & 119 & 1 & \texttt{111,11,1111} & $A_4+A_2$\\
7.028 & 122 & 1 & \texttt{111111} & $D_4$\\
7.029 & 123 & 1 & \texttt{11,111111} & $D_4(a_1)$\\
7.030 & 125 & 1 & \texttt{1111111} & $A_2+3A_1$\\
7.031 & 126 & 3 & \texttt{11.1111} & $D_4(a_1)$\\
7.032 & 126 & 4 & \texttt{1.11111} & $A_3$\\
7.033 & 126 & 5 & \texttt{.111111} & $A_2$\\
7.034 & 126 & 18 & \texttt{.222} & $D_5(a_1)$\\
7.035 & 127 & 2 & \texttt{phi1,63} & $1$\\
7.036 & 127 & 3 & \texttt{phi7,46} & $A_1$\\
7.037 & 127 & 5 & \texttt{phi15,28} & $A_2+A_1$\\
7.038 & 127 & 12 & \texttt{phi27,37} & $2A_1$\\
7.039 & 127 & 35 & \texttt{phi189,22} & $A_2+2A_1$\\
7.040 & 212 & 1 & \texttt{11,11,11,11} & $D_6$\\
7.041 & 213 & 1 & \texttt{1111,11,11} & $D_6(a_2)$\\
7.042 & 215 & 1 & \texttt{1111,11,11,11} & $A_5'$\\
7.043 & 221 & 1 & \texttt{111111,11} & $A_3+2A_1$\\
7.044 & 222 & 9 & \texttt{1.111,11,11} & $D_5(a_1)+A_1$\\
7.045 & 222 & 13 & \texttt{.1111,11,11} & $A_3+A_2$\\
7.046 & 223 & 5 & \texttt{11.1111,11} & $(A_3+A_1)'$\\
7.047 & 223 & 7 & \texttt{1.11111,11} & $A_2+2A_1$\\
7.048 & 223 & 9 & \texttt{.111111,11} & $3A_1'$\\
7.049 & 223 & 35 & \texttt{.222,11} & $A_4+A_1$\\
7.050 & 235 & 1 & \texttt{111,111,111} & $A_5+A_1$\\
7.051 & 239 & 1 & \texttt{111111,111} & $2A_2+A_1$\\
7.052 & 245 & 1 & \texttt{1111,1111} & $D_4+A_1$\\
7.053 & 247 & 1 & \texttt{1111,11,1111} & $A_3+A_2+A_1$\\
7.054 & 253 & 1 & \texttt{11111111} & $4A_1$\\
\end{longtable}
\endgroup


\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{lr r p{3.7cm} l}
\caption{Selected actual finite blocks in $E_8$. The mask defines $H$; $F$ is in the ordinary Springer convention.}\label{app:blocks-8}\\
\toprule
ID & Mask & Row & $F$ & Bound $B_F$\\\midrule
\endfirsthead
\toprule
ID & Mask & Row & $F$ & Bound $B_F$\\\midrule
\endhead
\bottomrule\endfoot
8.001 & 0 & 1 & \texttt{Id} & $E_8$\\
8.002 & 13 & 1 & \texttt{1111} & $E_7(a_1)$\\
8.003 & 15 & 1 & \texttt{11111} & $E_7(a_3)$\\
8.004 & 19 & 1 & \texttt{11,11,11} & $E_8(a_3)$\\
8.005 & 23 & 1 & \texttt{111,11,11} & $E_8(b_4)$\\
8.006 & 27 & 1 & \texttt{11,1111} & $E_8(b_5)$\\
8.007 & 30 & 3 & \texttt{1.111} & $E_8(b_5)$\\
8.008 & 30 & 4 & \texttt{.1111} & $E_6$\\
8.009 & 31 & 2 & \texttt{1.1111} & $E_6(a_1)$\\
8.010 & 31 & 3 & \texttt{.11111} & $D_5$\\
8.011 & 47 & 1 & \texttt{11111,11} & $E_6(a_1)+A_1$\\
8.012 & 55 & 1 & \texttt{111,11,111} & $E_8(b_5)$\\
8.013 & 61 & 1 & \texttt{111111} & $D_6(a_1)$\\
8.014 & 63 & 2 & \texttt{phi1,36} & $D_4$\\
8.015 & 63 & 5 & \texttt{phi6,25} & $D_5(a_1)$\\
8.016 & 63 & 8 & \texttt{phi15,17} & $D_6(a_1)$\\
8.017 & 83 & 1 & \texttt{11,11,11,11} & $E_8(a_4)$\\
8.018 & 87 & 1 & \texttt{111,11,11,11} & $E_8(a_5)$\\
8.019 & 91 & 1 & \texttt{11,1111,11} & $E_8(a_6)$\\
8.020 & 94 & 5 & \texttt{1.111,11} & $E_8(a_6)$\\
8.021 & 94 & 7 & \texttt{.1111,11} & $E_6(a_1)$\\
8.022 & 95 & 3 & \texttt{1.1111,11} & $E_7(a_4)$\\
8.023 & 95 & 5 & \texttt{.11111,11} & $E_6(a_3)$\\
8.024 & 109 & 1 & \texttt{1111,111} & $D_7(a_1)$\\
8.025 & 111 & 1 & \texttt{11111,111} & $D_5+A_2$\\
8.026 & 119 & 1 & \texttt{111,11,1111} & $E_8(b_6)$\\
8.027 & 123 & 1 & \texttt{11,111111} & $E_8(a_7)$\\
8.028 & 125 & 1 & \texttt{1111111} & $D_4+A_2$\\
8.029 & 126 & 3 & \texttt{11.1111} & $E_8(a_7)$\\
8.030 & 126 & 4 & \texttt{1.11111} & $E_6(a_3)$\\
8.031 & 126 & 5 & \texttt{.111111} & $A_4$\\
8.032 & 126 & 18 & \texttt{.222} & $E_7(a_3)$\\
8.033 & 127 & 2 & \texttt{phi1,63} & $A_2$\\
8.034 & 127 & 3 & \texttt{phi7,46} & $A_3$\\
8.035 & 127 & 5 & \texttt{phi15,28} & $D_5(a_1)$\\
8.036 & 127 & 12 & \texttt{phi27,37} & $D_4(a_1)$\\
8.037 & 127 & 35 & \texttt{phi189,22} & $D_5(a_1)+A_1$\\
8.038 & 175 & 1 & \texttt{11111,11,11} & $D_7(a_2)$\\
8.039 & 183 & 1 & \texttt{111,11,111,11} & $E_8(a_6)$\\
8.040 & 191 & 3 & \texttt{phi1,36,11} & $D_4(a_1)$\\
8.041 & 191 & 9 & \texttt{phi6,25,11} & $A_4+A_1$\\
8.042 & 191 & 15 & \texttt{phi15,17,11} & $E_8(a_7)$\\
8.043 & 222 & 7 & \texttt{1.111,111} & $E_8(b_6)$\\
8.044 & 222 & 10 & \texttt{.1111,111} & $A_6$\\
8.045 & 223 & 4 & \texttt{1.1111,111} & $E_8(a_7)$\\
8.046 & 223 & 7 & \texttt{.11111,111} & $A_4+A_2$\\
8.047 & 237 & 1 & \texttt{1111,1111} & $D_7(a_2)$\\
8.048 & 247 & 1 & \texttt{111,11,11111} & $A_6+A_1$\\
8.049 & 251 & 1 & \texttt{11,1111111} & $A_4+A_2+A_1$\\
8.050 & 253 & 1 & \texttt{11111111} & $D_4(a_1)+A_2$\\
8.051 & 254 & 2 & \texttt{11.11111} & $A_4+2A_1$\\
8.052 & 254 & 3 & \texttt{1.111111} & $A_3+A_2$\\
8.053 & 254 & 4 & \texttt{.1111111} & $2A_2$\\
8.054 & 255 & 2 & \texttt{phi1,120} & $1$\\
8.055 & 255 & 6 & \texttt{phi35,74} & $2A_1$\\
8.056 & 255 & 9 & \texttt{phi50,56} & $A_2+A_1$\\
8.057 & 255 & 16 & \texttt{phi210,52} & $A_2+A_1$\\
8.058 & 255 & 38 & \texttt{phi1050,34} & $D_4(a_1)+A_1$\\
8.059 & 255 & 44 & \texttt{phi1400,32} & $D_4(a_1)+A_1$\\
8.060 & 255 & 69 & \texttt{phi8,91} & $A_1$\\
8.061 & 255 & 82 & \texttt{phi560,47} & $A_2+2A_1$\\
8.062 & 338 & 1 & \texttt{11,11,11,11} & $E_7$\\
8.063 & 343 & 1 & \texttt{111,11,11,11,11} & $D_7$\\
8.064 & 346 & 1 & \texttt{1111,11,11} & $E_7(a_2)$\\
8.065 & 347 & 1 & \texttt{11,1111,11,11} & $D_7(a_1)$\\
8.066 & 350 & 9 & \texttt{1.111,11,11} & $D_7(a_1)$\\
8.067 & 350 & 13 & \texttt{.1111,11,11} & $E_7(a_4)$\\
8.068 & 351 & 5 & \texttt{1.1111,11,11} & $A_6$\\
8.069 & 351 & 9 & \texttt{.11111,11,11} & $A_5$\\
8.070 & 375 & 1 & \texttt{111,11,1111,11} & $A_7$\\
8.071 & 378 & 1 & \texttt{111111,11} & $D_5+A_1$\\
8.072 & 379 & 1 & \texttt{11,111111,11} & $E_7(a_5)$\\
8.073 & 382 & 5 & \texttt{11.1111,11} & $E_7(a_5)$\\
8.074 & 382 & 7 & \texttt{1.11111,11} & $D_5(a_1)+A_1$\\
8.075 & 382 & 9 & \texttt{.111111,11} & $A_3+A_2$\\
8.076 & 382 & 10 & \texttt{.111111,2} & $A_4$\\
8.077 & 382 & 35 & \texttt{.222,11} & $E_6(a_1)+A_1$\\
8.078 & 383 & 3 & \texttt{phi1,63,11} & $3A_1$\\
8.079 & 383 & 4 & \texttt{phi1,63,2} & $A_2$\\
8.080 & 383 & 5 & \texttt{phi7,46,11} & $A_2+2A_1$\\
8.081 & 383 & 6 & \texttt{phi7,46,2} & $A_3$\\
8.082 & 383 & 9 & \texttt{phi15,28,11} & $A_4+A_1$\\
8.083 & 383 & 17 & \texttt{phi21,36,11} & $D_4(a_1)$\\
8.084 & 383 & 23 & \texttt{phi27,37,11} & $A_3+A_1$\\
8.085 & 383 & 69 & \texttt{phi189,22,11} & $A_4+A_2$\\
8.086 & 437 & 1 & \texttt{111,111,111} & $E_6+A_1$\\
8.087 & 445 & 1 & \texttt{111111,111} & $E_6(a_3)+A_1$\\
8.088 & 447 & 4 & \texttt{phi1,36,111} & $2A_2+A_1$\\
8.089 & 447 & 13 & \texttt{phi6,25,111} & $D_4(a_1)+A_2$\\
8.090 & 447 & 14 & \texttt{phi6,25,21} & $A_4+A_1$\\
8.091 & 447 & 22 & \texttt{phi15,17,111} & $E_6(a_3)+A_1$\\
8.092 & 447 & 28 & \texttt{phi15,16,111} & $E_6(a_3)+A_1$\\
8.093 & 447 & 29 & \texttt{phi15,16,21} & $E_8(a_7)$\\
8.094 & 447 & 35 & \texttt{phi20,20,21} & $E_6(a_3)$\\
8.095 & 474 & 1 & \texttt{1111,1111} & $D_6$\\
8.096 & 475 & 1 & \texttt{11,1111,1111} & $D_5+A_2$\\
8.097 & 478 & 16 & \texttt{.1111,1111} & $D_6(a_2)$\\
8.098 & 479 & 1 & \texttt{11.111,1111} & $E_8(a_7)$\\
8.099 & 479 & 6 & \texttt{1.1111,1111} & $D_5(a_1)+A_2$\\
8.100 & 479 & 11 & \texttt{.11111,1111} & $2A_3$\\
8.101 & 479 & 13 & \texttt{.11111,22} & $A_5$\\
8.102 & 495 & 1 & \texttt{11111,11111} & $A_4+A_3$\\
8.103 & 503 & 1 & \texttt{111,11,111111} & $A_5+A_1$\\
8.104 & 503 & 23 & \texttt{21,11,111111} & $E_7(a_5)$\\
8.105 & 506 & 1 & \texttt{11111111} & $D_4+A_1$\\
8.106 & 507 & 1 & \texttt{11,11111111} & $A_3+A_2+A_1$\\
8.107 & 507 & 2 & \texttt{11,2111111} & $A_4+A_2+A_1$\\
8.108 & 509 & 1 & \texttt{111111111} & $2A_2+2A_1$\\
8.109 & 509 & 2 & \texttt{21111111} & $D_4(a_1)+A_2$\\
8.110 & 510 & 3 & \texttt{111.11111} & $A_3+A_2+A_1$\\
8.111 & 510 & 4 & \texttt{11.111111} & $A_3+2A_1$\\
8.112 & 510 & 5 & \texttt{1.1111111} & $A_2+3A_1$\\
8.113 & 510 & 6 & \texttt{.11111111} & $4A_1$\\
8.114 & 510 & 28 & \texttt{.22211} & $A_4+2A_1$\\
8.G & 255 & 14 & $\phi_{175,36}$ & $D_4(a_1)+A_1$\\
\end{longtable}
\endgroup


\subsection{All required local witnesses in type \texorpdfstring{$E_7$}{E7}}
\label{app:e7-witnesses}

For a local orbit in the following tables, the local system is
always trivial.  The Springer correspondence therefore determines
the local irreducible.
The row number identifies the same entry in the full ordinary
character array; gaps in those row numbers are the omitted
nontrivial-local-system entries.  Each displayed source satisfies
the positive trace and cut-intersection conditions of
(\ref{ex:finite-test}).

\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 1, $M=E_7$: all 45 trivial-local-system generators.}\label{app:witness-7-1}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $E_7$ & $E_7$ & 7.001\\
2 & $1$ & $1$ & 7.001\\
3 & $A_1$ & $A_1$ & 7.036\\
4 & $E_7(a_1)$ & $E_7(a_1)$ & 7.001\\
5 & $4A_1$ & $4A_1$ & 7.054\\
9 & $3A_1''$ & $3A_1''$ & 7.001\\
10 & $E_6$ & $E_6$ & 7.001\\
11 & $E_7(a_2)$ & $E_7(a_2)$ & 7.001\\
12 & $2A_1$ & $2A_1$ & 7.001\\
15 & $D_6$ & $D_6$ & 7.040\\
16 & $3A_1'$ & $3A_1'$ & 7.048\\
17 & $A_2$ & $A_2$ & 7.001\\
18 & $E_7(a_3)$ & $E_7(a_3)$ & 7.001\\
19 & $2A_2+A_1$ & $2A_2+A_1$ & 7.051\\
20 & $A_5+A_1$ & $A_5+A_1$ & 7.050\\
21 & $D_4+A_1$ & $D_4+A_1$ & 7.052\\
25 & $A_6$ & $A_6$ & 7.001\\
26 & $A_2+3A_1$ & $A_2+3A_1$ & 7.001\\
27 & $A_5''$ & $A_5''$ & 7.001\\
28 & $D_4$ & $D_4$ & 7.001\\
29 & $E_6(a_1)$ & $E_6(a_1)$ & 7.001\\
30 & $A_2+A_1$ & $A_2+A_1$ & 7.016\\
31 & $D_5+A_1$ & $D_5+A_1$ & 7.001\\
32 & $2A_2$ & $2A_2$ & 7.001\\
35 & $A_2+2A_1$ & $A_2+2A_1$ & 7.001\\
36 & $E_7(a_4)$ & $E_7(a_4)$ & 7.001\\
37 & $(A_3+A_1)''$ & $(A_3+A_1)''$ & 7.001\\
38 & $D_5$ & $D_5$ & 7.001\\
39 & $D_6(a_1)$ & $D_6(a_1)$ & 7.001\\
40 & $A_3$ & $A_3$ & 7.032\\
41 & $A_4+A_2$ & $A_4+A_2$ & 7.001\\
42 & $A_3+A_2+A_1$ & $A_3+A_2+A_1$ & 7.001\\
43 & $A_3+2A_1$ & $A_3+2A_1$ & 7.043\\
44 & $A_5'$ & $A_5'$ & 7.042\\
47 & $D_6(a_2)$ & $D_6(a_2)$ & 7.041\\
48 & $(A_3+A_1)'$ & $(A_3+A_1)'$ & 7.043\\
49 & $D_4(a_1)$ & $D_4(a_1)$ & 7.001\\
50 & $E_7(a_5)$ & $E_7(a_5)$ & 7.001\\
53 & $A_3+A_2$ & $A_3+A_2$ & 7.001\\
54 & $D_5(a_1)+A_1$ & $D_5(a_1)+A_1$ & 7.001\\
55 & $E_6(a_3)$ & $E_6(a_3)$ & 7.001\\
56 & $D_4(a_1)+A_1$ & $D_4(a_1)+A_1$ & 7.001\\
57 & $D_5(a_1)$ & $D_5(a_1)$ & 7.001\\
58 & $A_4$ & $A_4$ & 7.001\\
60 & $A_4+A_1$ & $A_4+A_1$ & 7.001\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 2, $M=E_7$: all 45 trivial-local-system generators.}\label{app:witness-7-2}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $E_7$ & $E_7$ & 7.001\\
2 & $1$ & $1$ & 7.001\\
3 & $A_1$ & $A_1$ & 7.036\\
4 & $E_7(a_1)$ & $E_7(a_1)$ & 7.001\\
5 & $4A_1$ & $4A_1$ & 7.054\\
9 & $3A_1''$ & $3A_1''$ & 7.001\\
10 & $E_6$ & $E_6$ & 7.001\\
11 & $E_7(a_2)$ & $E_7(a_2)$ & 7.001\\
12 & $2A_1$ & $2A_1$ & 7.001\\
15 & $D_6$ & $D_6$ & 7.040\\
16 & $3A_1'$ & $3A_1'$ & 7.048\\
17 & $A_2$ & $A_2$ & 7.001\\
18 & $E_7(a_3)$ & $E_7(a_3)$ & 7.001\\
19 & $2A_2+A_1$ & $2A_2+A_1$ & 7.051\\
20 & $A_5+A_1$ & $A_5+A_1$ & 7.050\\
21 & $D_4+A_1$ & $D_4+A_1$ & 7.052\\
25 & $A_6$ & $A_6$ & 7.001\\
26 & $A_2+3A_1$ & $A_2+3A_1$ & 7.001\\
27 & $A_5''$ & $A_5''$ & 7.001\\
28 & $D_4$ & $D_4$ & 7.001\\
29 & $E_6(a_1)$ & $E_6(a_1)$ & 7.001\\
30 & $A_2+A_1$ & $A_2+A_1$ & 7.016\\
31 & $D_5+A_1$ & $D_5+A_1$ & 7.001\\
32 & $2A_2$ & $2A_2$ & 7.001\\
35 & $A_2+2A_1$ & $A_2+2A_1$ & 7.001\\
36 & $E_7(a_4)$ & $E_7(a_4)$ & 7.001\\
37 & $(A_3+A_1)''$ & $(A_3+A_1)''$ & 7.001\\
38 & $D_5$ & $D_5$ & 7.001\\
39 & $D_6(a_1)$ & $D_6(a_1)$ & 7.001\\
40 & $A_3$ & $A_3$ & 7.032\\
41 & $A_4+A_2$ & $A_4+A_2$ & 7.001\\
42 & $A_3+A_2+A_1$ & $A_3+A_2+A_1$ & 7.001\\
43 & $A_3+2A_1$ & $A_3+2A_1$ & 7.043\\
44 & $A_5'$ & $A_5'$ & 7.042\\
47 & $D_6(a_2)$ & $D_6(a_2)$ & 7.041\\
48 & $(A_3+A_1)'$ & $(A_3+A_1)'$ & 7.043\\
49 & $D_4(a_1)$ & $D_4(a_1)$ & 7.001\\
50 & $E_7(a_5)$ & $E_7(a_5)$ & 7.001\\
53 & $A_3+A_2$ & $A_3+A_2$ & 7.001\\
54 & $D_5(a_1)+A_1$ & $D_5(a_1)+A_1$ & 7.001\\
55 & $E_6(a_3)$ & $E_6(a_3)$ & 7.001\\
56 & $D_4(a_1)+A_1$ & $D_4(a_1)+A_1$ & 7.001\\
57 & $D_5(a_1)$ & $D_5(a_1)$ & 7.001\\
58 & $A_4$ & $A_4$ & 7.001\\
60 & $A_4+A_1$ & $A_4+A_1$ & 7.001\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 3, $M=D_6+A_1$: all 62 trivial-local-system generators.}\label{app:witness-7-3}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $222222+,11$ & $3A_1'$ & 7.048\\
2 & $222222+,2$ & $A_2$ & 7.033\\
3 & $222222-,11$ & $3A_1''$ & 7.015\\
4 & $222222-,2$ & $4A_1$ & 7.054\\
5 & $22221111,11$ & $2A_1$ & 7.038\\
6 & $22221111,2$ & $3A_1'$ & 7.048\\
7 & $2211111111,11$ & $A_1$ & 7.036\\
8 & $2211111111,2$ & $2A_1$ & 7.038\\
9 & $111111111111,11$ & $1$ & 7.035\\
10 & $111111111111,2$ & $A_1$ & 7.036\\
15 & $332211,11$ & $A_2+A_1$ & 7.016\\
16 & $332211,2$ & $A_2+2A_1$ & 7.039\\
17 & $33111111,11$ & $A_2$ & 7.033\\
18 & $33111111,2$ & $A_2+A_1$ & 7.016\\
19 & $3111111111,11$ & $2A_1$ & 7.038\\
20 & $3111111111,2$ & $3A_1''$ & 7.015\\
21 & $3333,11$ & $2A_2$ & 7.024\\
22 & $3333,2$ & $2A_2+A_1$ & 7.051\\
23 & $4422+,11$ & $(A_3+A_1)'$ & 7.046\\
24 & $4422+,2$ & $D_4(a_1)$ & 7.029\\
25 & $4422-,11$ & $(A_3+A_1)''$ & 7.010\\
26 & $4422-,2$ & $A_3+2A_1$ & 7.043\\
27 & $333111,11$ & $A_2+2A_1$ & 7.039\\
28 & $333111,2$ & $A_2+3A_1$ & 7.030\\
29 & $441111,11$ & $A_3$ & 7.032\\
30 & $441111,2$ & $(A_3+A_1)'$ & 7.046\\
31 & $32211111,11$ & $3A_1'$ & 7.048\\
32 & $32211111,2$ & $4A_1$ & 7.054\\
33 & $4431,11$ & $A_3+2A_1$ & 7.043\\
34 & $4431,2$ & $D_4(a_1)+A_1$ & 7.014\\
35 & $322221,11$ & $4A_1$ & 7.054\\
36 & $322221,2$ & $A_2+A_1$ & 7.037\\
39 & $5322,11$ & $D_4(a_1)+A_1$ & 7.014\\
40 & $5322,2$ & $A_3+A_2$ & 7.023\\
41 & $531111,11$ & $D_4(a_1)$ & 7.029\\
42 & $531111,2$ & $D_4(a_1)+A_1$ & 7.014\\
43 & $51111111,11$ & $A_3$ & 7.032\\
44 & $51111111,2$ & $(A_3+A_1)''$ & 7.010\\
47 & $5331,11$ & $A_3+A_2$ & 7.023\\
48 & $5331,2$ & $A_3+A_2+A_1$ & 7.026\\
49 & $5511,11$ & $A_4$ & 7.009\\
50 & $5511,2$ & $A_4+A_1$ & 7.011\\
51 & $522111,11$ & $(A_3+A_1)'$ & 7.046\\
52 & $522111,2$ & $A_3+2A_1$ & 7.043\\
53 & $66+,11$ & $A_5'$ & 7.042\\
54 & $66+,2$ & $E_6(a_3)$ & 7.021\\
55 & $66-,11$ & $A_5''$ & 7.008\\
56 & $66-,2$ & $A_5+A_1$ & 7.050\\
61 & $7311,11$ & $D_5(a_1)$ & 7.003\\
62 & $7311,2$ & $D_5(a_1)+A_1$ & 7.025\\
63 & $711111,11$ & $D_4$ & 7.028\\
64 & $711111,2$ & $D_4+A_1$ & 7.052\\
65 & $75,11$ & $D_6(a_2)$ & 7.041\\
66 & $75,2$ & $E_7(a_5)$ & 7.006\\
67 & $7221,11$ & $D_4+A_1$ & 7.052\\
68 & $7221,2$ & $D_5(a_1)$ & 7.034\\
69 & $93,11$ & $D_6(a_1)$ & 7.002\\
70 & $93,2$ & $E_7(a_4)$ & 7.005\\
71 & $9111,11$ & $D_5$ & 7.020\\
72 & $9111,2$ & $D_5+A_1$ & 7.012\\
73 & $(11,1),11$ & $D_6$ & 7.040\\
74 & $(11,1),2$ & $E_7(a_3)$ & 7.004\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 4, $M=D_6+A_1$: all 62 trivial-local-system generators.}\label{app:witness-7-4}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $222222+,11$ & $3A_1''$ & 7.015\\
2 & $222222+,2$ & $4A_1$ & 7.054\\
3 & $222222-,11$ & $3A_1'$ & 7.048\\
4 & $222222-,2$ & $A_2$ & 7.033\\
5 & $22221111,11$ & $2A_1$ & 7.038\\
6 & $22221111,2$ & $3A_1'$ & 7.048\\
7 & $2211111111,11$ & $A_1$ & 7.036\\
8 & $2211111111,2$ & $2A_1$ & 7.038\\
9 & $111111111111,11$ & $1$ & 7.035\\
10 & $111111111111,2$ & $A_1$ & 7.036\\
15 & $332211,11$ & $A_2+A_1$ & 7.016\\
16 & $332211,2$ & $A_2+2A_1$ & 7.039\\
17 & $33111111,11$ & $A_2$ & 7.033\\
18 & $33111111,2$ & $A_2+A_1$ & 7.016\\
19 & $3111111111,11$ & $2A_1$ & 7.038\\
20 & $3111111111,2$ & $3A_1''$ & 7.015\\
21 & $3333,11$ & $2A_2$ & 7.024\\
22 & $3333,2$ & $2A_2+A_1$ & 7.051\\
23 & $4422+,11$ & $(A_3+A_1)''$ & 7.010\\
24 & $4422+,2$ & $A_3+2A_1$ & 7.043\\
25 & $4422-,11$ & $(A_3+A_1)'$ & 7.046\\
26 & $4422-,2$ & $D_4(a_1)$ & 7.029\\
27 & $333111,11$ & $A_2+2A_1$ & 7.039\\
28 & $333111,2$ & $A_2+3A_1$ & 7.030\\
29 & $441111,11$ & $A_3$ & 7.032\\
30 & $441111,2$ & $(A_3+A_1)'$ & 7.046\\
31 & $32211111,11$ & $3A_1'$ & 7.048\\
32 & $32211111,2$ & $4A_1$ & 7.054\\
33 & $4431,11$ & $A_3+2A_1$ & 7.043\\
34 & $4431,2$ & $D_4(a_1)+A_1$ & 7.014\\
35 & $322221,11$ & $4A_1$ & 7.054\\
36 & $322221,2$ & $A_2+A_1$ & 7.037\\
39 & $5322,11$ & $D_4(a_1)+A_1$ & 7.014\\
40 & $5322,2$ & $A_3+A_2$ & 7.023\\
41 & $531111,11$ & $D_4(a_1)$ & 7.029\\
42 & $531111,2$ & $D_4(a_1)+A_1$ & 7.014\\
43 & $51111111,11$ & $A_3$ & 7.032\\
44 & $51111111,2$ & $(A_3+A_1)''$ & 7.010\\
47 & $5331,11$ & $A_3+A_2$ & 7.023\\
48 & $5331,2$ & $A_3+A_2+A_1$ & 7.026\\
49 & $5511,11$ & $A_4$ & 7.009\\
50 & $5511,2$ & $A_4+A_1$ & 7.011\\
51 & $522111,11$ & $(A_3+A_1)'$ & 7.046\\
52 & $522111,2$ & $A_3+2A_1$ & 7.043\\
53 & $66+,11$ & $A_5''$ & 7.008\\
54 & $66+,2$ & $A_5+A_1$ & 7.050\\
55 & $66-,11$ & $A_5'$ & 7.042\\
56 & $66-,2$ & $E_6(a_3)$ & 7.021\\
61 & $7311,11$ & $D_5(a_1)$ & 7.003\\
62 & $7311,2$ & $D_5(a_1)+A_1$ & 7.025\\
63 & $711111,11$ & $D_4$ & 7.028\\
64 & $711111,2$ & $D_4+A_1$ & 7.052\\
65 & $75,11$ & $D_6(a_2)$ & 7.041\\
66 & $75,2$ & $E_7(a_5)$ & 7.006\\
67 & $7221,11$ & $D_4+A_1$ & 7.052\\
68 & $7221,2$ & $D_5(a_1)$ & 7.034\\
69 & $93,11$ & $D_6(a_1)$ & 7.002\\
70 & $93,2$ & $E_7(a_4)$ & 7.005\\
71 & $9111,11$ & $D_5$ & 7.020\\
72 & $9111,2$ & $D_5+A_1$ & 7.012\\
73 & $(11,1),11$ & $D_6$ & 7.040\\
74 & $(11,1),2$ & $E_7(a_3)$ & 7.004\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 5, $M=A_5+A_2$: all 33 trivial-local-system generators.}\label{app:witness-7-5}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $111,111111$ & $1$ & 7.035\\
2 & $111,21111$ & $A_1$ & 7.036\\
3 & $111,2211$ & $2A_1$ & 7.038\\
4 & $111,222$ & $3A_1''$ & 7.015\\
5 & $111,3111$ & $A_2$ & 7.033\\
6 & $111,321$ & $A_2+A_1$ & 7.016\\
7 & $111,33$ & $2A_2$ & 7.024\\
8 & $111,411$ & $A_3$ & 7.032\\
9 & $111,42$ & $(A_3+A_1)''$ & 7.010\\
10 & $111,51$ & $A_4$ & 7.009\\
11 & $111,6$ & $A_5''$ & 7.008\\
12 & $21,111111$ & $A_1$ & 7.036\\
13 & $21,21111$ & $2A_1$ & 7.038\\
14 & $21,2211$ & $3A_1'$ & 7.048\\
15 & $21,222$ & $4A_1$ & 7.054\\
16 & $21,3111$ & $A_2+A_1$ & 7.016\\
17 & $21,321$ & $A_2+2A_1$ & 7.039\\
18 & $21,33$ & $2A_2+A_1$ & 7.051\\
19 & $21,411$ & $(A_3+A_1)'$ & 7.046\\
20 & $21,42$ & $A_3+2A_1$ & 7.043\\
21 & $21,51$ & $A_4+A_1$ & 7.011\\
22 & $21,6$ & $A_5+A_1$ & 7.050\\
23 & $3,111111$ & $A_2$ & 7.033\\
24 & $3,21111$ & $A_2+A_1$ & 7.016\\
25 & $3,2211$ & $A_2+2A_1$ & 7.039\\
26 & $3,222$ & $A_2+3A_1$ & 7.030\\
27 & $3,3111$ & $2A_2$ & 7.024\\
28 & $3,321$ & $2A_2+A_1$ & 7.051\\
29 & $3,33$ & $D_4(a_1)$ & 7.029\\
30 & $3,411$ & $A_3+A_2$ & 7.023\\
31 & $3,42$ & $A_3+A_2+A_1$ & 7.026\\
32 & $3,51$ & $A_4+A_2$ & 7.027\\
33 & $3,6$ & $E_7(a_5)$ & 7.013\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 6, $M=2A_3+A_1$: all 50 trivial-local-system generators.}\label{app:witness-7-6}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $1111,11,1111$ & $1$ & 7.035\\
2 & $1111,11,211$ & $A_1$ & 7.036\\
3 & $1111,11,22$ & $2A_1$ & 7.038\\
4 & $1111,11,31$ & $A_2$ & 7.033\\
5 & $1111,11,4$ & $A_3$ & 7.032\\
6 & $1111,2,1111$ & $A_1$ & 7.036\\
7 & $1111,2,211$ & $2A_1$ & 7.038\\
8 & $1111,2,22$ & $3A_1''$ & 7.015\\
9 & $1111,2,31$ & $A_2+A_1$ & 7.016\\
10 & $1111,2,4$ & $(A_3+A_1)''$ & 7.010\\
11 & $211,11,1111$ & $A_1$ & 7.036\\
12 & $211,11,211$ & $2A_1$ & 7.038\\
13 & $211,11,22$ & $3A_1'$ & 7.048\\
14 & $211,11,31$ & $A_2+A_1$ & 7.016\\
15 & $211,11,4$ & $(A_3+A_1)'$ & 7.046\\
16 & $211,2,1111$ & $2A_1$ & 7.038\\
17 & $211,2,211$ & $3A_1'$ & 7.048\\
18 & $211,2,22$ & $4A_1$ & 7.054\\
19 & $211,2,31$ & $A_2+2A_1$ & 7.039\\
20 & $211,2,4$ & $A_3+2A_1$ & 7.043\\
21 & $22,11,1111$ & $2A_1$ & 7.038\\
22 & $22,11,211$ & $3A_1'$ & 7.048\\
23 & $22,11,22$ & $A_2$ & 7.033\\
24 & $22,11,31$ & $A_2+2A_1$ & 7.039\\
25 & $22,11,4$ & $D_4(a_1)$ & 7.029\\
26 & $22,2,1111$ & $3A_1''$ & 7.015\\
27 & $22,2,211$ & $4A_1$ & 7.054\\
28 & $22,2,22$ & $A_2+A_1$ & 7.037\\
29 & $22,2,31$ & $A_2+3A_1$ & 7.030\\
30 & $22,2,4$ & $D_4(a_1)+A_1$ & 7.014\\
31 & $31,11,1111$ & $A_2$ & 7.033\\
32 & $31,11,211$ & $A_2+A_1$ & 7.016\\
33 & $31,11,22$ & $A_2+2A_1$ & 7.039\\
34 & $31,11,31$ & $2A_2$ & 7.024\\
35 & $31,11,4$ & $A_3+A_2$ & 7.023\\
36 & $31,2,1111$ & $A_2+A_1$ & 7.016\\
37 & $31,2,211$ & $A_2+2A_1$ & 7.039\\
38 & $31,2,22$ & $A_2+3A_1$ & 7.030\\
39 & $31,2,31$ & $2A_2+A_1$ & 7.051\\
40 & $31,2,4$ & $A_3+A_2+A_1$ & 7.026\\
41 & $4,11,1111$ & $A_3$ & 7.032\\
42 & $4,11,211$ & $(A_3+A_1)'$ & 7.046\\
43 & $4,11,22$ & $D_4(a_1)$ & 7.029\\
44 & $4,11,31$ & $A_3+A_2$ & 7.023\\
45 & $4,11,4$ & $A_4$ & 7.022\\
46 & $4,2,1111$ & $(A_3+A_1)''$ & 7.010\\
47 & $4,2,211$ & $A_3+2A_1$ & 7.043\\
48 & $4,2,22$ & $D_4(a_1)+A_1$ & 7.014\\
49 & $4,2,31$ & $A_3+A_2+A_1$ & 7.026\\
50 & $4,2,4$ & $A_4+A_1$ & 7.049\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 7, $M=A_7$: all 22 trivial-local-system generators.}\label{app:witness-7-7}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $11111111$ & $1$ & 7.035\\
2 & $2111111$ & $A_1$ & 7.036\\
3 & $221111$ & $2A_1$ & 7.038\\
4 & $22211$ & $3A_1'$ & 7.048\\
5 & $2222$ & $A_2$ & 7.033\\
6 & $311111$ & $A_2$ & 7.033\\
7 & $32111$ & $A_2+A_1$ & 7.016\\
8 & $3221$ & $A_2+2A_1$ & 7.039\\
9 & $3311$ & $2A_2$ & 7.024\\
10 & $332$ & $2A_2+A_1$ & 7.051\\
11 & $41111$ & $A_3$ & 7.032\\
12 & $4211$ & $(A_3+A_1)'$ & 7.046\\
13 & $422$ & $D_4(a_1)$ & 7.029\\
14 & $431$ & $A_3+A_2$ & 7.023\\
15 & $44$ & $A_4$ & 7.022\\
16 & $5111$ & $A_4$ & 7.009\\
17 & $521$ & $A_4+A_1$ & 7.011\\
18 & $53$ & $A_4+A_2$ & 7.027\\
19 & $611$ & $A_5'$ & 7.042\\
20 & $62$ & $E_6(a_3)$ & 7.021\\
21 & $71$ & $A_6$ & 7.019\\
22 & $8$ & $E_6(a_1)$ & 7.018\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_7$, vertex 8, $M=A_5+A_2$: all 33 trivial-local-system generators.}\label{app:witness-7-8}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $111111,111$ & $1$ & 7.035\\
2 & $111111,21$ & $A_1$ & 7.036\\
3 & $111111,3$ & $A_2$ & 7.033\\
4 & $21111,111$ & $A_1$ & 7.036\\
5 & $21111,21$ & $2A_1$ & 7.038\\
6 & $21111,3$ & $A_2+A_1$ & 7.016\\
7 & $2211,111$ & $2A_1$ & 7.038\\
8 & $2211,21$ & $3A_1'$ & 7.048\\
9 & $2211,3$ & $A_2+2A_1$ & 7.039\\
10 & $222,111$ & $3A_1''$ & 7.015\\
11 & $222,21$ & $4A_1$ & 7.054\\
12 & $222,3$ & $A_2+3A_1$ & 7.030\\
13 & $3111,111$ & $A_2$ & 7.033\\
14 & $3111,21$ & $A_2+A_1$ & 7.016\\
15 & $3111,3$ & $2A_2$ & 7.024\\
16 & $321,111$ & $A_2+A_1$ & 7.016\\
17 & $321,21$ & $A_2+2A_1$ & 7.039\\
18 & $321,3$ & $2A_2+A_1$ & 7.051\\
19 & $33,111$ & $2A_2$ & 7.024\\
20 & $33,21$ & $2A_2+A_1$ & 7.051\\
21 & $33,3$ & $D_4(a_1)$ & 7.029\\
22 & $411,111$ & $A_3$ & 7.032\\
23 & $411,21$ & $(A_3+A_1)'$ & 7.046\\
24 & $411,3$ & $A_3+A_2$ & 7.023\\
25 & $42,111$ & $(A_3+A_1)''$ & 7.010\\
26 & $42,21$ & $A_3+2A_1$ & 7.043\\
27 & $42,3$ & $A_3+A_2+A_1$ & 7.026\\
28 & $51,111$ & $A_4$ & 7.009\\
29 & $51,21$ & $A_4+A_1$ & 7.011\\
30 & $51,3$ & $A_4+A_2$ & 7.027\\
31 & $6,111$ & $A_5''$ & 7.008\\
32 & $6,21$ & $A_5+A_1$ & 7.050\\
33 & $6,3$ & $E_7(a_5)$ & 7.013\\
\end{longtable}
\endgroup


\subsection{All required local witnesses in type \texorpdfstring{$E_8$}{E8}}
\label{app:e8-witnesses}

The conventions are the same as for $E_7$.  In particular the two
entries with source $8.\mathrm G$ are the two explicit
multiplicity-one restrictions in Lemma~\ref{ex:last-two}.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 1, $M=E_8$: all 70 trivial-local-system generators.}\label{app:witness-8-1}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $E_8$ & $E_8$ & 8.001\\
2 & $1$ & $1$ & 8.001\\
5 & $E_8(a_2)$ & $E_8(a_2)$ & 8.001\\
6 & $2A_1$ & $2A_1$ & 8.055\\
9 & $4A_1$ & $4A_1$ & 8.113\\
10 & $E_7$ & $E_7$ & 8.062\\
11 & $3A_1$ & $3A_1$ & 8.078\\
14 & $2A_2+2A_1$ & $2A_2+2A_1$ & 8.108\\
15 & $E_8(a_4)$ & $E_8(a_4)$ & 8.001\\
16 & $A_2+A_1$ & $A_2+A_1$ & 8.057\\
17 & $A_4+A_3$ & $A_4+A_3$ & 8.102\\
22 & $E_6$ & $E_6$ & 8.001\\
23 & $D_4$ & $D_4$ & 8.001\\
24 & $E_7(a_1)$ & $E_7(a_1)$ & 8.001\\
25 & $A_3$ & $A_3$ & 8.034\\
28 & $D_4+A_1$ & $D_4+A_1$ & 8.105\\
29 & $E_8(a_5)$ & $E_8(a_5)$ & 8.001\\
30 & $2A_2$ & $2A_2$ & 8.001\\
33 & $2A_3$ & $2A_3$ & 8.100\\
35 & $D_6$ & $D_6$ & 8.095\\
38 & $A_3+2A_1$ & $A_3+2A_1$ & 8.111\\
39 & $D_5$ & $D_5$ & 8.001\\
40 & $E_7(a_2)$ & $E_7(a_2)$ & 8.064\\
41 & $A_3+A_1$ & $A_3+A_1$ & 8.084\\
43 & $E_8(a_6)$ & $E_8(a_6)$ & 8.001\\
44 & $D_4(a_1)+A_1$ & $D_4(a_1)+A_1$ & 8.059\\
47 & $E_6(a_3)+A_1$ & $E_6(a_3)+A_1$ & 8.087\\
50 & $D_6(a_2)$ & $D_6(a_2)$ & 8.097\\
51 & $E_8(b_6)$ & $E_8(b_6)$ & 8.001\\
52 & $D_4(a_1)+A_2$ & $D_4(a_1)+A_2$ & 8.001\\
53 & $E_8(a_7)$ & $E_8(a_7)$ & 8.001\\
54 & $E_7(a_3)$ & $E_7(a_3)$ & 8.001\\
55 & $A_4$ & $A_4$ & 8.001\\
57 & $A_6+A_1$ & $A_6+A_1$ & 8.001\\
58 & $A_4+A_2+A_1$ & $A_4+A_2+A_1$ & 8.001\\
60 & $D_5+A_1$ & $D_5+A_1$ & 8.071\\
61 & $A_5$ & $A_5$ & 8.069\\
63 & $A_4+A_1$ & $A_4+A_1$ & 8.015\\
64 & $D_7(a_2)$ & $D_7(a_2)$ & 8.001\\
65 & $A_4+2A_1$ & $A_4+2A_1$ & 8.051\\
66 & $E_7(a_4)$ & $E_7(a_4)$ & 8.001\\
67 & $D_5(a_1)+A_1$ & $D_5(a_1)+A_1$ & 8.001\\
68 & $E_8(a_1)$ & $E_8(a_1)$ & 8.001\\
69 & $A_1$ & $A_1$ & 8.060\\
72 & $E_8(a_3)$ & $E_8(a_3)$ & 8.001\\
73 & $A_2$ & $A_2$ & 8.001\\
77 & $D_7$ & $D_7$ & 8.063\\
78 & $A_2+3A_1$ & $A_2+3A_1$ & 8.112\\
79 & $E_6+A_1$ & $E_6+A_1$ & 8.086\\
80 & $2A_2+A_1$ & $2A_2+A_1$ & 8.088\\
81 & $E_8(b_4)$ & $E_8(b_4)$ & 8.001\\
82 & $A_2+2A_1$ & $A_2+2A_1$ & 8.061\\
83 & $D_5(a_1)+A_2$ & $D_5(a_1)+A_2$ & 8.099\\
88 & $A_5+A_1$ & $A_5+A_1$ & 8.103\\
91 & $A_7$ & $A_7$ & 8.070\\
92 & $A_3+A_2+A_1$ & $A_3+A_2+A_1$ & 8.105\\
93 & $E_8(b_5)$ & $E_8(b_5)$ & 8.001\\
94 & $D_4(a_1)$ & $D_4(a_1)$ & 8.001\\
97 & $E_6(a_1)$ & $E_6(a_1)$ & 8.001\\
98 & $D_5(a_1)$ & $D_5(a_1)$ & 8.015\\
100 & $D_7(a_1)$ & $D_7(a_1)$ & 8.001\\
101 & $A_3+A_2$ & $A_3+A_2$ & 8.001\\
104 & $E_7(a_5)$ & $E_7(a_5)$ & 8.071\\
105 & $E_6(a_1)+A_1$ & $E_6(a_1)+A_1$ & 8.001\\
107 & $A_6$ & $A_6$ & 8.001\\
108 & $D_4+A_2$ & $D_4+A_2$ & 8.001\\
109 & $D_5+A_2$ & $D_5+A_2$ & 8.001\\
110 & $A_4+A_2$ & $A_4+A_2$ & 8.001\\
111 & $D_6(a_1)$ & $D_6(a_1)$ & 8.001\\
112 & $E_6(a_3)$ & $E_6(a_3)$ & 8.001\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 2, $M=D_8$: all 75 trivial-local-system generators.}\label{app:witness-8-2}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $22222222-$ & $4A_1$ & 8.113\\
2 & $22222222+$ & $A_2$ & 8.033\\
3 & $2222221111$ & $3A_1$ & 8.078\\
4 & $222211111111$ & $2A_1$ & 8.055\\
5 & $22111111111111$ & $A_1$ & 8.060\\
6 & $1111111111111111$ & $1$ & 8.054\\
10 & $33222211$ & $A_2+2A_1$ & 8.061\\
11 & $3322111111$ & $A_2+A_1$ & 8.057\\
12 & $331111111111$ & $A_2$ & 8.033\\
13 & $31111111111111$ & $2A_1$ & 8.055\\
15 & $333322$ & $2A_2+A_1$ & 8.088\\
16 & $442222-$ & $A_3+2A_1$ & 8.111\\
17 & $442222+$ & $D_4(a_1)$ & 8.036\\
18 & $33331111$ & $2A_2$ & 8.053\\
19 & $44221111$ & $A_3+A_1$ & 8.084\\
20 & $3331111111$ & $A_2+2A_1$ & 8.061\\
21 & $4411111111$ & $A_3$ & 8.034\\
22 & $322111111111$ & $3A_1$ & 8.078\\
24 & $333331$ & $2A_2+2A_1$ & 8.108\\
25 & $443311$ & $A_3+A_2$ & 8.052\\
26 & $33322111$ & $A_2+3A_1$ & 8.112\\
27 & $44311111$ & $A_3+2A_1$ & 8.111\\
28 & $3222211111$ & $4A_1$ & 8.113\\
29 & $4444-$ & $2A_3$ & 8.100\\
30 & $4444+$ & $A_4$ & 8.031\\
31 & $443221$ & $D_4(a_1)+A_1$ & 8.058\\
32 & $32222221$ & $A_2+A_1$ & 8.056\\
35 & $532222$ & $A_3+A_2$ & 8.052\\
36 & $53221111$ & $D_4(a_1)+A_1$ & 8.059\\
37 & $5311111111$ & $D_4(a_1)$ & 8.036\\
38 & $511111111111$ & $A_3$ & 8.034\\
42 & $533311$ & $D_4(a_1)+A_2$ & 8.050\\
43 & $552211$ & $A_4+A_1$ & 8.041\\
44 & $53311111$ & $A_3+A_2$ & 8.052\\
45 & $55111111$ & $A_4$ & 8.031\\
46 & $5221111111$ & $A_3+A_1$ & 8.084\\
48 & $5533$ & $A_4+A_2$ & 8.046\\
49 & $533221$ & $A_3+A_2+A_1$ & 8.110\\
51 & $553111$ & $A_4+2A_1$ & 8.051\\
52 & $52222111$ & $A_3+2A_1$ & 8.111\\
53 & $5443$ & $A_4+2A_1$ & 8.114\\
54 & $6622-$ & $A_5+A_1$ & 8.103\\
55 & $6622+$ & $E_6(a_3)$ & 8.023\\
56 & $544111$ & $2A_3$ & 8.100\\
57 & $661111$ & $A_5$ & 8.069\\
59 & $5551$ & $A_4+A_3$ & 8.102\\
60 & $6631$ & $E_6(a_3)+A_1$ & 8.087\\
64 & $732211$ & $D_5(a_1)+A_1$ & 8.037\\
65 & $73111111$ & $D_5(a_1)$ & 8.015\\
66 & $7111111111$ & $D_4$ & 8.014\\
68 & $7333$ & $D_5(a_1)+A_2$ & 8.099\\
69 & $7522$ & $E_7(a_5)$ & 8.072\\
70 & $733111$ & $D_4+A_2$ & 8.028\\
71 & $751111$ & $D_6(a_2)$ & 8.097\\
72 & $72211111$ & $D_4+A_1$ & 8.105\\
74 & $7531$ & $E_8(a_7)$ & 8.027\\
75 & $722221$ & $D_5(a_1)$ & 8.035\\
77 & $7441$ & $D_6(a_2)$ & 8.097\\
78 & $7711$ & $A_6$ & 8.044\\
80 & $88-$ & $A_7$ & 8.070\\
81 & $88+$ & $E_6(a_1)$ & 8.021\\
84 & $9322$ & $E_7(a_4)$ & 8.022\\
85 & $931111$ & $D_6(a_1)$ & 8.013\\
86 & $91111111$ & $D_5$ & 8.010\\
88 & $9331$ & $D_5+A_2$ & 8.025\\
89 & $9511$ & $D_7(a_2)$ & 8.038\\
90 & $922111$ & $D_5+A_1$ & 8.071\\
91 & $97$ & $E_8(b_6)$ & 8.026\\
94 & $(11,3,1,1)$ & $D_7(a_1)$ & 8.024\\
95 & $(11,1,1,1,1,1)$ & $D_6$ & 8.095\\
96 & $(11,5)$ & $E_8(a_6)$ & 8.019\\
97 & $(11,2,2,1)$ & $E_7(a_3)$ & 8.032\\
98 & $(13,3)$ & $E_8(a_5)$ & 8.018\\
99 & $(13,1,1,1)$ & $D_7$ & 8.063\\
100 & $(15,1)$ & $E_8(a_4)$ & 8.017\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 3, $M=E_7+A_1$: all 90 trivial-local-system generators.}\label{app:witness-8-3}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $E_7,11$ & $E_7$ & 8.062\\
2 & $E_7,2$ & $E_8(a_3)$ & 8.004\\
3 & $1,11$ & $1$ & 8.054\\
4 & $1,2$ & $A_1$ & 8.060\\
5 & $A_1,11$ & $A_1$ & 8.060\\
6 & $A_1,2$ & $2A_1$ & 8.055\\
7 & $E_7(a_1),11$ & $E_7(a_1)$ & 8.002\\
8 & $E_7(a_1),2$ & $E_8(b_4)$ & 8.005\\
9 & $4A_1,11$ & $4A_1$ & 8.113\\
10 & $4A_1,2$ & $A_2+A_1$ & 8.056\\
17 & $3A_1'',11$ & $3A_1$ & 8.078\\
18 & $3A_1'',2$ & $A_2$ & 8.033\\
19 & $E_6,11$ & $E_6$ & 8.008\\
20 & $E_6,2$ & $E_6+A_1$ & 8.086\\
21 & $E_7(a_2),11$ & $E_7(a_2)$ & 8.064\\
22 & $E_7(a_2),2$ & $E_8(b_5)$ & 8.006\\
23 & $2A_1,11$ & $2A_1$ & 8.055\\
24 & $2A_1,2$ & $3A_1$ & 8.078\\
29 & $D_6,11$ & $D_6$ & 8.095\\
30 & $D_6,2$ & $E_7(a_3)$ & 8.032\\
31 & $3A_1',11$ & $3A_1$ & 8.078\\
32 & $3A_1',2$ & $4A_1$ & 8.113\\
33 & $A_2,11$ & $A_2$ & 8.033\\
34 & $A_2,2$ & $A_2+A_1$ & 8.057\\
35 & $E_7(a_3),11$ & $E_7(a_3)$ & 8.003\\
36 & $E_7(a_3),2$ & $D_7(a_1)$ & 8.024\\
37 & $2A_2+A_1,11$ & $2A_2+A_1$ & 8.088\\
38 & $2A_2+A_1,2$ & $2A_2+2A_1$ & 8.108\\
39 & $A_5+A_1,11$ & $A_5+A_1$ & 8.103\\
40 & $A_5+A_1,2$ & $E_6(a_3)+A_1$ & 8.087\\
41 & $D_4+A_1,11$ & $D_4+A_1$ & 8.105\\
42 & $D_4+A_1,2$ & $D_5(a_1)$ & 8.035\\
49 & $A_6,11$ & $A_6$ & 8.044\\
50 & $A_6,2$ & $A_6+A_1$ & 8.048\\
51 & $A_2+3A_1,11$ & $A_2+3A_1$ & 8.112\\
52 & $A_2+3A_1,2$ & $2A_2$ & 8.053\\
53 & $A_5'',11$ & $A_5$ & 8.069\\
54 & $A_5'',2$ & $E_6(a_3)$ & 8.023\\
55 & $D_4,11$ & $D_4$ & 8.014\\
56 & $D_4,2$ & $D_4+A_1$ & 8.105\\
57 & $E_6(a_1),11$ & $E_6(a_1)$ & 8.009\\
58 & $E_6(a_1),2$ & $E_6(a_1)+A_1$ & 8.011\\
59 & $A_2+A_1,11$ & $A_2+A_1$ & 8.057\\
60 & $A_2+A_1,2$ & $A_2+2A_1$ & 8.061\\
61 & $D_5+A_1,11$ & $D_5+A_1$ & 8.071\\
62 & $D_5+A_1,2$ & $D_6(a_1)$ & 8.013\\
63 & $2A_2,11$ & $2A_2$ & 8.053\\
64 & $2A_2,2$ & $2A_2+A_1$ & 8.088\\
69 & $A_2+2A_1,11$ & $A_2+2A_1$ & 8.061\\
70 & $A_2+2A_1,2$ & $A_2+3A_1$ & 8.112\\
71 & $E_7(a_4),11$ & $E_7(a_4)$ & 8.022\\
72 & $E_7(a_4),2$ & $D_5+A_2$ & 8.025\\
73 & $(A_3+A_1)'',11$ & $A_3+A_1$ & 8.084\\
74 & $(A_3+A_1)'',2$ & $D_4(a_1)$ & 8.036\\
75 & $D_5,11$ & $D_5$ & 8.010\\
76 & $D_5,2$ & $D_5+A_1$ & 8.071\\
77 & $D_6(a_1),11$ & $D_6(a_1)$ & 8.013\\
78 & $D_6(a_1),2$ & $E_7(a_4)$ & 8.022\\
79 & $A_3,11$ & $A_3$ & 8.034\\
80 & $A_3,2$ & $A_3+A_1$ & 8.084\\
81 & $A_4+A_2,11$ & $A_4+A_2$ & 8.046\\
82 & $A_4+A_2,2$ & $A_4+A_2+A_1$ & 8.049\\
83 & $A_3+A_2+A_1,11$ & $A_3+A_2+A_1$ & 8.106\\
84 & $A_3+A_2+A_1,2$ & $D_4(a_1)+A_2$ & 8.050\\
85 & $A_3+2A_1,11$ & $A_3+2A_1$ & 8.111\\
86 & $A_3+2A_1,2$ & $D_4(a_1)+A_1$ & 8.058\\
87 & $A_5',11$ & $A_5$ & 8.069\\
88 & $A_5',2$ & $A_5+A_1$ & 8.103\\
93 & $D_6(a_2),11$ & $D_6(a_2)$ & 8.097\\
94 & $D_6(a_2),2$ & $E_7(a_5)$ & 8.072\\
95 & $(A_3+A_1)',11$ & $A_3+A_1$ & 8.084\\
96 & $(A_3+A_1)',2$ & $A_3+2A_1$ & 8.111\\
97 & $D_4(a_1),11$ & $D_4(a_1)$ & 8.036\\
98 & $D_4(a_1),2$ & $D_4(a_1)+A_1$ & 8.059\\
99 & $E_7(a_5),11$ & $E_7(a_5)$ & 8.072\\
100 & $E_7(a_5),2$ & $E_8(a_7)$ & 8.027\\
105 & $A_3+A_2,11$ & $A_3+A_2$ & 8.052\\
106 & $A_3+A_2,2$ & $A_3+A_2+A_1$ & 8.110\\
107 & $D_5(a_1)+A_1,11$ & $D_5(a_1)+A_1$ & 8.037\\
108 & $D_5(a_1)+A_1,2$ & $D_4+A_2$ & 8.028\\
109 & $E_6(a_3),11$ & $E_6(a_3)$ & 8.023\\
110 & $E_6(a_3),2$ & $E_6(a_3)+A_1$ & 8.087\\
111 & $D_4(a_1)+A_1,11$ & $D_4(a_1)+A_1$ & 8.059\\
112 & $D_4(a_1)+A_1,2$ & $A_3+A_2$ & 8.052\\
113 & $D_5(a_1),11$ & $D_5(a_1)$ & 8.015\\
114 & $D_5(a_1),2$ & $D_5(a_1)+A_1$ & 8.037\\
115 & $A_4,11$ & $A_4$ & 8.031\\
116 & $A_4,2$ & $A_4+A_1$ & 8.041\\
119 & $A_4+A_1,11$ & $A_4+A_1$ & 8.041\\
120 & $A_4+A_1,2$ & $A_4+2A_1$ & 8.051\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 4, $M=E_6+A_2$: all 63 trivial-local-system generators.}\label{app:witness-8-4}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $E_6,111$ & $E_6$ & 8.008\\
2 & $E_6,21$ & $E_6+A_1$ & 8.086\\
3 & $E_6,3$ & $E_8(b_5)$ & 8.012\\
4 & $1,111$ & $1$ & 8.054\\
5 & $1,21$ & $A_1$ & 8.060\\
6 & $1,3$ & $A_2$ & 8.033\\
7 & $2A_2+A_1,111$ & $2A_2+A_1$ & 8.088\\
8 & $2A_2+A_1,21$ & $2A_2+2A_1$ & 8.108\\
9 & $2A_2+A_1,3$ & $D_4(a_1)+A_1$ & 8.G\\
10 & $E_6(a_1),111$ & $E_6(a_1)$ & 8.009\\
11 & $E_6(a_1),21$ & $E_6(a_1)+A_1$ & 8.011\\
12 & $E_6(a_1),3$ & $E_8(b_6)$ & 8.026\\
13 & $A_1,111$ & $A_1$ & 8.060\\
14 & $A_1,21$ & $2A_1$ & 8.055\\
15 & $A_1,3$ & $A_2+A_1$ & 8.057\\
25 & $A_5,111$ & $A_5$ & 8.069\\
26 & $A_5,21$ & $A_5+A_1$ & 8.103\\
27 & $A_5,3$ & $E_7(a_5)$ & 8.072\\
28 & $3A_1,111$ & $3A_1$ & 8.078\\
29 & $3A_1,21$ & $4A_1$ & 8.113\\
30 & $3A_1,3$ & $A_2+3A_1$ & 8.112\\
31 & $D_5,111$ & $D_5$ & 8.010\\
32 & $D_5,21$ & $D_5+A_1$ & 8.071\\
33 & $D_5,3$ & $D_5+A_2$ & 8.025\\
34 & $2A_1,111$ & $2A_1$ & 8.055\\
35 & $2A_1,21$ & $3A_1$ & 8.078\\
36 & $2A_1,3$ & $A_2+2A_1$ & 8.061\\
37 & $D_4,111$ & $D_4$ & 8.014\\
38 & $D_4,21$ & $D_4+A_1$ & 8.105\\
39 & $D_4,3$ & $D_4+A_2$ & 8.028\\
40 & $2A_2,111$ & $2A_2$ & 8.053\\
41 & $2A_2,21$ & $2A_2+A_1$ & 8.088\\
42 & $2A_2,3$ & $D_4(a_1)$ & 8.040\\
43 & $E_6(a_3),111$ & $E_6(a_3)$ & 8.023\\
44 & $E_6(a_3),21$ & $E_6(a_3)+A_1$ & 8.087\\
45 & $E_6(a_3),3$ & $E_8(a_7)$ & 8.027\\
46 & $A_2,111$ & $A_2$ & 8.033\\
47 & $A_2,21$ & $A_2+A_1$ & 8.057\\
48 & $A_2,3$ & $2A_2$ & 8.053\\
49 & $A_3+A_1,111$ & $A_3+A_1$ & 8.084\\
50 & $A_3+A_1,21$ & $A_3+2A_1$ & 8.111\\
51 & $A_3+A_1,3$ & $A_3+A_2+A_1$ & 8.106\\
52 & $D_4(a_1),111$ & $D_4(a_1)$ & 8.036\\
53 & $D_4(a_1),21$ & $D_4(a_1)+A_1$ & 8.059\\
54 & $D_4(a_1),3$ & $D_4(a_1)+A_2$ & 8.050\\
58 & $A_4+A_1,111$ & $A_4+A_1$ & 8.041\\
59 & $A_4+A_1,21$ & $A_4+2A_1$ & 8.051\\
60 & $A_4+A_1,3$ & $A_4+A_2+A_1$ & 8.049\\
61 & $A_2+2A_1,111$ & $A_2+2A_1$ & 8.061\\
62 & $A_2+2A_1,21$ & $A_2+3A_1$ & 8.112\\
63 & $A_2+2A_1,3$ & $2A_2+2A_1$ & 8.108\\
64 & $D_5(a_1),111$ & $D_5(a_1)$ & 8.015\\
65 & $D_5(a_1),21$ & $D_5(a_1)+A_1$ & 8.037\\
66 & $D_5(a_1),3$ & $D_5(a_1)+A_2$ & 8.099\\
67 & $A_2+A_1,111$ & $A_2+A_1$ & 8.057\\
68 & $A_2+A_1,21$ & $A_2+2A_1$ & 8.061\\
69 & $A_2+A_1,3$ & $2A_2+A_1$ & 8.088\\
70 & $A_4,111$ & $A_4$ & 8.031\\
71 & $A_4,21$ & $A_4+A_1$ & 8.041\\
72 & $A_4,3$ & $A_4+A_2$ & 8.046\\
73 & $A_3,111$ & $A_3$ & 8.034\\
74 & $A_3,21$ & $A_3+A_1$ & 8.084\\
75 & $A_3,3$ & $A_3+A_2$ & 8.052\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 5, $M=A_8$: all 30 trivial-local-system generators.}\label{app:witness-8-5}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $111111111$ & $1$ & 8.054\\
2 & $21111111$ & $A_1$ & 8.060\\
3 & $2211111$ & $2A_1$ & 8.055\\
4 & $222111$ & $3A_1$ & 8.078\\
5 & $22221$ & $4A_1$ & 8.113\\
6 & $3111111$ & $A_2$ & 8.033\\
7 & $321111$ & $A_2+A_1$ & 8.057\\
8 & $32211$ & $A_2+2A_1$ & 8.061\\
9 & $3222$ & $A_2+3A_1$ & 8.112\\
10 & $33111$ & $2A_2$ & 8.053\\
11 & $3321$ & $2A_2+A_1$ & 8.088\\
12 & $333$ & $D_4(a_1)$ & 8.040\\
13 & $411111$ & $A_3$ & 8.034\\
14 & $42111$ & $A_3+A_1$ & 8.084\\
15 & $4221$ & $A_3+2A_1$ & 8.111\\
16 & $4311$ & $A_3+A_2$ & 8.052\\
17 & $432$ & $A_3+A_2+A_1$ & 8.106\\
18 & $441$ & $2A_3$ & 8.100\\
19 & $51111$ & $A_4$ & 8.031\\
20 & $5211$ & $A_4+A_1$ & 8.041\\
21 & $522$ & $A_4+2A_1$ & 8.051\\
22 & $531$ & $A_4+A_2$ & 8.046\\
23 & $54$ & $A_4+A_3$ & 8.102\\
24 & $6111$ & $A_5$ & 8.069\\
25 & $621$ & $A_5+A_1$ & 8.103\\
26 & $63$ & $E_7(a_5)$ & 8.072\\
27 & $711$ & $A_6$ & 8.044\\
28 & $72$ & $A_6+A_1$ & 8.048\\
29 & $81$ & $A_7$ & 8.070\\
30 & $9$ & $E_8(a_6)$ & 8.039\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 6, $M=D_5+A_3$: all 80 trivial-local-system generators.}\label{app:witness-8-6}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $222211,1111$ & $2A_1$ & 8.055\\
2 & $222211,211$ & $3A_1$ & 8.078\\
3 & $222211,22$ & $4A_1$ & 8.113\\
4 & $222211,31$ & $A_2+2A_1$ & 8.061\\
5 & $222211,4$ & $A_3+2A_1$ & 8.111\\
6 & $22111111,1111$ & $A_1$ & 8.060\\
7 & $22111111,211$ & $2A_1$ & 8.055\\
8 & $22111111,22$ & $3A_1$ & 8.078\\
9 & $22111111,31$ & $A_2+A_1$ & 8.057\\
10 & $22111111,4$ & $A_3+A_1$ & 8.084\\
11 & $1111111111,1111$ & $1$ & 8.054\\
12 & $1111111111,211$ & $A_1$ & 8.060\\
13 & $1111111111,22$ & $2A_1$ & 8.055\\
14 & $1111111111,31$ & $A_2$ & 8.033\\
15 & $1111111111,4$ & $A_3$ & 8.034\\
21 & $3322,1111$ & $A_2+A_1$ & 8.057\\
22 & $3322,211$ & $A_2+2A_1$ & 8.061\\
23 & $3322,22$ & $A_2+3A_1$ & 8.112\\
24 & $3322,31$ & $2A_2+A_1$ & 8.088\\
25 & $3322,4$ & $A_3+A_2+A_1$ & 8.106\\
26 & $331111,1111$ & $A_2$ & 8.033\\
27 & $331111,211$ & $A_2+A_1$ & 8.057\\
28 & $331111,22$ & $A_2+2A_1$ & 8.061\\
29 & $331111,31$ & $2A_2$ & 8.053\\
30 & $331111,4$ & $A_3+A_2$ & 8.052\\
31 & $31111111,1111$ & $2A_1$ & 8.055\\
32 & $31111111,211$ & $3A_1$ & 8.078\\
33 & $31111111,22$ & $A_2$ & 8.033\\
34 & $31111111,31$ & $A_2+2A_1$ & 8.061\\
35 & $31111111,4$ & $D_4(a_1)$ & 8.036\\
36 & $3331,1111$ & $A_2+2A_1$ & 8.061\\
37 & $3331,211$ & $A_2+3A_1$ & 8.112\\
38 & $3331,22$ & $2A_2$ & 8.053\\
39 & $3331,31$ & $2A_2+2A_1$ & 8.108\\
40 & $3331,4$ & $D_4(a_1)+A_2$ & 8.050\\
41 & $4411,1111$ & $A_3$ & 8.034\\
42 & $4411,211$ & $A_3+A_1$ & 8.084\\
43 & $4411,22$ & $A_3+2A_1$ & 8.111\\
44 & $4411,31$ & $A_3+A_2$ & 8.052\\
45 & $4411,4$ & $2A_3$ & 8.100\\
46 & $322111,1111$ & $3A_1$ & 8.078\\
47 & $322111,211$ & $4A_1$ & 8.113\\
48 & $322111,22$ & $A_2+A_1$ & 8.056\\
49 & $322111,31$ & $A_2+3A_1$ & 8.112\\
50 & $322111,4$ & $D_4(a_1)+A_1$ & 8.058\\
56 & $5311,1111$ & $D_4(a_1)$ & 8.036\\
57 & $5311,211$ & $D_4(a_1)+A_1$ & 8.059\\
58 & $5311,22$ & $A_3+A_2$ & 8.052\\
59 & $5311,31$ & $D_4(a_1)+A_2$ & 8.050\\
60 & $5311,4$ & $A_4+2A_1$ & 8.114\\
61 & $511111,1111$ & $A_3$ & 8.034\\
62 & $511111,211$ & $A_3+A_1$ & 8.084\\
63 & $511111,22$ & $D_4(a_1)$ & 8.036\\
64 & $511111,31$ & $A_3+A_2$ & 8.052\\
65 & $511111,4$ & $A_4$ & 8.031\\
66 & $55,1111$ & $A_4$ & 8.031\\
67 & $55,211$ & $A_4+A_1$ & 8.041\\
68 & $55,22$ & $A_4+2A_1$ & 8.051\\
69 & $55,31$ & $A_4+A_2$ & 8.046\\
70 & $55,4$ & $A_4+A_3$ & 8.102\\
71 & $5221,1111$ & $A_3+A_1$ & 8.084\\
72 & $5221,211$ & $A_3+2A_1$ & 8.111\\
73 & $5221,22$ & $D_4(a_1)+A_1$ & 8.058\\
74 & $5221,31$ & $A_3+A_2+A_1$ & 8.106\\
75 & $5221,4$ & $A_4+A_1$ & 8.082\\
76 & $73,1111$ & $D_5(a_1)$ & 8.015\\
77 & $73,211$ & $D_5(a_1)+A_1$ & 8.037\\
78 & $73,22$ & $D_4+A_2$ & 8.028\\
79 & $73,31$ & $D_5(a_1)+A_2$ & 8.099\\
80 & $73,4$ & $E_8(a_7)$ & 8.045\\
81 & $7111,1111$ & $D_4$ & 8.014\\
82 & $7111,211$ & $D_4+A_1$ & 8.105\\
83 & $7111,22$ & $D_5(a_1)$ & 8.035\\
84 & $7111,31$ & $D_4+A_2$ & 8.028\\
85 & $7111,4$ & $D_6(a_2)$ & 8.097\\
86 & $91,1111$ & $D_5$ & 8.010\\
87 & $91,211$ & $D_5+A_1$ & 8.071\\
88 & $91,22$ & $D_6(a_1)$ & 8.013\\
89 & $91,31$ & $D_5+A_2$ & 8.025\\
90 & $91,4$ & $D_7(a_2)$ & 8.047\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 7, $M=A_7+A_1$: all 44 trivial-local-system generators.}\label{app:witness-8-7}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $11,11111111$ & $1$ & 8.054\\
2 & $11,2111111$ & $A_1$ & 8.060\\
3 & $11,221111$ & $2A_1$ & 8.055\\
4 & $11,22211$ & $3A_1$ & 8.078\\
5 & $11,2222$ & $A_2$ & 8.033\\
6 & $11,311111$ & $A_2$ & 8.033\\
7 & $11,32111$ & $A_2+A_1$ & 8.057\\
8 & $11,3221$ & $A_2+2A_1$ & 8.061\\
9 & $11,3311$ & $2A_2$ & 8.053\\
10 & $11,332$ & $2A_2+A_1$ & 8.088\\
11 & $11,41111$ & $A_3$ & 8.034\\
12 & $11,4211$ & $A_3+A_1$ & 8.084\\
13 & $11,422$ & $D_4(a_1)$ & 8.036\\
14 & $11,431$ & $A_3+A_2$ & 8.052\\
15 & $11,44$ & $A_4$ & 8.031\\
16 & $11,5111$ & $A_4$ & 8.031\\
17 & $11,521$ & $A_4+A_1$ & 8.041\\
18 & $11,53$ & $A_4+A_2$ & 8.046\\
19 & $11,611$ & $A_5$ & 8.069\\
20 & $11,62$ & $E_6(a_3)$ & 8.023\\
21 & $11,71$ & $A_6$ & 8.044\\
22 & $11,8$ & $E_6(a_1)$ & 8.021\\
23 & $2,11111111$ & $A_1$ & 8.060\\
24 & $2,2111111$ & $2A_1$ & 8.055\\
25 & $2,221111$ & $3A_1$ & 8.078\\
26 & $2,22211$ & $4A_1$ & 8.113\\
27 & $2,2222$ & $A_2+A_1$ & 8.056\\
28 & $2,311111$ & $A_2+A_1$ & 8.057\\
29 & $2,32111$ & $A_2+2A_1$ & 8.061\\
30 & $2,3221$ & $A_2+3A_1$ & 8.112\\
31 & $2,3311$ & $2A_2+A_1$ & 8.088\\
32 & $2,332$ & $2A_2+2A_1$ & 8.108\\
33 & $2,41111$ & $A_3+A_1$ & 8.084\\
34 & $2,4211$ & $A_3+2A_1$ & 8.111\\
35 & $2,422$ & $D_4(a_1)+A_1$ & 8.058\\
36 & $2,431$ & $A_3+A_2+A_1$ & 8.106\\
37 & $2,44$ & $A_4+A_1$ & 8.082\\
38 & $2,5111$ & $A_4+A_1$ & 8.041\\
39 & $2,521$ & $A_4+2A_1$ & 8.051\\
40 & $2,53$ & $A_4+A_2+A_1$ & 8.049\\
41 & $2,611$ & $A_5+A_1$ & 8.103\\
42 & $2,62$ & $E_6(a_3)+A_1$ & 8.087\\
43 & $2,71$ & $A_6+A_1$ & 8.048\\
44 & $2,8$ & $E_6(a_1)+A_1$ & 8.077\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 8, $M=2A_4$: all 49 trivial-local-system generators.}\label{app:witness-8-8}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $11111,11111$ & $1$ & 8.054\\
2 & $11111,2111$ & $A_1$ & 8.060\\
3 & $11111,221$ & $2A_1$ & 8.055\\
4 & $11111,311$ & $A_2$ & 8.079\\
5 & $11111,32$ & $A_2+A_1$ & 8.057\\
6 & $11111,41$ & $A_3$ & 8.081\\
7 & $11111,5$ & $A_4$ & 8.076\\
8 & $2111,11111$ & $A_1$ & 8.060\\
9 & $2111,2111$ & $2A_1$ & 8.055\\
10 & $2111,221$ & $3A_1$ & 8.078\\
11 & $2111,311$ & $A_2+A_1$ & 8.057\\
12 & $2111,32$ & $A_2+2A_1$ & 8.061\\
13 & $2111,41$ & $A_3+A_1$ & 8.084\\
14 & $2111,5$ & $A_4+A_1$ & 8.090\\
15 & $221,11111$ & $2A_1$ & 8.055\\
16 & $221,2111$ & $3A_1$ & 8.078\\
17 & $221,221$ & $4A_1$ & 8.113\\
18 & $221,311$ & $A_2+2A_1$ & 8.061\\
19 & $221,32$ & $A_2+3A_1$ & 8.112\\
20 & $221,41$ & $A_3+2A_1$ & 8.111\\
21 & $221,5$ & $A_4+2A_1$ & 8.051\\
22 & $311,11111$ & $A_2$ & 8.079\\
23 & $311,2111$ & $A_2+A_1$ & 8.057\\
24 & $311,221$ & $A_2+2A_1$ & 8.061\\
25 & $311,311$ & $2A_2$ & 8.053\\
26 & $311,32$ & $2A_2+A_1$ & 8.088\\
27 & $311,41$ & $A_3+A_2$ & 8.052\\
28 & $311,5$ & $A_4+A_2$ & 8.085\\
29 & $32,11111$ & $A_2+A_1$ & 8.057\\
30 & $32,2111$ & $A_2+2A_1$ & 8.061\\
31 & $32,221$ & $A_2+3A_1$ & 8.112\\
32 & $32,311$ & $2A_2+A_1$ & 8.088\\
33 & $32,32$ & $2A_2+2A_1$ & 8.108\\
34 & $32,41$ & $A_3+A_2+A_1$ & 8.106\\
35 & $32,5$ & $A_4+A_2+A_1$ & 8.107\\
36 & $41,11111$ & $A_3$ & 8.081\\
37 & $41,2111$ & $A_3+A_1$ & 8.084\\
38 & $41,221$ & $A_3+2A_1$ & 8.111\\
39 & $41,311$ & $A_3+A_2$ & 8.052\\
40 & $41,32$ & $A_3+A_2+A_1$ & 8.106\\
41 & $41,41$ & $2A_3$ & 8.100\\
42 & $41,5$ & $A_4+A_3$ & 8.102\\
43 & $5,11111$ & $A_4$ & 8.076\\
44 & $5,2111$ & $A_4+A_1$ & 8.090\\
45 & $5,221$ & $A_4+2A_1$ & 8.051\\
46 & $5,311$ & $A_4+A_2$ & 8.085\\
47 & $5,32$ & $A_4+A_2+A_1$ & 8.107\\
48 & $5,41$ & $A_4+A_3$ & 8.102\\
49 & $5,5$ & $E_8(a_7)$ & 8.098\\
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}{r p{4.3cm} p{4.6cm} l}
\caption{$E_8$, vertex 9, $M=A_5+A_2+A_1$: all 66 trivial-local-system generators.}\label{app:witness-8-9}\\
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endfirsthead
\toprule
Row & Local nilpotent orbit & Ambient orbit & Source ID\\\midrule
\endhead
\bottomrule\endfoot
1 & $111,11,111111$ & $1$ & 8.054\\
2 & $111,11,21111$ & $A_1$ & 8.060\\
3 & $111,11,2211$ & $2A_1$ & 8.055\\
4 & $111,11,222$ & $3A_1$ & 8.078\\
5 & $111,11,3111$ & $A_2$ & 8.079\\
6 & $111,11,321$ & $A_2+A_1$ & 8.057\\
7 & $111,11,33$ & $2A_2$ & 8.053\\
8 & $111,11,411$ & $A_3$ & 8.081\\
9 & $111,11,42$ & $A_3+A_1$ & 8.084\\
10 & $111,11,51$ & $A_4$ & 8.076\\
11 & $111,11,6$ & $A_5$ & 8.101\\
12 & $111,2,111111$ & $A_1$ & 8.060\\
13 & $111,2,21111$ & $2A_1$ & 8.055\\
14 & $111,2,2211$ & $3A_1$ & 8.078\\
15 & $111,2,222$ & $A_2$ & 8.079\\
16 & $111,2,3111$ & $A_2+A_1$ & 8.057\\
17 & $111,2,321$ & $A_2+2A_1$ & 8.061\\
18 & $111,2,33$ & $2A_2+A_1$ & 8.088\\
19 & $111,2,411$ & $A_3+A_1$ & 8.084\\
20 & $111,2,42$ & $D_4(a_1)$ & 8.083\\
21 & $111,2,51$ & $A_4+A_1$ & 8.090\\
22 & $111,2,6$ & $E_6(a_3)$ & 8.094\\
23 & $21,11,111111$ & $A_1$ & 8.060\\
24 & $21,11,21111$ & $2A_1$ & 8.055\\
25 & $21,11,2211$ & $3A_1$ & 8.078\\
26 & $21,11,222$ & $4A_1$ & 8.113\\
27 & $21,11,3111$ & $A_2+A_1$ & 8.057\\
28 & $21,11,321$ & $A_2+2A_1$ & 8.061\\
29 & $21,11,33$ & $2A_2+A_1$ & 8.088\\
30 & $21,11,411$ & $A_3+A_1$ & 8.084\\
31 & $21,11,42$ & $A_3+2A_1$ & 8.111\\
32 & $21,11,51$ & $A_4+A_1$ & 8.090\\
33 & $21,11,6$ & $A_5+A_1$ & 8.103\\
34 & $21,2,111111$ & $2A_1$ & 8.055\\
35 & $21,2,21111$ & $3A_1$ & 8.078\\
36 & $21,2,2211$ & $4A_1$ & 8.113\\
37 & $21,2,222$ & $A_2+A_1$ & 8.056\\
38 & $21,2,3111$ & $A_2+2A_1$ & 8.061\\
39 & $21,2,321$ & $A_2+3A_1$ & 8.112\\
40 & $21,2,33$ & $2A_2+2A_1$ & 8.108\\
41 & $21,2,411$ & $A_3+2A_1$ & 8.111\\
42 & $21,2,42$ & $D_4(a_1)+A_1$ & 8.058\\
43 & $21,2,51$ & $A_4+2A_1$ & 8.051\\
44 & $21,2,6$ & $E_6(a_3)+A_1$ & 8.092\\
45 & $3,11,111111$ & $A_2$ & 8.079\\
46 & $3,11,21111$ & $A_2+A_1$ & 8.057\\
47 & $3,11,2211$ & $A_2+2A_1$ & 8.061\\
48 & $3,11,222$ & $A_2+3A_1$ & 8.112\\
49 & $3,11,3111$ & $2A_2$ & 8.053\\
50 & $3,11,321$ & $2A_2+A_1$ & 8.088\\
51 & $3,11,33$ & $D_4(a_1)$ & 8.083\\
52 & $3,11,411$ & $A_3+A_2$ & 8.052\\
53 & $3,11,42$ & $A_3+A_2+A_1$ & 8.106\\
54 & $3,11,51$ & $A_4+A_2$ & 8.085\\
55 & $3,11,6$ & $E_7(a_5)$ & 8.104\\
56 & $3,2,111111$ & $A_2+A_1$ & 8.057\\
57 & $3,2,21111$ & $A_2+2A_1$ & 8.061\\
58 & $3,2,2211$ & $A_2+3A_1$ & 8.112\\
59 & $3,2,222$ & $2A_2$ & 8.053\\
60 & $3,2,3111$ & $2A_2+A_1$ & 8.088\\
61 & $3,2,321$ & $2A_2+2A_1$ & 8.108\\
62 & $3,2,33$ & $D_4(a_1)+A_1$ & 8.G\\
63 & $3,2,411$ & $A_3+A_2+A_1$ & 8.106\\
64 & $3,2,42$ & $D_4(a_1)+A_2$ & 8.109\\
65 & $3,2,51$ & $A_4+A_2+A_1$ & 8.107\\
66 & $3,2,6$ & $E_8(a_7)$ & 8.093\\
\end{longtable}
\endgroup





\end{document}